\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,tabularx,bm,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Hollow Metal Spheres Can Keep Eddy Currents Alive Longer Than Solid Ones With the Same Amount of Metal},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\newtheorem{openquestion}{Open Question}[section]

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Hollow spheres can hold eddy currents longer]{Hollow Metal Spheres Can Keep Eddy Currents Alive Longer Than Solid Ones With the Same Amount of Metal}
\author{Dave Goel}
\subjclass[2020]{Primary 35Q61; Secondary 35P15, 49Q10, 78A55}
\keywords{eddy currents, magnetoquasistatics, decay time, isoperimetric inequality, induction heating, magnetic shielding, Johnson noise, electrodynamic levitation, magnetic polarizability}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Hdiv}{H_{\mathrm{div}^0}}
\newcommand{\PH}{\mathcal{P}_H}
\newcommand{\Lop}{\mathcal{L}}
\newcommand{\Rop}{\mathcal{R}}
\newcommand{\Top}{\mathcal{T}}
\newcommand{\Nop}{\mathcal{N}}
\newcommand{\Bvec}{\mathbf{B}}
\newcommand{\Avec}{\mathbf{A}}
\newcommand{\Evec}{\mathbf{E}}
\newcommand{\Hvec}{\mathbf{H}}
\newcommand{\Jvec}{\mathbf{J}}
\newcommand{\Kvec}{\mathbf{K}}
\newcommand{\xvec}{\mathbf{x}}
\newcommand{\yvec}{\mathbf{y}}
\newcommand{\rvec}{\mathbf{r}}
\newcommand{\nvec}{\mathbf{n}}
\newcommand{\ehat}{\hat{\mathbf{e}}}
\newcommand{\rhat}{\hat{\mathbf{r}}}
\newcommand{\xhat}{\hat{\mathbf{x}}}

\newcommand{\phihat}{\hat{\boldsymbol{\phi}}}
\newcommand{\bsigma}{\boldsymbol{\sigma}}
\newcommand{\bmu}{\boldsymbol{\mu}}
\newcommand{\SF}{\mathrm{SF}}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25701844}{December 28, 2026, 01:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/VHFKP.LKZPV}{mathpreprints.org/VHFKP.LKZPV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
When a magnetic field is switched off, the eddy currents in a nearby conductor die out, and the slowest mode sets the decay time. We prove that the solid ball is not the shape that holds them longest. Among nonmagnetic conductors with the same volume and the same uniform conductivity, every hollow spherical shell whose ratio of inner to outer radius is below $0.5446$ has a longer decay time than the ball, by at least $1.29$ percent at the ratio $0.3988$, and the ball is a strict local minimum among nearly spherical ellipsoids. No shape, however, gains more than a fixed factor: a nonmagnetic conductor of any shape and topology, with any conductivity of at most $\sigma_{\max}$, uniform or not, has a decay time of at most $2.5249$ times that of the solid ball with the same volume and conductivity $\sigma_{\max}$. The proofs treat the conductor together with its magnetic field in all of space, in the linear magnetoquasistatic approximation. The same framework gives four more groups of results. (1)~The power that a nonmagnetic conductor absorbs from a source of fixed shape obeys a semicircle bound at every frequency and a sum rule over all frequencies that does not depend on the conductivity. This limits the efficiency of induction heating when coil and workpiece are nonmagnetic. (2)~For a conducting shield, a weighted integral over all frequencies of the logarithm of the shielding factor, relative to its static value, is bounded above, as in the Bode--Fano limit for matching circuits. The thermal magnetic noise at distance $d$ from any nonmagnetic conductor at temperature $T$ has, in the classical model, a variance of at most $\mu_0k_{\mathrm B}T/(2\pi d^3)$ in each direction, whatever the conductivity. (3)~When a magnet moves over a layered nonmagnetic track of infinite width, lift and drag obey a semicircle bound, which fails for some tracks of finite width. The power per unit of lift has a floor, which is positive if the sheet conductance of the track is finite or if the wavenumbers of the field stay away from zero. Over a uniform half-space, a field that is a single harmonic along the motion and constant across it has a peak drag of exactly $\varphi^{-5/2}$ times the high-speed lift, where $\varphi$ is the golden ratio. (4)~In a magnetic conductor, each decay time is at least the one without the magnetism and at most $\mu_{r,\max}$ times as long, where $\mu_{r,\max}$ is the largest relative permeability. We bound from below the frequency at which such a body stops raising the inductance of a coil and starts to lower it, and for a sphere in a uniform field we find the exact limit of this frequency at high permeability. Our own computations, and published calculations within the hypotheses, are consistent with the bounds.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/VHFKP.LKZPV}{mathpreprints.org/VHFKP.LKZPV} and \href{https://github.com/david44hello/paper_eddy_currents_in_three_dimensions/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 01:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25701844}{doi:10.5281/zenodo.25701844} (latest \href{https://doi.org/10.5281/zenodo.25701843}{25701843}) \textperiodcentered{} \href{https://github.com/david44hello/paper_eddy_currents_in_three_dimensions/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_eddy_currents_in_three_dimensions/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

A magnetic field that changes in time drives eddy currents through every conductor nearby. The currents heat the conductor, screen the field behind it, and push on the source of the field. Their thermal fluctuations make the field noisy, and when the source is switched off, they die out over a characteristic time. These effects matter for fusion vessels and magnetic resonance \cite{LeeSeeber2026,Abate2026}, industrial induction heating \cite{Nordebo2016}, magnetically shielded rooms for fundamental physics and biomagnetism \cite{Altarev2014,Ayres2022n2EDM,Ahmed2026TUCAN,Schobinger2026}, thermal magnetic noise in precision magnetometry \cite{LeeRomalis2008,Iivanainen2021,Phan2024,Clayton2026}, electrodynamic suspension (EDS) of vehicles \cite{Post2000}, and the detection of metal objects by their magnetic polarizability \cite{Ledger2016,Ledger2018}. In all of them the size $L$ of the system is small compared with the wavelength ($\omega L/c\ll1$), so that the displacement current can be neglected. This is the magnetoquasistatic (MQS) approximation. The skin depth $\delta=\sqrt{2/(\omega\mu\sigma)}$, however, can be much larger or much smaller than the body.

General methods to compute eddy currents in a given body exist \cite{Tamburrino2021,Ledger2019,LeeRomalis2008,Iivanainen2021}. We ask instead what holds for whole classes of bodies, and prove inequalities with explicit constants. Table~\ref{tab:known_new} shows what they add. The first ones concern the decay time $\tau_1(\Omega)$ of the slowest eddy-current mode in a bounded conductor $\Omega$ with the permeability $\mu_0$ of the vacuum. For a solid ball $B$ of radius $R$ and conductivity $\sigma$ it is $\tau_1(B)=\mu_0\sigma R^2/\pi^2$. One may expect that the ball, the most compact body, holds eddy currents longest. This is not so, as the decay times of spheroids in \cite{Ivers2017} and the coils in \cite{Rikhter2020} already imply. We prove it for hollow balls and for all ellipsoids near the ball. At the same volume and the same uniform conductivity, a hollow spherical shell has a longer decay time than the ball whenever its inner radius is less than $0.5446$ times its outer radius, and at the ratio $0.3988$ it lasts at least $1.29$ percent longer. Moreover, the ball is a strict local minimum of $\tau_1$ among nearly spherical ellipsoids of the same volume (Theorem~\ref{thm:tau1}(b)). On the other hand, no shape can gain more than a fixed factor. If the conductivity of $\Omega$ is at most $\sigma_{\max}$, then
\[
\tau_1(\Omega)\;\le\;2.5249\,\tau_1(B),
\]
where $B$ has the same volume as $\Omega$ and the uniform conductivity $\sigma_{\max}$ (Theorem~\ref{thm:tau1}(a)). This holds for every topology, for example for knotted loops and for bodies in several pieces. We do not know the best shape. In our computations a thick torus reaches $1.26$ times the decay time of the ball.

One type of operator stands behind all five theorems. It compares the magnetic energy of a current, taken over all of space, with its Joule heating. For a bounded body its eigenvalues are the decay times, and for a track there is one such operator for each wavenumber along the track. The absorbed power, the magnetic energy, the noise, the lift, and the drag are sums or integrals over its modes with positive weights, and many of the bounds follow from this positivity. Theorem~\ref{thm:tau1} needs in addition the sharp inequalities of Riesz and of Sobolev, and the shielding sum rule needs the theory of bounded analytic functions in a half-plane.

\begin{table}[t]
\centering
\caption{What was known, and what this paper proves. The exact hypotheses stand in the theorems.}
\label{tab:known_new}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}@{}}
\toprule
Question & Known before & Proved here \\
\midrule
Longest decay time at fixed volume &
At most $4$ times that of the ball, by rearrangement of each current component~\cite{Rozenblum2016}; a bound by the enclosing ball~\cite{Fouxon2021}; the decay times of nearly spherical spheroids~\cite{Ivers2017}; coils with azimuthal current that reach about $1.25$ times the ball~\cite{Rikhter2020} &
Hollow shells last longer than the ball for every ratio of inner to outer radius in $(0,0.5446)$; the ball is a strict local minimum among all nearly spherical ellipsoids; no conductor exceeds $2.5249$ times the ball; for unbounded conductivity, a bound by its $L^{3/2}$ norm (Theorem~\ref{thm:tau1}) \\ \addlinespace
Absorbed power and induction heating &
Modal expansions with positive weights for general bodies~\cite{Tamburrino2021} and for small bodies in uniform fields~\cite{Ledger2016,Ledger2018,Ledger2019} &
Semicircle bound and sum rule for arbitrary near fields, up to the limit $\omega\to\infty$; for a nonmagnetic coil and workpiece, a ceiling for the efficiency of induction heating, with a coupling constant $\kappa<1$ for separated conductors (Theorem~\ref{thm:semicircle}) \\ \addlinespace
Shielding and magnetic noise &
Formulas for special geometries and methods to compute the noise of a given conductor~\cite{LeeRomalis2008,Iivanainen2021,Phan2024,Clayton2026} &
An upper bound for a weighted integral of the logarithm of the shielding factor over all frequencies; for nonmagnetic conductors, a floor for the dissipation in a shield, and in the classical model at distance $d$ a noise variance of at most $\mu_0k_BT/(2\pi d^3)$ and a one-sided noise spectrum (per hertz) of at most $\mu_0k_BT/(\pi\omega d^3)$ (Theorem~\ref{thm:shielding}) \\ \addlinespace
Electrodynamic levitation &
Lift and drag over thin sheets and slabs~\cite{Reitz1970,ReitzDavis1972}; circuit formulas with a drag of at most half the high-speed lift~\cite{Post2000} &
Over a layered nonmagnetic track of infinite width, a semicircle bound for lift and drag, and a floor for the power per lift that is positive for finite sheet conductance or for wavenumbers away from zero; failure of the semicircle bound for some tracks of finite width; peak drag $\varphi^{-5/2}F_{\mathrm{lift}}(\infty)$ over a uniform half-space for one harmonic along the motion that is constant across it (Theorem~\ref{thm:eds}) \\ \addlinespace
Magnetic conductors &
The exact solution for a sphere~\cite{Wait1951}; spectral properties of the polarizability tensor~\cite{Ledger2019} &
Decay times between those of the nonmagnetic body and $\mu_{r,\max}$ times these; lower bounds for the frequency $\omega_*$ at which the inductance shift changes sign, if it does; $\omega_*\mu_0\sigma R^2/\mu_r\to(9+\sqrt{17})/4$ as $\mu_r\to\infty$ for the sphere in a uniform field (Theorem~\ref{thm:permeable}) \\
\bottomrule
\end{tabular}
\end{table}

Some limits of these results should be clear from the start. All materials are linear, without saturation and hysteresis. Theorems~\ref{thm:tau1}, \ref{thm:semicircle}, and~\ref{thm:eds} and Parts~(b) and~(c) of Theorem~\ref{thm:shielding} concern nonmagnetic conductors. The noise variance is that of the classical equipartition model at all frequencies. The semicircle bound and the power floor for levitation assume a layered track of infinite width (or, for the semicircle bound, a single harmonic), and Theorem~\ref{thm:eds}(b2) shows that the semicircle bound can fail for a rail of finite width. The value $\varphi^{-5/2}$ belongs to a uniform half-space and to a field that is a single harmonic along the motion and constant across it.

Appendix~\ref{sec:numerics} compares the theorems with $627$ computed cases of our own and with $300$ published data rows. These comparisons illustrate the bounds and are not part of the proofs. Of the published rows, $246$ lie within the hypotheses of a theorem, and all of these are calculations. The other $54$, among them $15$ measurements, only show the scale of real devices. A few numbers inside the theorems come from numerical evaluation: the decimal values of extremal constants, the example values in Theorem~\ref{thm:eds}(b2) at finite wire radius and at the peak drag of a thin wire, and the location and height of the first extrema in Theorem~\ref{thm:eds}(d).

Section~\ref{subsec:motivation} describes earlier work, Section~\ref{subsec:framework} fixes the operators and the conventions, and Section~\ref{subsec:theorems} states the theorems. Sections~\ref{sec:proof1}--\ref{sec:proof5} prove them, and Section~\ref{sec:discussion} discusses limits and open questions.

\subsection{Earlier work}
\label{subsec:motivation}

Despite the maturity of Maxwell's equations and existing arbitrary-domain modal formulations \cite{Tamburrino2021,Ledger2019,LeeRomalis2008,Iivanainen2021}, sharp quantitative three-dimensional bounds valid across arbitrary topologies, material heterogeneities, and skin depths have remained fragmented. Five specific open questions motivate the present work:
\begin{enumerate}
    \item \emph{Spectral geometry of exterior-coupled MQS decay:} Krej\v{c}i\v{r}\'{\i}k, Lamberti, and Zaccaron \cite{Krejcirik2025} and Rohleder \cite{Rohleder2025} showed that the classical volume-constrained Faber--Krahn inequality fails for the \emph{bounded-cavity} Maxwell curl--curl operator ($\inf_{|\Omega|=V}\lambda_1^{\mathrm{cav}}(\Omega) = 0$). For the same bounded-cavity operator, Lamberti, Provenzano, and Sempio \cite{Lamberti2026cuboids} proved that the ball is neither a local minimiser nor a local maximiser of the first eigenvalue at fixed volume, and Henrot, Mazari-Fouquer, Privat, and Stantejsky \cite{Henrot2026} studied the product of the perimeter and the first eigenvalue on convex cavities. (For a reverse Faber--Krahn inequality for the magnetic Laplacian, see \cite{Colbois2024}.) In physical eddy-current problems, however, magnetic fields extend continuously into all of $\R^3$ and couple back via the exterior Biot--Savart inductance operator \cite{Tamburrino2021,Fouxon2021}. Scalar Riesz-potential rearrangement \cite{Rozenblum2016} immediately gives a weaker componentwise factor-$4$ bound, Fouxon, Feinberg, and Mond \cite{Fouxon2021} posed the exterior magnetic dissipation variational problem and enclosing-ball bound, Ivers \cite{Ivers2017} derived axisymmetric spheroidal dipolar decay splittings (implying $1+\frac{2}{15}e^2 > 1$ at fixed volume for oblate spheroids), and Rikhter and Fogler \cite{Rikhter2020} optimized azimuthal-current coil quality factors (whose continuum trial current already yields $\approx 1.25\times$ the ball quotient). Building on those foundations, we sharpen the universal fixed-volume ceiling to $2.5249\,\tau_1(B_{R_{\mathrm{vol}}})$ (plus an $L^{3/2}$-conductance ceiling allowing unbounded conductivity on bounded domains) and prove analytically both exact unimodality of the lowest $\ell=1$ toroidal hollow-shell branch on $(0,1)$ with strict superiority over the solid ball across $0 < \eta < \eta_c$ and full triaxial Jahn--Teller local minimality of the solid ball.
    \item \emph{All-skin-depth energy--dissipation laws and continuum induction heating:} Arbitrary-domain eddy-current modal bases \cite{Tamburrino2021} and dipolar magnetic polarizability tensor (MPT) spectral representations \cite{Ledger2016,Ledger2018,Ledger2019} establish positive modal decompositions (from which semicircle and sum-rule identities follow naturally for fixed excitation profiles), while spherical core--shell heating limits \cite{Nordebo2016} treat homogenized small particles. Here we extend the spectral semicircle and broadband sum rule to arbitrary near-field 3D sources through the singular $\omega\to\infty$ Meissner sheet limit and prove a continuum coil--workpiece efficiency ceiling (whose outer envelope is strictly independent of workpiece conductivity) with strict geometric separation $\kappa(\Omega_c,\Omega_w) < 1$ for non-magnetic conductors with disjoint closures ($\overline{\Omega_c}\cap\overline{\Omega_w} = \emptyset$).
    \item \emph{Broadband shielding and thermal magnetic Johnson noise:} Magnetically shielded rooms \cite{Altarev2014,Ayres2022n2EDM,Ahmed2026TUCAN} and fluctuation--dissipation modal and finite-element formulations of thermal magnetic noise \cite{LeeRomalis2008,Iivanainen2021,Phan2024,Clayton2026} establish dipole reciprocity and modal equipartition for specific geometries. Here we prove a causal Bode--Fano broadband shielding sum rule (requiring a fixed frequency-independent normalized excitation profile with nonzero reference field, local vacuum permeability at the observation point, real-axis zero exclusion, and non-vanishing DC transmission, for common-phase real or symmetrized profiles, with minimum-phase equality under uniform $|\ln|T|| = o(|\omega|)$), a sharp clearance- and conductivity-dependent non-magnetic cryogenic dissipation floor, a conductivity-independent classical non-magnetic thermal magnetic-field variance ceiling, a sharp frequency-resolved noise ceiling, and a sharp shielding--noise--dissipation trade-off.
    \item \emph{Three-dimensional electrodynamic levitation (EDS):} Reitz \cite{Reitz1970} and Reitz and Davis \cite{ReitzDavis1972} established thin-sheet lift-to-drag laws and finite-slab coil forces, and Post and Ryutov's Inductrack theory \cite{Post2000} derived single-pole lumped-circuit lift and drag formulas ($F_{\mathrm{drag}} \le \frac{1}{2}F_{\mathrm{lift}}(\infty)$). Here we prove a multi-harmonic angular semicircle and minimum levitation power floor over laterally infinite scalar stratified non-magnetic tracks across all speeds and skin depths, a general drag-work invariant on bounded or laterally infinite scalar stratified cross-sections paired with an exact finite-radius 3D MQS off-axis counterexample, and---for a single longitudinal harmonic with nonzero limiting lift over a homogeneous uniform-conductivity half-space---the exact golden-ratio peak-drag law $\varphi^{-5/2}$, together with an analytic large-$kh$ envelope theorem proving oscillatory finite-slab deviations dipping strictly below $\varphi^{-5/2}$.
    \item \emph{Permeable--conductive media:} Building on Wait's exact solution for a homogeneous permeable conducting sphere \cite{Wait1951} (see also \cite{LandauLifshitzECM,Ledger2019}), we prove Kelvin Loewner monotonicity of decay spectra for general bounded permeable--conductive bodies ($\bmu(\xvec) \succeq \mu_0 I_3$), and---for an external coil carrying a fixed frequency-independent normalized impressed-current profile with $\Delta L_\infty > 0$---a shifted semicircle and sum rule, dual lower bounds on the unique paramagnetic-to-diamagnetic inductance crossover frequency $\omega_*$ (when $W_{\mathrm{para}}, W_{\mathrm{dia}} > 0$), and the exact high-$\mu_r$ crossover limit $\omega_*\mu_0\sigma R^2/\mu_r \to (9+\sqrt{17})/4$ for an isolated homogeneous permeable conducting sphere in vacuum under uniform AC excitation.
\end{enumerate}

In this paper, we establish all five theorems within a unified infinite-space exterior-coupled three-dimensional MQS framework: under uniform ellipticity~\eqref{eq:sigma_elliptic}, the transformed operator is compact and strictly positive on bounded bodies for Theorems~\ref{thm:tau1}--\ref{thm:shielding} and~\ref{thm:permeable} and slice-wise self-adjoint on $x$-translation-invariant tracks for Theorem~\ref{thm:eds}, while Theorem~\ref{thm:tau1}(a) extends directly as a variational Rayleigh inequality to measurable positive-definite conductivities without a uniform lower bound (including unbounded $\sigma \in L^{3/2}(\Omega)$). Every theorem is stated with explicit hypotheses and boundary cases, proved analytically (apart from numerically evaluated extremal constants and finite-radius cylindrical-harmonic quadrature where explicitly labeled), and cross-checked against three-dimensional volume-integral, axisymmetric, exact Bessel/Wait multipole, and semi-analytic computations together with five open published benchmark domains.

\subsection{Physical Scope, Conventions, and Operator Framework}
\label{subsec:framework}

Throughout this paper, we work in linear, non-hysteretic three-dimensional magnetoquasistatic electrodynamics in infinite free space $\R^3$ with vacuum permeability $\mu_0 > 0$ (displacement current neglected, $\omega L/c \ll 1$). Time-harmonic fields follow the \emph{peak-phasor convention}
\begin{equation}
\mathbf{F}(\xvec, t) = \mathrm{Re}\bigl(\mathbf{F}(\xvec)\,e^{-i\omega t}\bigr), \qquad \omega \ge 0.
\label{eq:phasor}
\end{equation}
Let $\Omega \subset \R^3$ be a nonempty bounded open set (possibly disconnected, non-convex, or multiply connected with arbitrary first Betti number $\beta_1(\Omega) \ge 0$). Whenever boundary traces or smooth boundary perturbations are invoked (specifically in Theorem~\ref{thm:tau1}(b) and in the remark on surface sheets in Step~2.1), $\partial\Omega$ is assumed Lipschitz (or smooth for shape derivatives); Theorems~\ref{thm:tau1}(a), \ref{thm:semicircle}(a)--(b), \ref{thm:shielding}(a), and \ref{thm:permeable} require only that $\Omega$ be a nonempty bounded open set (with Theorem~\ref{thm:shielding}(b)--(c) also extending to arbitrary unbounded open sets in $\R^3\setminus B_d(\xvec_0)$), with no boundary smoothness required. Let $\bsigma : \Omega \to \R^{3\times 3}_{\mathrm{sym}}$ be measurable and uniformly elliptic:
\begin{equation}
0 < \sigma_{\min} I_3 \preceq \bsigma(\xvec) \preceq \sigma_{\max} I_3 \quad \text{for a.e. } \xvec \in \Omega,
\label{eq:sigma_elliptic}
\end{equation}
and write $\sigma(\xvec) := \|\bsigma(\xvec)\|_{\mathrm{op}}$. (Uniform ellipticity~\eqref{eq:sigma_elliptic} is assumed for the compact spectral operator $\Top_\mu$ below and throughout Theorems~\ref{thm:semicircle}--\ref{thm:permeable} and Theorem~\ref{thm:tau1}(b); in the variational ceilings of Theorem~\ref{thm:tau1}(a1)--(a2), the uniform lower bound $\sigma_{\min} > 0$---and in (a2), the upper bound $\sigma_{\max}$---is relaxed to measurable positive-definite $\bsigma$ with $\sigma \in L^\infty(\Omega)$ or $\sigma \in L^{3/2}(\Omega)$, where the variational supremum $\tau_{\mathrm{sup}}(\Omega,\bsigma)$ is defined without invoking compactness or a discrete spectrum.) Let $\bmu : \R^3 \to \R^{3\times 3}_{\mathrm{sym}}$ be measurable with $\bmu(\xvec) = \mu_0 I_3$ outside a bounded region and
\begin{equation}
\mu_0 I_3 \preceq \bmu(\xvec) \preceq \mu_0 \mu_{r,\max} I_3 \quad \text{for a.e. } \xvec \in \R^3 \qquad (\mu_{r,\max} \ge 1).
\label{eq:mu_elliptic}
\end{equation}

By the Weyl--Helmholtz orthogonal decomposition \cite{DautrayLions1990}, $L^2(\Omega;\C^3) = \Hdiv(\Omega) \oplus \overline{\nabla H^1(\Omega)}$, where the closed Hilbert space of weakly divergence-free, tangentially confined currents is
\begin{equation}
\Hdiv(\Omega) := \left\{ \Jvec \in L^2(\Omega;\C^3) : \int_\Omega \Jvec\cdot\nabla\phi\,d\xvec = 0 \;\;\forall\,\phi \in H^1(\Omega;\C) \right\},
\label{eq:Hdiv}
\end{equation}
with $L^2$-inner product $\langle \mathbf{u}, \mathbf{v}\rangle = \int_\Omega \mathbf{u}^*\cdot\mathbf{v}\,d\xvec$ and orthogonal projection $\PH : L^2(\Omega;\C^3) \to \Hdiv(\Omega)$. Extending any $\Jvec \in \Hdiv(\Omega)$ by zero outside $\Omega$ yields a globally divergence-free distribution $\overline{\Jvec} := \Jvec \mathbf{1}_\Omega$ ($\nabla\cdot\overline{\Jvec} = 0$ in $\mathcal{D}'(\R^3)$). Crucially, on every connected component $\Omega_c \subset \Omega$, testing~\eqref{eq:Hdiv} with the single-valued coordinate function $\phi(\xvec) = x_i\mathbf{1}_{\Omega_c} \in H^1(\Omega)$ enforces the exact zero-mean identity
\begin{equation}
\int_{\Omega_c} J_i(\xvec)\,d\xvec = 0 \qquad (i = 1, 2, 3),
\label{eq:zero_mean}
\end{equation}
\emph{independent of topology} ($\beta_1(\Omega_c)$).

We define the bounded, self-adjoint, strictly coercive resistivity operator $\Rop : \Hdiv(\Omega) \to \Hdiv(\Omega)$ by
\begin{equation}
\Rop\Jvec := \PH(\bsigma^{-1}\Jvec), \qquad \sigma_{\max}^{-1} I \preceq \Rop \preceq \sigma_{\min}^{-1} I.
\label{eq:Rop}
\end{equation}
For $\bmu \equiv \mu_0 I_3$, the magnetostatic Biot--Savart inductance operator $\Lop_0 : \Hdiv(\Omega) \to \Hdiv(\Omega)$ is
\begin{equation}
(\Lop_0\Jvec)(\xvec) := \PH\!\left(\frac{\mu_0}{4\pi}\int_\Omega \frac{\Jvec(\yvec)}{|\xvec-\yvec|}\,d\yvec\right) = \PH\bigl(\Avec[\Jvec]\bigr),
\label{eq:L0}
\end{equation}
where $\Avec[\Jvec]$ satisfies $\nabla\cdot\Avec[\Jvec] = 0$ and $-\Delta\Avec[\Jvec] = \mu_0\overline{\Jvec}$ in $\R^3$, so $\Bvec[\Jvec] = \nabla\times\Avec[\Jvec] \in L^2(\R^3;\C^3)$ obeys
\begin{equation}
\langle \Jvec, \Lop_0\Jvec\rangle = \frac{1}{\mu_0}\int_{\R^3} |\Bvec[\Jvec]|^2\,d\xvec > 0 \qquad (\forall\,\Jvec \in \Hdiv(\Omega)\setminus\{\mathbf{0}\}).
\label{eq:L0_pos}
\end{equation}
For general $\bmu(\xvec)$ satisfying~\eqref{eq:mu_elliptic}, $\Lop_\mu\Jvec := \PH(\Avec_\mu[\Jvec])$, where $\Avec_\mu[\Jvec] \in \dot{H}^1(\R^3;\C^3)$ is the unique Coulomb-gauged weak solution of $\nabla\times(\bmu^{-1}\nabla\times\Avec_\mu) = \overline{\Jvec}$ in $\R^3$, satisfying $\langle \Jvec, \Lop_\mu\Jvec\rangle = \int_{\R^3} \Bvec_\mu^*\cdot\bmu^{-1}\Bvec_\mu\,d\xvec > 0$. By Hilbert--Schmidt compactness of the Newtonian kernel on bounded $\Omega$ \cite{ReedSimonI} and Kelvin comparison (Theorem~\ref{thm:permeable}(a)), the transformed spectral operator (written $\Top_0$ when $\bmu \equiv \mu_0 I_3$)
\begin{equation}
\Top_\mu := \Rop^{-1/2}\Lop_\mu\Rop^{-1/2} : \Hdiv(\Omega) \to \Hdiv(\Omega)
\label{eq:Tmu}
\end{equation}
is compact, self-adjoint, strictly positive definite, and real (preserving real-valued fields). It admits a complete orthonormal real eigenbasis $\{\psi_n\}_{n=1}^\infty \subset \Hdiv(\Omega)$ with positive eddy-current decay times
\begin{equation}
\tau_1(\Omega,\bsigma,\bmu) \ge \tau_2(\Omega,\bsigma,\bmu) \ge \cdots > 0, \qquad \lim_{n\to\infty}\tau_n = 0, \qquad \tau_1 = \sup_{\Jvec \in \Hdiv(\Omega)\setminus\{\mathbf{0}\}} \frac{\langle \Jvec, \Lop_\mu\Jvec\rangle}{\langle \Jvec, \Rop\Jvec\rangle}.
\label{eq:tau_def}
\end{equation}

Under an external time-harmonic current source $\Jvec_{\mathrm{ext}}$ supported disjointly from $\overline{\Omega}$ producing the magnetostatic vector potential $\Avec_0$ ($\nabla\times(\bmu^{-1}\nabla\times\Avec_0) = \Jvec_{\mathrm{ext}}$), Faraday's law $\Evec = i\omega(\Avec_0 + \Avec_{\mathrm{eddy}}) - \nabla\phi$ combined with Ohm's law $\Jvec = \bsigma\Evec$ and projected via $\PH$ (which annihilates $-\nabla\phi$ identically and renders $\mathbf{a}_0 := \PH(\Avec_0)$ strictly gauge-invariant even when $\beta_1(\Omega) > 0$) yields the exact infinite-space MQS operator equation
\begin{equation}
(\Rop - i\omega\Lop_\mu)\Jvec = i\omega\mathbf{a}_0 \iff (I - i\omega\Top_\mu)\tilde{\Jvec} = i\omega\tilde{\mathbf{a}}_0,
\label{eq:mqs_op}
\end{equation}
where $\tilde{\Jvec} := \Rop^{1/2}\Jvec$ and $\tilde{\mathbf{a}}_0 := \Rop^{-1/2}\mathbf{a}_0$. Since $\Top_\mu \succ 0$, $(I - i\omega\Top_\mu)$ is boundedly invertible for every $\omega \in \R$ with $\|(I - i\omega\Top_\mu)^{-1}\| \le 1$. Under the peak-phasor convention~\eqref{eq:phasor}, the time-averaged Joule dissipation and (for $\bmu \equiv \mu_0 I_3$) time-averaged induced magnetic energy are
\begin{equation}
P(\omega) := \frac{1}{2}\langle \Jvec, \Rop\Jvec\rangle = \frac{1}{2}\int_\Omega \Jvec^*\cdot\bsigma^{-1}\Jvec\,d\xvec, \qquad W_{\mathrm{ind}}(\omega) := \frac{1}{4}\langle \Jvec, \Lop_0\Jvec\rangle = \frac{1}{4\mu_0}\int_{\R^3} |\Bvec_{\mathrm{ind}}|^2\,d\xvec.
\label{eq:P_W_def}
\end{equation}
The time-averaged high-frequency Meissner exclusion energy is $W_\infty := \lim_{\omega\to\infty} W_{\mathrm{ind}}(\omega) = \frac{1}{4}\|\Lop_0^{-1/2}\mathbf{a}_0\|^2$ (for $\mathbf{a}_0 \in \mathrm{Dom}(\Lop_0^{-1/2})$), corresponding to static peak exclusion energy $U_\infty^{\mathrm{DC}} = 2 W_\infty$. For thermal magnetic-field fluctuations $\delta B_{\ehat}(\xvec_0, t)$, the single-sided power spectral density $S_B^{(f)}(\xvec_0, f)$ [$\mathrm{T}^2/\mathrm{Hz}$] over $f = \omega/(2\pi) \in [0,\infty)$ is normalized by $\langle \delta B_{\ehat}(\xvec_0)^2\rangle = \int_0^\infty S_B^{(f)}(\xvec_0, f)\,df$, with angular-frequency density $S_B^{(\omega)}(\xvec_0,\omega) = S_B^{(f)}(\xvec_0, \omega/(2\pi))/(2\pi)$ [$\mathrm{T}^2/(\mathrm{rad\,s}^{-1})$].

\subsection{Statements of the Five Main Theorems}
\label{subsec:theorems}

The five theorems follow with their hypotheses. Where a quantity is defined in a proof, the theorem names the step. Table~\ref{tab:summary} summarizes their structure, scaling laws, and sharp realizations.

\begin{theorem}[3D Eddy-Current Spectral Ceiling and Anti-Faber--Krahn Theorem]
\label{thm:tau1}
Let $\Omega \subset \R^3$ be any nonempty bounded open set of volume $|\Omega| = V = \frac{4\pi}{3} R_{\mathrm{vol}}^3$ with $\bmu \equiv \mu_0 I_3$ and measurable symmetric positive-definite conductivity $\bsigma(\xvec)$ ($\sigma(\xvec) := \|\bsigma(\xvec)\|_{\mathrm{op}}$). Define the finite-dissipation admissible subspace $\mathcal{D}(\Omega,\bsigma) := \{\Jvec \in \Hdiv(\Omega) : \int_\Omega \Jvec^*\cdot\bsigma^{-1}\Jvec\,d\xvec < \infty\}$ and the variational Rayleigh supremum
\begin{equation}
\tau_{\mathrm{sup}}(\Omega,\bsigma) := \sup\left\{\frac{\langle \Jvec, \Lop_0\Jvec\rangle}{\int_\Omega \Jvec^*\cdot\bsigma^{-1}\Jvec\,d\xvec} : \Jvec \in \mathcal{D}(\Omega,\bsigma)\setminus\{\mathbf{0}\}\right\}
\end{equation}
(with the convention $\tau_{\mathrm{sup}}(\Omega,\bsigma) := 0$ if $\mathcal{D}(\Omega,\bsigma) = \{\mathbf{0}\}$; whenever $\bsigma$ is uniformly elliptic as in Section~\ref{subsec:framework}, $\mathcal{D}(\Omega,\bsigma) = \Hdiv(\Omega)$ is nontrivial and $\tau_{\mathrm{sup}}(\Omega,\bsigma)$ coincides with the attained principal eddy-current decay eigenvalue $\tau_1(\Omega,\bsigma)$). Let $B_{R_{\mathrm{vol}}}$ denote the solid ball of radius $R_{\mathrm{vol}}$ with uniform scalar conductivity $\sigma_{\max}$, whose principal eddy-current decay time is $\tau_1(B_{R_{\mathrm{vol}}}, \sigma_{\max}) = \mu_0\sigma_{\max} R_{\mathrm{vol}}^2 / \pi^2$.
\begin{enumerate}
    \item[(a1)] \emph{(Universal bounded-conductivity volume ceiling)} If $\bsigma(\xvec) \preceq \sigma_{\max} I_3$ a.e.\ in $\Omega$, then for every topology (arbitrary $\beta_1(\Omega)$, number of connected components, and aspect ratio),
    \begin{equation}
    \tau_{\mathrm{sup}}(\Omega,\bsigma) \;\le\; \frac{1}{3}\left(\frac{2}{\pi^2}\right)^{2/3}\mu_0\sigma_{\max} V^{2/3} \;\approx\; 2.94934\,\tau_1(B_{R_{\mathrm{vol}}},\sigma_{\max}),
    \label{eq:thm1_sob}
    \end{equation}
    and sharpening via hybrid Riesz--Talenti--Sobolev splitting yields the tighter universal ceiling
    \begin{equation}
    \tau_{\mathrm{sup}}(\Omega,\bsigma) \;\le\; C_{\mathrm{univ}}\,\tau_1(B_{R_{\mathrm{vol}}},\sigma_{\max}) \;<\; 2.5249\,\tau_1(B_{R_{\mathrm{vol}}},\sigma_{\max}) \;<\; 0.2559\,\mu_0\sigma_{\max} R_{\mathrm{vol}}^2,
    \label{eq:thm1_hybrid}
    \end{equation}
    where $C_{\mathrm{univ}} = 2.52484594\ldots$ is the unique maximum on $(0,1)$ of $h(a) = 4\theta(a)^{2/3}a + 4(1-\theta(a))^{2/3}(1-a)$ with $\theta(a) = (1-a)/(1-a+\gamma a)$ and $\gamma = \bigl(\frac{\pi^2}{12}(16/(3\pi))^{2/3}\bigr)^{3/2} = 1.2662708\ldots$.
    \item[(a2)] \emph{(Unbounded heterogeneous $L^{3/2}$-conductance ceiling)} If $\sigma \in L^{3/2}(\Omega)$ (without requiring $\sigma \in L^\infty(\Omega)$), then
    \begin{equation}
    \tau_{\mathrm{sup}}(\Omega,\bsigma) \;\le\; \frac{1}{3}\left(\frac{4}{\pi^2}\right)^{2/3}\mu_0\|\sigma\|_{L^{3/2}(\Omega)}.
    \label{eq:thm1_L32}
    \end{equation}
    \item[(b)] \emph{(Exact 3D Anti-Faber--Krahn theorem)} For uniform scalar conductivity $\bsigma = \sigma I_3$ ($\sigma > 0$), the solid ball $B_{R_{\mathrm{vol}}}$ does \emph{not} maximize $\tau_1(\Omega)$ at fixed volume:
    \begin{enumerate}
        \item[(b1)] For concentric hollow spherical shells $S_\eta = \{a < |\xvec| < b\}$ of fixed volume $V = \frac{4\pi}{3}R_{\mathrm{vol}}^3$ with $\eta = a/b \in (0,1)$ and $b = R_{\mathrm{vol}}(1-\eta^3)^{-1/3}$, the lowest $\ell=1$ toroidal decay time $\tau_1^{(\ell=1,\mathrm{tor})}(S_\eta) = \mu_0\sigma/k(\eta)^2$ (the longest one among currents of the form $J_\phi(r)\sin\theta\,\phihat$, which provides the exact lower bound $\tau_1(S_\eta) \ge \tau_1^{(\ell=1,\mathrm{tor})}(S_\eta)$) is given by the smallest positive root of $(3-(ka)^2)\sin(k(b-a)) + 3(ka)\cos(k(b-a)) = 0$, obeys
        \begin{equation}
        \frac{\tau_1^{(\ell=1,\mathrm{tor})}(S_\eta)}{\tau_1(B_{R_{\mathrm{vol}}})} = 1 + \frac{2}{3}\eta^3 - \frac{2\pi^4}{45}\eta^5 + O(\eta^6) \qquad (\eta \to 0^+),
        \label{eq:thm1_shell}
        \end{equation}
        is strictly unimodal on $(0,1)$, strictly exceeds $1$ for \emph{every} $0 < \eta < \eta_c = 0.544633236\ldots$ (and is $< 1$ for $\eta > \eta_c$), and attains its unique global maximum at $\eta^* = 0.3988213\ldots$ with $\tau_1(S_{\eta^*}) \ge \tau_1^{(\ell=1,\mathrm{tor})}(S_{\eta^*}) = 1.01298960\ldots\,\tau_1(B_{R_{\mathrm{vol}}})$.
        \item[(b2)] Under any smooth volume-preserving quadrupolar (ellipsoidal) perturbation $\Omega_\delta$ of $B_{R_{\mathrm{vol}}}$ with semi-axes $a_k = R_{\mathrm{vol}}(1 + \delta_k + O(|\delta|^2))$ ($\delta_1+\delta_2+\delta_3 = 0$; any smooth volume-preserving perturbation sharing the first-order quadrupolar normal velocity $h'(\rhat) = \sum_{k=1}^3 \delta_k \hat{x}_k^2$, with $\hat{x}_k$ the components of $\rhat$, yields the same matrix of first-order shifts, by Hadamard's formula, as the affine triaxial ellipsoid family in Step~1.6), the three-fold degenerate $\ell=1$ dipole triplet splits linearly as
        \begin{equation}
        \tau^{(k)}(\Omega_\delta) = \tau_1(B_{R_{\mathrm{vol}}})\left(1 - \frac{2}{5}\delta_k + O(|\delta|^2)\right) \qquad (k = 1, 2, 3),
        \label{eq:thm1_jt}
        \end{equation}
        so $\tau_1(\Omega_\delta) = \tau_1(B_{R_{\mathrm{vol}}})\bigl(1 + \frac{2}{5}\max_k(-\delta_k) + O(|\delta|^2)\bigr) > \tau_1(B_{R_{\mathrm{vol}}})$ for every sufficiently small $\delta \neq \mathbf{0}$. Thus the solid ball is a strict conical \emph{local minimum} of $\tau_1$ among volume-preserving near-spherical ellipsoids.
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}[All-Skin-Depth Semicircle, Sum Rule, and Continuum Induction-Heating Ceiling]
\label{thm:semicircle}
Let $\Omega \subset \R^3$ satisfy Section~\ref{subsec:framework} with $\bmu \equiv \mu_0 I_3$ and let an external time-harmonic source disjoint from $\overline{\Omega}$ produce a fixed, frequency-independent spatial profile $\Avec_{\mathrm{ext}} \in L^2(\Omega;\C^3)$ ($\mathbf{a} := \PH(\Avec_{\mathrm{ext}})$) with finite Meissner exclusion energy
\begin{equation}
W_\infty := \frac{1}{4}\sup_{\Jvec \in \Hdiv(\Omega)\setminus\{\mathbf{0}\}} \frac{|\langle \mathbf{a}, \Jvec\rangle|^2}{\langle \Jvec, \Lop_0\Jvec\rangle} < \infty.
\label{eq:Winf_var}
\end{equation}
\begin{enumerate}
    \item[(a)] \emph{(All-skin-depth semicircle, finite-$\tau_1$ sharpening, and sum rule)} For every $\omega > 0$,
    \begin{equation}
    P(\omega)^2 \;\le\; 4\omega^2 W_{\mathrm{ind}}(\omega)\bigl(W_\infty - W_{\mathrm{ind}}(\omega)\bigr), \qquad P(\omega) \;\le\; \omega W_\infty,
    \label{eq:thm2_semi}
    \end{equation}
    \begin{equation}
    W_{\mathrm{ind}}(\omega) \;\le\; \frac{\tau_1(\Omega)}{2}\,P(\omega), \qquad P(\omega) \;\le\; \frac{2\omega^2\tau_1(\Omega)}{1+\omega^2\tau_1(\Omega)^2}\,W_\infty \quad (\text{whenever } \omega\tau_1(\Omega) \le 1),
    \label{eq:thm2_tau1}
    \end{equation}
    and for fixed frequency-independent $\Avec_{\mathrm{ext}}$, the conductivity-independent broadband absorption sum rule holds identically:
    \begin{equation}
    \int_0^\infty \frac{P(\omega)}{\omega^2}\,d\omega \;=\; \pi W_\infty.
    \label{eq:thm2_sumrule}
    \end{equation}
    Equality holds in the semicircle~\eqref{eq:thm2_semi} at $\omega > 0$ if and only if all excited eigenmodes $\psi_n$ of $\Top_0$ (those with $\langle\psi_n,\Rop^{-1/2}\mathbf{a}\rangle \neq 0$) share a single decay time $\tau_n = \tau_*$ (or $W_\infty = 0$); equality holds in $P(\omega) \le \omega W_\infty$ if and only if additionally $\omega\tau_* = 1$ (or $W_\infty = 0$). (As proved in Step~5.3 of Section~\ref{sec:proof5}, exact single-mode excitation with $W_\infty > 0$ is obstructed in a finite-thickness volume conductor driven by a disjoint external source, so equality is approached in lumped or thin-shell limits rather than attained by a finite-thickness volume body.)
    \item[(b)] \emph{(Continuum 3D coil--workpiece induction-heating efficiency ceiling)} Let $\Omega_c, \Omega_w \subset \R^3$ be disjoint bounded open non-magnetic conductors ($\overline{\Omega_c}\cap\overline{\Omega_w} = \emptyset$, $\bmu \equiv \mu_0 I_3$) with uniformly elliptic $\bsigma_c, \bsigma_w$, and let $\Lop_{cc}, \Lop_{ww}, \Lop_{wc}$ be the self and mutual Biot--Savart operators on $\Hdiv(\Omega_c)\oplus\Hdiv(\Omega_w)$, and $\Rop_c, \Rop_w$ the resistivity operators~\eqref{eq:Rop} of the two bodies. Define the purely geometric magnetic coupling coefficient $\kappa(\Omega_c,\Omega_w) \in [0, 1)$ as the operator norm of the bounded extension of $\Lop_{ww}^{-1/2}\Lop_{wc}\Lop_{cc}^{-1/2}$. Then for every coil current $\Jvec_c \in \Hdiv(\Omega_c)$ driving induced workpiece current $\Jvec_w = (\Rop_w - i\omega\Lop_{ww})^{-1}(i\omega\Lop_{wc}\Jvec_c)$ with powers $P_c = \frac{1}{2}\langle \Jvec_c, \Rop_c\Jvec_c\rangle$ and $P_w = \frac{1}{2}\langle \Jvec_w, \Rop_w\Jvec_w\rangle$,
    \begin{equation}
    P_w \;\le\; \kappa(\Omega_c,\Omega_w)^2\,\tau_1(\Omega_c)\,\Phi\bigl(\omega,\tau_1(\Omega_w)\bigr)\,P_c, \qquad \Phi(\omega,\tau) := \begin{cases} \dfrac{\omega^2\tau}{1+\omega^2\tau^2}, & \omega\tau \le 1, \\[6pt] \dfrac{\omega}{2}, & \omega\tau > 1. \end{cases}
    \label{eq:thm2_ih_mult}
    \end{equation}
    Consequently, whenever $P_c > 0$, the heating efficiency $\eta_{\mathrm{IH}}(\omega) := P_w/(P_c+P_w)$ obeys the continuum ceiling whose outer envelope is strictly independent of workpiece conductivity:
    \begin{equation}
    \eta_{\mathrm{IH}}(\omega) \;\le\; \frac{\kappa^2\tau_1(\Omega_c)\,\Phi(\omega,\tau_1(\Omega_w))}{1 + \kappa^2\tau_1(\Omega_c)\,\Phi(\omega,\tau_1(\Omega_w))} \;\le\; \frac{\frac{1}{2}\omega\kappa^2\tau_1(\Omega_c)}{1 + \frac{1}{2}\omega\kappa^2\tau_1(\Omega_c)},
    \label{eq:thm2_ih_eta}
    \end{equation}
    attained with exact equality in the lumped two-loop circuit model at $\omega\tau_w = 1$, where $\tau_w$ is the decay time of the workpiece loop.
\end{enumerate}
\end{theorem}

\begin{theorem}[Broadband Magnetic Shielding, Cryogenic Floor, and Thermal Johnson-Noise Limits]
\label{thm:shielding}
Let $\Omega \subset \R^3$ satisfy Section~\ref{subsec:framework}, let $\xvec_0 \notin \overline{\Omega}$ be an observation point at clearance $d := \mathrm{dist}(\xvec_0,\Omega) > 0$, let $B_d(\xvec_0)$ be the open ball of radius $d$ around $\xvec_0$, and let $\ehat \in S^2$. Let $\Avec_{\mathrm{dip}}(\xvec) := \frac{\mu_0}{4\pi}\frac{\ehat\times(\xvec-\xvec_0)}{|\xvec-\xvec_0|^3}$ be the unit magnetic-dipole potential at $\xvec_0$, with $r := |\xvec-\xvec_0|$ and $\sin\theta := |\ehat\times(\xvec-\xvec_0)|/r$. Define the geometric dipole factor
\begin{equation}
G_\sigma(\Omega;\xvec_0,\ehat) := \int_\Omega \Avec_{\mathrm{dip}}(\xvec)\cdot\bsigma(\xvec)\Avec_{\mathrm{dip}}(\xvec)\,d\xvec \;\le\; \frac{\mu_0^2\sigma_{\max}}{16\pi^2}\min\!\left(\frac{|\Omega|}{d^4},\;\frac{8\pi}{3d}\right).
\label{eq:Gsigma}
\end{equation}
\begin{enumerate}
    \item[(a)] \emph{(Causal broadband shielding Bode--Fano sum rule)} Let $\Omega$ (with $\bmu \succeq \mu_0 I_3$ and $\bmu \equiv \mu_0 I_3$ in an open neighborhood of $\xvec_0$, possibly perforated) be illuminated by an external source with a fixed frequency-independent spatial profile $\Avec_0(\xvec)$ that is real-valued up to a common frequency-independent phase and satisfies $B_0 := \ehat\cdot\Bvec_{\mathrm{ext}}(\xvec_0) \neq 0$, where $\Bvec_{\mathrm{ext}}$ is the field of the source without the shield and $\Bvec_{\mathrm{tot}}$ the total field with it, defining complex transmission $T(\omega) := \ehat\cdot\Bvec_{\mathrm{tot}}(\xvec_0)/B_0$ (which obeys Schwarz symmetry $T(-\omega^*) = T(\omega)^*$) and shielding factor $\SF_{\ehat}(\omega) := |T(\omega)|^{-1}$ (assuming $T(\omega) \neq 0$ on $\R$, $T(0) \neq 0$, and $\tau_{\mathrm{eff}} := \frac{1}{i}T'(0)/T(0) \in \R$). Because $T$ is automatically a bounded analytic function on the upper half-plane $\C_+ := \{\mathrm{Im}\,\omega > 0\}$, written $T \in H^\infty(\C_+)$, for any bounded MQS shield (Step~3.2, so $\ln^+|T(\omega)| = O(1) = o(|\omega|)$ holds unconditionally in $\overline{\C_+}$),
    \begin{equation}
    \int_0^\infty \frac{\ln\bigl(\SF_{\ehat}(\omega)/\SF_{\ehat}(0)\bigr)}{\omega^2}\,d\omega \;\le\; \frac{\pi}{2}\,\tau_{\mathrm{eff}}(\Omega;\xvec_0,\ehat),
    \label{eq:thm3_bode}
    \end{equation}
    with equality when additionally $|\ln|T(\omega)|| = o(|\omega|)$ uniformly as $|\omega|\to\infty$ in $\overline{\C_+}$ (for example, when $|\ln|T(\omega)||$ stays bounded, as one expects for perforated shields, or grows like $|\omega|^{1/2}$, as one expects for closed shells from the skin effect; the condition implies at most finitely many zeros in $\C_+$ and rules out singular exponential inner factors) if and only if $T(\omega)$ has no zeros in $\C_+$ (minimum phase). (For general complex multi-phase excitations lacking Schwarz symmetry, $\mathrm{Im}\,\tau_{\mathrm{eff}}$ can be nonzero so the one-sided integrand carries an odd $\omega^{-1}$ term; the symmetrized / Cauchy principal-value integral $\frac{1}{2}\mathrm{p.v.}\int_{-\infty}^\infty \omega^{-2}\ln(\SF_{\ehat}(\omega)/\SF_{\ehat}(0))\,d\omega = \int_0^\infty (2\omega^2)^{-1}\ln[\SF_{\ehat}(\omega)\SF_{\ehat}(-\omega)/\SF_{\ehat}(0)^2]\,d\omega \le \frac{\pi}{2}\mathrm{Re}\,\tau_{\mathrm{eff}}$ converges and holds identically.) For non-magnetic enclosures ($\bmu \equiv \mu_0 I_3$, $\SF_{\ehat}(0)=1$) in a uniform external field $\Bvec_{\mathrm{ext}} = B_0\ehat$,
    \begin{equation}
    |\tau_{\mathrm{eff}}(\Omega;\xvec_0,\ehat)| \;\le\; \frac{\mu_0\sigma_{\max}}{8\pi}\sqrt{\left(\int_\Omega \frac{\sin^2\theta}{r^4}\,d\xvec\right)\left(\int_\Omega r^2\sin^2\theta\,d\xvec\right)},
    \label{eq:thm3_taueff}
    \end{equation}
    saturated asymptotically in the concentric uniform-scalar-conductivity thin spherical-shell limit (thickness $h$ with $h/R \to 0$ at fixed inner radius $R$ and sheet conductance $\Sigma = \sigma h$).
    \item[(b)] \emph{(Universal cryogenic shielding dissipation floor)} For any non-magnetic conductor ($\bmu \equiv \mu_0 I_3$), any external excitation, and any $\omega > 0$, the time-averaged dissipation $P_{\mathrm{diss}}(\omega)$ required to sustain peak-phasor induced field $\Bvec_{\mathrm{ind}}(\xvec_0)$ obeys
    \begin{equation}
    P_{\mathrm{diss}}(\omega) \;\ge\; \frac{|\ehat\cdot\Bvec_{\mathrm{ind}}(\xvec_0)|^2}{2 G_\sigma(\Omega;\xvec_0,\ehat)} \;\ge\; \frac{3\pi d}{\mu_0^2\sigma_{\max}}\,|\ehat\cdot\Bvec_{\mathrm{ind}}(\xvec_0)|^2.
    \label{eq:thm3_cryo}
    \end{equation}
    Under either a uniform incident field aligned with $\ehat$ or a centered $\ehat$-aligned dipole located at $\xvec_0$, the exact-domain floor $|\ehat\cdot\Bvec_{\mathrm{ind}}|^2/(2G_\sigma)$ is saturated asymptotically at every $\omega > 0$ in the uniform-scalar-conductivity thin spherical-shell limit ($h/d \to 0$ at fixed inner radius $d$ and $\Sigma = \sigma h$), while the universal clearance floor $\frac{3\pi d}{\mu_0^2\sigma_{\max}}|\ehat\cdot\Bvec_{\mathrm{ind}}|^2$ is approached sharply within the bounded-domain class along concentric uniform-scalar shells $\{d < r < b\}$ by taking first $\omega \downarrow 0$ under a centered $\ehat$-aligned dipole located at $\xvec_0$ and then $b \to \infty$.
    \item[(c)] \emph{(Thermal magnetic Johnson-noise limits and shielding--noise trade-off)} For any non-magnetic conductor $\Omega \subset \R^3\setminus B_d(\xvec_0)$ at uniform temperature $T$ (not to be confused with the transmission $T(\omega)$ of Part~(a)) in the idealized all-frequency classical MQS equipartition model ($\hbar\omega \ll k_B T$, with modal thermal currents interpreted via modal truncation; its infinite-band variance identity is conditional on this classical model):
    \begin{enumerate}
        \item[(c1)] \emph{Conductivity-independent variance sum rule:}
        \begin{equation}
        \left\langle \delta B_{\ehat}(\xvec_0)^2\right\rangle \;=\; 2 k_B T\, U_\infty^{\mathrm{DC}}(\Omega,\Avec_{\mathrm{dip}}) \;=\; 4 k_B T\, W_\infty(\Omega,\Avec_{\mathrm{dip}}) \;\le\; \frac{\mu_0 k_B T}{2\pi d^3},
        \label{eq:thm3_var}
        \end{equation}
        where $W_\infty(\Omega,\Avec_{\mathrm{dip}})$ is~\eqref{eq:Winf_var} with $\mathbf{a} = \PH(\Avec_{\mathrm{dip}})$ and $U_\infty^{\mathrm{DC}} = 2W_\infty$. The variance is strictly independent of $\bsigma(\xvec)$, and the bound is saturated identically by any closed spherical shell $\{d < r < b\}$ ($b > d$, thin or thick).
        \item[(c2)] \emph{Frequency-resolved universal noise ceiling:} For every frequency $f = \omega/(2\pi) > 0$,
        \begin{equation}
        S_B^{(f)}(\xvec_0, f) \;\le\; \min\!\left(S_B^{(f)}(\xvec_0, 0),\;\frac{2\langle \delta B_{\ehat}(\xvec_0)^2\rangle}{\omega}\right) \;\le\; \min\!\left(\frac{2\mu_0^2\sigma_{\max}k_B T}{3\pi d},\;\frac{\mu_0 k_B T}{\pi\omega d^3}\right)
        \label{eq:thm3_psd}
        \end{equation}
        (equivalently $S_B^{(\omega)}(\xvec_0,\omega) \le \mu_0 k_B T/(2\pi^2\omega d^3)$), with the AC ceiling $\mu_0 k_B T/(\pi\omega d^3)$ saturated asymptotically at $\omega\tau_{\mathrm{sh}} = 1$, $\tau_{\mathrm{sh}} := \frac{1}{3}\mu_0\Sigma d$, in the uniform-scalar-conductivity thin spherical-shell limit ($h/d \to 0$ at fixed inner radius $d$ and $\Sigma = \sigma h$).
        \item[(c3)] \emph{Sharp shielding--noise--dissipation trade-off:} For any excitation at any $\omega > 0$ (peak-phasor $|\ehat\cdot\Bvec_{\mathrm{ind}}|$),
        \begin{equation}
        |\ehat\cdot\Bvec_{\mathrm{ind}}(\xvec_0)|^2 \;\le\; \frac{S_B^{(f)}(\xvec_0, 0)}{2 k_B T}\,P_{\mathrm{diss}}(\omega),
        \label{eq:thm3_tradeoff}
        \end{equation}
        saturated asymptotically at every $\omega > 0$ in the uniform-scalar-conductivity electrically thin spherical-shell limit ($h/d \to 0$ at fixed inner radius $d$ and fixed sheet conductance $\Sigma = \sigma h$, or fixed $\sigma$, so $h/\delta \to 0$) under either a uniform incident field aligned with $\ehat$ or a centered $\ehat$-aligned dipole located at $\xvec_0$ (for RMS field $B_{\mathrm{ind,rms}}^2 = \frac{1}{2}|\ehat\cdot\Bvec_{\mathrm{ind}}|^2$, the prefactor is $S_B^{(f)}(\xvec_0, 0)/(4 k_B T)$).
    \end{enumerate}
\end{enumerate}
Moreover, Parts~(b) and~(c) hold directly for any unbounded open non-magnetic conductor $\Omega \subset \R^3\setminus B_d(\xvec_0)$ with uniformly elliptic $\bsigma$ (such as an infinite conducting plate or half-space): Part~(b) holds for every finite-dissipation current $\Jvec$ ($\int_\Omega \Jvec^*\cdot\bsigma^{-1}\Jvec\,d\xvec < \infty$), and Part~(c) holds on the confined finite-magnetic-energy current space $\mathcal{H}_0 := \overline{\mathcal{Q}(\Omega)}^{L^2(\Omega)} \subset \Hdiv(\Omega)$ ($\mathcal{Q}(\Omega) := \{\Jvec \in \Hdiv(\Omega) : \exists\,\Bvec[\Jvec] \in L^2(\R^3;\C^3)\text{ with }\nabla\cdot\Bvec[\Jvec] = 0,\ \nabla\times\Bvec[\Jvec] = \mu_0\overline{\Jvec}\text{ in }\mathcal{D}'(\R^3)\}$, imposing~\eqref{eq:Hdiv} so zero-thickness insulating cuts are respected and coinciding with $\Hdiv(\Omega)$ on every bounded open set and on infinite plates/half-spaces) via the spectral resolution of the associated (possibly unbounded) nonnegative self-adjoint operator $\Top_0 \ge 0$, with $S_B^{(f)}(\xvec_0, f)$ defined by Callen--Welton reciprocity from the driven dipole response and $U_\infty^{\mathrm{DC}}(\Omega,\Avec_{\mathrm{dip}}) := \frac{1}{2}\sup_{\Jvec\in\mathcal{Q}(\Omega)\setminus\{\mathbf{0}\}} |\langle \Avec_{\mathrm{dip}},\Jvec\rangle|^2 \allowbreak / q_0[\Jvec]$, where $q_0[\Jvec] := \mu_0^{-1}\int_{\R^3}|\Bvec[\Jvec]|^2\,d\xvec$.
\end{theorem}

\begin{theorem}[3D Electrodynamic Levitation Laws, Power Floor, and Golden-Ratio Law]
\label{thm:eds}
Consider a rigid non-magnetic external magnet/coil assembly in $\{z > 0\}$ translating at steady velocity $\mathbf{v} = v\xhat$ ($v > 0$) above an $x$-translation-invariant non-magnetic conducting track $\Omega = \R_x \times \Sigma_{yz}$ ($\Sigma_{yz} \subset \{z \le 0\}$, $\bmu \equiv \mu_0 I_3$, uniformly elliptic $\bsigma = \bsigma(y,z)$; with zero net DC axial current $\int_{\Sigma_{yz}} J_x = 0$ at $k_x = 0$). Let $F_{\mathrm{lift}}(v), F_{\mathrm{drag}}(v)$, and $P_{\mathrm{diss}}(v) = v F_{\mathrm{drag}}(v)$ denote the steady vertical lift, longitudinal drag, and Joule power---taken total if $(x,y)$-localized (with finite transverse spectral energy $\iint \kappa\,dw < \infty$, where $\kappa$ is the horizontal wavenumber of Part~(a) and $dw$ the spectral measure of Steps~4.1 and~4.2), per unit $x$-length if $x$-periodic (or single-harmonic) over a bounded cross-section $\Sigma_{yz}$ or $x$-periodic and $y$-localized over a stratified track, or per unit horizontal $(x,y)$-area for a plane $(k_x,k_y)$ harmonic over a laterally infinite stratified track $\R_y\times[-h,0]$. Where the limit exists, $F_{\mathrm{lift}}(\infty) := \lim_{v\to\infty}F_{\mathrm{lift}}(v)$.
\begin{enumerate}
    \item[(a)] \emph{(Arbitrary 3D multi-harmonic magnet over stratified track)} If $\Sigma_{yz} = \R_y \times [-h, 0]$ ($h \in (0,\infty]$) with scalar $\sigma = \sigma(z) > 0$, let $\hat{\Bvec}_{\mathrm{ext}}(k_x,k_y)$ be the $(x,y)$-Fourier spectrum of the magnet on $z = 0$ ($\kappa := \sqrt{k_x^2+k_y^2}$) with active moving support $\mathcal{K}_+ := \mathrm{supp}(\hat{\Bvec}_{\mathrm{ext}})\cap\{k_x \neq 0\}$ (if $\mathcal{K}_+ = \emptyset$, no eddy currents are induced and $F_{\mathrm{drag}} = F_{\mathrm{lift}} = P_{\mathrm{diss}} \equiv 0$; assume $\mathcal{K}_+ \neq \emptyset$) and set $\gamma_{\mathrm{ang}} := \sup_{(k_x,k_y)\in\mathcal{K}_+} \frac{k_x^2}{k_x^2+k_y^2} \le 1$. Then $0 \le F_{\mathrm{lift}}(v) \le F_{\mathrm{lift}}(\infty) < \infty$ for all $v > 0$, and
    \begin{equation}
    F_{\mathrm{drag}}(v)^2 \;\le\; \gamma_{\mathrm{ang}}\,F_{\mathrm{lift}}(v)\bigl(F_{\mathrm{lift}}(\infty) - F_{\mathrm{lift}}(v)\bigr), \qquad \sup_{v>0} F_{\mathrm{drag}}(v) \;\le\; \frac{\sqrt{\gamma_{\mathrm{ang}}}}{2}\,F_{\mathrm{lift}}(\infty),
    \label{eq:thm4_semi}
    \end{equation}
    \begin{equation}
    \int_0^\infty \frac{F_{\mathrm{drag}}(v)}{v}\,dv \;\le\; \frac{\pi}{2}\sqrt{\gamma_{\mathrm{ang}}}\,F_{\mathrm{lift}}(\infty) \;\le\; \frac{\pi}{2}\,F_{\mathrm{lift}}(\infty).
    \label{eq:thm4_int}
    \end{equation}
    \item[(b)] \emph{(Arbitrary 3D finite-width rail dichotomy)}
    \begin{enumerate}
        \item[(b1)] For any bounded open cross-section $\Sigma_{yz} \subset \{z \le 0\}$ (with zero normal current understood weakly as in Section~\ref{subsec:framework}) or laterally infinite scalar stratified track $\R_y\times[-h,0]$ and any 3D magnet, the exact conductivity-independent drag-work invariant holds in terms of the positive Meissner-energy spectral measure $dw(k_x,\tau)$ on $(0,\infty)\times(0,\infty)$ (discrete in $k_x$ for $x$-periodic or single-harmonic sources; absolutely continuous $dw(k_x,\tau) = d\mu_{k_x}(\tau)\,dk_x$ with slice energy density $w_\infty(k_x) = \int_0^\infty d\mu_{k_x}(\tau)$ for localized sources):
        \begin{equation}
        \int_0^\infty \frac{F_{\mathrm{drag}}(v)}{v}\,dv \;=\; \pi\iint_{(0,\infty)\times(0,\infty)} k_x\,dw(k_x,\tau) \qquad \left(=\; \pi\int_0^\infty k_x w_\infty(k_x)\,dk_x\right),
        \label{eq:thm4_gen_int}
        \end{equation}
        and if the excitation is a single $(k_x, k_y)$ harmonic ($k_x \neq 0$),~\eqref{eq:thm4_semi}--\eqref{eq:thm4_int} hold with $\gamma_{\mathrm{ang}} = k_x^2/(k_x^2+k_y^2)$ for every bounded cross-section $\Sigma_{yz} \subset \{z \le 0\}$ and every uniformly elliptic anisotropic $\bsigma(y,z)$ (with forces taken per unit $x$-length), as well as for any laterally infinite scalar stratified track $\R_y\times[-h,0]$ (with forces taken per unit horizontal area).
        \item[(b2)] \emph{(Exact finite-radius 3D MQS off-axis counterexample)} For a nonzero $x$-oriented magnetic dipole $\mathbf{m} = m_0\xhat$ ($m_0 \neq 0$) at $(0, y_0, z_0)$ ($z_0 > 0$) translating parallel to a homogeneous scalar circular conducting cylinder $\Omega = \R_x \times \{\rho < r_w\}$ ($\bsigma = \sigma I_3$, constant $\sigma > 0$) of any fixed finite radius $r_w > 0$ centered on $(y = 0, z = -r_w)$ (lying strictly in $\{z \le 0\}$) with radial offset $\rho_0 = \sqrt{y_0^2 + (z_0+r_w)^2} > r_w$ and elevation $\sin\alpha := (z_0+r_w)/\rho_0 \in (r_w/\rho_0, 1]$, exact reflection symmetry across the wire--dipole plane (under which $\mathbf{m}$ is odd and the quadratic Lorentz force is even) forces $F_{\mathrm{lift}}(v) = \sin\alpha\,F_\rho(v)$ identically, where $F_\rho$ is the component of the force on the dipole that points radially away from the cylinder axis, while $F_{\mathrm{drag}}(v)$ and $F_\rho(v)$ depend only on $(\rho_0, r_w, \sigma, v)$ via the exact cylindrical-harmonic MQS solution (Step~4.3). Consequently, $F_{\mathrm{drag}}(v)^2 / [F_{\mathrm{lift}}(v)(F_{\mathrm{lift}}(\infty)-F_{\mathrm{lift}}(v))] = c(r_w/\rho_0, V)/\sin^2\alpha$ (with $V := \mu_0\sigma r_w^2 v/\rho_0$ and the ratio $c$ of Step~4.3, which does not depend on $\alpha$), violating the lift-only semicircle already at finite radius (for example, by numerical evaluation of the exact series, $118.98 > 1$ at $r_w/\rho_0 = 0.01$, $\sin\alpha = 0.05$, $z_0 = 0.04\rho_0 > 0$; $29.69 > 1$ at $r_w/\rho_0 = 0.05$, $\sin\alpha = 0.10$, $z_0 = 0.05\rho_0 > 0$) and diverging as $r_w/\rho_0 \to 0^+$ (at fixed $V > 0$) and $\sin\alpha \to 0^+$ (with base ratio $c(0^+, V^*) = 0.297508$ at the drag maximum $V^* = 3.0044$ of a thin wire, both computed numerically, and subsequently $c(0^+, V) \to \frac{285}{728} \approx 0.3915$ as $V \to 0^+$, so in the thin-wire low-speed regime violation begins near $\sin\alpha \approx 0.626$).
    \end{enumerate}
    \item[(c)] \emph{(Minimum levitation power floor over laterally infinite stratified tracks)} Under the hypotheses of Part~(a) ($\Sigma_{yz} = \R_y\times[-h,0]$, scalar $\sigma(z) > 0$, $\mathcal{K}_+ \neq \emptyset$) with sheet conductance $\Sigma_{\mathrm{sheet}} := \int_{-h}^0 \sigma(z)\,dz \in (0,\infty]$ and spectral cutoff $\kappa_{\min} := \inf_{(k_x,k_y)\in\mathcal{K}_+}\sqrt{k_x^2+k_y^2} \ge 0$, for every speed $v > 0$ and every ratio $\delta/h$ (a harmonic $k_x$ drives the track at the frequency $\omega = |k_x|v$, with skin depth $\delta = \sqrt{2/(\omega\mu_0\sigma)}$),
    \begin{equation}
    P_{\mathrm{diss}}(v) \;\ge\; \max\!\left(\frac{2}{\mu_0\Sigma_{\mathrm{sheet}}},\;\frac{\kappa_{\min}}{\mu_0\sigma_{\max}}\right) F_{\mathrm{lift}}(v)
    \label{eq:thm4_pfloor}
    \end{equation}
    (interpreting $2/(\mu_0\infty) = 0$ for $h = \infty$), saturated asymptotically in the electrically thin-sheet limit $\kappa h \to 0$ with $h/\delta = \sqrt{\omega\mu_0\sigma/2}\,h \to 0$ (whereas for a homogeneous uniform-conductivity half-space $h = \infty$, every single mode obeys $P_{\mathrm{diss}}/F_{\mathrm{lift}} = 2u\kappa/(\mu_0\sigma) \ge 2\kappa/(\mu_0\sigma)$ with $u = \mathrm{Re}\sqrt{1-is} \ge 1$ and $s = \mu_0\sigma |k_x| v/\kappa^2$, doubling the half-space floor to $2\kappa_{\min}/(\mu_0\sigma)$, which is approached as $v\downarrow 0$ for any single wavenumber $\kappa = \kappa_{\min}$, while multi-harmonic spectra with modal high-speed lift weights $A_j := F_{\mathrm{lift},j}(\infty) > 0$ obey $\lim_{v\downarrow 0} P_{\mathrm{diss}}/F_{\mathrm{lift}} = \frac{2}{\mu_0\sigma}\frac{\sum_j A_j k_{x,j}^2/\kappa_j^3}{\sum_j A_j k_{x,j}^2/\kappa_j^4} \ge \frac{2\kappa_{\min}}{\mu_0\sigma}$ when these spectral moments exist).
    \item[(d)] \emph{(Exact golden-ratio half-space peak-drag law and finite-slab non-monotonicity)} For a nonzero single longitudinal harmonic ($\kappa = k_x = k > 0$, $k_y = 0$, $F_{\mathrm{lift}}(\infty) > 0$) over a homogeneous uniform-conductivity half-space ($h = \infty$, constant scalar $\sigma > 0$; note that stratified half-spaces can exceed $\varphi^{-5/2}$ up to $1/2$), letting $s := \mu_0\sigma v/k$ and $\varphi := (1+\sqrt{5})/2$,
    \begin{equation}
    \max_{v>0}\frac{F_{\mathrm{drag}}(v)}{F_{\mathrm{lift}}(\infty)} \;=\; \varphi^{-5/2} \;=\; 0.3002831060\ldots,
    \label{eq:thm4_phi}
    \end{equation}
    attained uniquely at $s^* = 2\varphi^{3/2} = 4.11634205\ldots$, where $F_{\mathrm{lift}}(s^*)/F_{\mathrm{lift}}(\infty) = \varphi^{-2} = 0.38196601\ldots$, while $\int_0^\infty v^{-1}F_{\mathrm{drag}}\,dv = \frac{\pi}{2}F_{\mathrm{lift}}(\infty)$ identically (for an oblique single harmonic with $k_y \neq 0$, the peak ratio scales by $|k_x|/\kappa$). For finite uniform-conductivity slabs ($0 < kh < \infty$), the optimized peak obeys the large-$kh$ envelope asymptotic
    \begin{equation}
    \max_{v>0}\frac{F_{\mathrm{drag}}(v,h)}{F_{\mathrm{lift}}(\infty)} = \varphi^{-5/2} + 2\varphi^{-3}e^{-2\varphi kh}\cos\!\bigl(2\varphi^{1/2}kh + \theta_*\bigr) + O\!\bigl((kh)^2 e^{-4\varphi kh}\bigr),
    \end{equation}
    with a constant phase $\theta_*$ given in Step~4.5, proving analytically that it oscillates infinitely often strictly above and below $\varphi^{-5/2}$ as $kh\to\infty$; numerical optimization locates the first dip below $\varphi^{-5/2}$ at $0.2989896\ldots$ near $kh = 1.6978$ and subsequent overshoot at $0.300308$ near $kh = 2.8984$ ($0.300306$ at $kh = 3.0$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Permeable--Conductive Duality, Shifted Semicircle, and Crossover Law]
\label{thm:permeable}
Let $\Omega \subset \R^3$ satisfy Section~\ref{subsec:framework} with uniformly elliptic $\bsigma(\xvec) \succ 0$ and symmetric $\bmu(\xvec)$ obeying $\mu_0 I_3 \preceq \bmu(\xvec) \preceq \mu_0\mu_{r,\max} I_3$ a.e.\ ($\bmu = \mu_0 I_3$ outside a bounded region). Part~(a) below holds unconditionally without any drive assumption. For Parts~(b)--(d), let a fixed external coil disjoint from $\overline{\Omega}$ carry an impressed current $\Jvec_{\mathrm{ext}}(\xvec) = I\,\mathbf{j}_{\mathrm{ext}}(\xvec)$ with peak current $I > 0$ and a \emph{fixed, frequency-independent} normalized spatial current profile $\mathbf{j}_{\mathrm{ext}}$ (independent of $\omega \ge 0$), with vector potential $\Avec_{\mathrm{vac}}$ and field $\Bvec_{\mathrm{vac}} = \nabla\times\Avec_{\mathrm{vac}}$ in vacuum, having nonzero coupling to $\Omega$ ($\PH(\Avec_{\mathrm{vac}}|_\Omega) \neq \mathbf{0}$, e.g.\ $\Bvec_{\mathrm{vac}}|_\Omega \not\equiv \mathbf{0}$ or nonzero linked vacuum coil flux, and $\Delta L_\infty > 0$, which holds automatically whenever $\bmu \equiv \mu_0 I_3$ outside $\Omega$ and $\PH(\Avec_{\mathrm{vac}}|_\Omega) \neq \mathbf{0}$), producing coil inductance $L(\omega) := -\mathrm{Im}\,Z(\omega)/\omega$ (where $Z$ is the coil impedance in the presence of the body), vacuum self-inductance $L_{\mathrm{vac}}$, magnetostatic inductance $L(0) = L_{\mathrm{vac}} + \Delta L_0$ ($\Delta L_0 \ge 0$), and high-frequency Meissner inductance $L(\infty) = L_{\mathrm{vac}} - \Delta L_\infty$ (independent of $\bmu|_\Omega$). Set $W_{\mathrm{para}} := \frac{1}{4}\Delta L_0 I^2 \ge 0$, $W_{\mathrm{dia}} := \frac{1}{4}\Delta L_\infty I^2 > 0$, $W_{\mathrm{net}}(\omega) := \frac{1}{4}(L_{\mathrm{vac}} - L(\omega)) I^2 \in [-W_{\mathrm{para}}, W_{\mathrm{dia}}]$, and $\mathcal{S}_0 := \lim_{\omega\to 0} P(\omega)/\omega^2 = \frac{1}{2}\langle \mathbf{a}_0, \Rop^{-1}\mathbf{a}_0\rangle > 0$ (guaranteed positive once $W_{\mathrm{para}} + W_{\mathrm{dia}} > 0$).
\begin{enumerate}
    \item[(a)] \emph{(Kelvin Loewner monotonicity)} $\Lop_0 \preceq \Lop_\mu \preceq \mu_{r,\max}\Lop_0$ on $\Hdiv(\Omega)$, and every eddy-current decay time satisfies
    \begin{equation}
    \tau_n(\Omega,\bsigma,\mu_0) \;\le\; \tau_n(\Omega,\bsigma,\bmu) \;\le\; \mu_{r,\max}\,\tau_n(\Omega,\bsigma,\mu_0) \qquad (\forall\,n \ge 1).
    \label{eq:thm5_kelvin}
    \end{equation}
    \item[(b)] \emph{(Shifted semicircle and ferromagnetic absorption sum rule)} For every $\omega > 0$,
    \begin{equation}
    P(\omega)^2 \;\le\; 4\omega^2\bigl(W_{\mathrm{net}}(\omega) + W_{\mathrm{para}}\bigr)\bigl(W_{\mathrm{dia}} - W_{\mathrm{net}}(\omega)\bigr), \qquad P(\omega) \;\le\; \omega\bigl(W_{\mathrm{para}} + W_{\mathrm{dia}}\bigr),
    \label{eq:thm5_semi}
    \end{equation}
    \begin{equation}
    \int_0^\infty \frac{P(\omega)}{\omega^2}\,d\omega \;=\; \pi\bigl(W_{\mathrm{para}} + W_{\mathrm{dia}}\bigr).
    \label{eq:thm5_sumrule}
    \end{equation}
    \item[(c)] \emph{(Universal paramagnetic-to-diamagnetic inductance crossover law)} Whenever $W_{\mathrm{para}} > 0$ and $W_{\mathrm{dia}} > 0$, there exists a unique crossover frequency $\omega_* \in (0,\infty)$ at which $W_{\mathrm{net}}(\omega_*) = 0$, marking the transition from paramagnetic inductance enhancement ($L(\omega) > L_{\mathrm{vac}}$) to diamagnetic inductance reduction ($L(\omega) < L_{\mathrm{vac}}$). When $\bmu \equiv \mu_0 I_3$ outside $\Omega$ (no external magnetic inclusions), in the small-body dipolar limit at body center $\xvec_0$, where the body has the magnetic moment $\mathbf{M}(\omega)\Bvec_0(\xvec_0)$ with a symmetric complex polarizability tensor $\mathbf{M}(\omega)$, under a spatially varying, common-phase (standing, single-coil) applied field $\Bvec_0(\xvec) = e^{i\phi_0}\Bvec_{\mathrm{real}}(\xvec)$ (constant phase $\phi_0 \in \R$) with $\nabla|\Bvec_{\mathrm{real}}|^2|_{\xvec_0} \neq \mathbf{0}$: if $\Bvec_{\mathrm{real}}(\xvec_0)$ is an eigenvector of $\mathrm{Re}\,\mathbf{M}(\omega_*)$ at $\xvec_0$, the time-averaged dipole force vanishes at $\omega_*$ ($\mathbf{F}(\omega_*) = \mathbf{0}$); if moreover $\Bvec_{\mathrm{real}}(\xvec_0)$ remains an eigenvector of $\mathrm{Re}\,\mathbf{M}(\omega)$, with eigenvalue $\lambda_k(\omega)$, across a neighborhood of $\omega_*$ (automatic for any isotropic body, or along a frequency-independent symmetry axis of an anisotropic body), then $\mathbf{F}(\omega) = \frac{1}{4}\lambda_k(\omega)\,\nabla|\Bvec_{\mathrm{real}}|^2|_{\xvec_0}$ strictly reverses sign across $\omega_*$ from attraction to repulsion. For multi-phase fields with spatial phase gradients (which, for an isotropic body with $\mathbf{M} = \alpha I_3$, can add a dissipative phase-gradient force $\frac{1}{2}\mathrm{Im}(\alpha)\,\mathrm{Im}(\Bvec_0^*\cdot\partial_i\Bvec_0)$ at $\mathrm{Re}\,\alpha = 0$ whenever the weighted contraction $\mathrm{Im}(\Bvec_0^*\cdot\partial_i\Bvec_0)$ is nonzero), general misaligned anisotropic bodies, or external magnetic inclusions, inductance and force crossovers can differ. At $\omega_*$,
    \begin{equation}
    P(\omega_*) \;\le\; 2\omega_*\sqrt{W_{\mathrm{para}}\,W_{\mathrm{dia}}}, \qquad \omega_* \;\ge\; \max\!\left(\frac{1}{\tau_1(\Omega,\bsigma,\bmu)}\sqrt{\frac{W_{\mathrm{para}}}{W_{\mathrm{dia}}}},\;\;\frac{4 W_{\mathrm{para}}}{\mathcal{S}_0}\right).
    \label{eq:thm5_cross}
    \end{equation}
    Conditionally, the first lower bound is saturated if all excited spectral weight lies on the global principal decay time $\tau_1$, and the second simultaneously when additionally $W_{\mathrm{para}} = W_{\mathrm{dia}}$ (approached in lumped-circuit limits; exact single-mode excitation is obstructed in finite-thickness volume conductors with a disjoint external source, Step~5.3).
    \item[(d)] \emph{(Exact high-$\mu_r$ isolated-sphere crossover limit)} For an isolated homogeneous permeable conducting sphere $B_R$ of radius $R$, conductivity $\sigma$, and relative permeability $\mu_r > 1$ in a vacuum exterior ($\bmu \equiv \mu_0 I_3$ outside $B_R$) under a uniform AC magnetic field $\Bvec_0$, let $\omega_*(\mu_r)$ be the crossover frequency, at which the real part of the dipole polarizability of the sphere vanishes. Then
    \begin{equation}
    \lim_{\mu_r\to\infty}\frac{\omega_*(\mu_r)\,\mu_0\sigma R^2}{\mu_r} \;=\; \frac{9+\sqrt{17}}{4} \;=\; 3.2807764064\ldots.
    \label{eq:thm5_sphere}
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Summary of the five 3D MQS laws proved in Theorems~\ref{thm:tau1}--\ref{thm:permeable}, their scope, exact constants or invariants, and sharp realizations. Abbreviations: bdd., bounded; inv., invariant; strat., stratified; loc.\ vac., vacuum permeability near $\xvec_0$; sym., symmetrized; cond., conditional; num., numerical.}
\label{tab:summary}
\footnotesize
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Thm.} & \textbf{Scope} & \textbf{Key Law / Exact Constant} & \textbf{Sharp Realization / Counter-Result} \\
\midrule
Thm.~\ref{thm:tau1} & Bounded, $\bmu\equiv\mu_0 I_3$ & $\tau_{\mathrm{sup}} \le 2.5249\,\tau_1(B_{R_{\mathrm{vol}}},\sigma_{\max})$; $\frac{1}{3}(4/\pi^2)^{2/3}\mu_0\|\sigma\|_{3/2}$ & Anti-Faber--Krahn: ball local min (ellipsoids); torus $+26.4\%$ (num.) \\
Thm.~\ref{thm:semicircle} & Bounded, $\bmu\equiv\mu_0 I_3$ & $P^2 \le 4\omega^2 W_{\mathrm{ind}}(W_\infty-W_{\mathrm{ind}})$; $\frac{P_w}{P_c} \le \kappa^2\tau_{1c}\Phi$ & Exact in lumped two-loop model at $\omega\tau_w = 1$ \\
Thm.~\ref{thm:shielding} & Bounded (fixed profile, loc.\ vac.\ at $\xvec_0$; $\bmu\equiv\mu_0 I_3$ \& unbdd.\ for b,c) & Common-phase: $\int_0^\infty\omega^{-2}\ln\frac{\SF}{\SF_0}d\omega \le \frac{\pi}{2}\tau_{\mathrm{eff}}$ (sym.\ for complex); $S_B^{(f)} \le \frac{\mu_0 k_B T}{\pi\omega d^3}$ & Closed shell (var., exact); thin-shell limit (AC, asymp.) \\
Thm.~\ref{thm:eds} & $x$-inv.\ track, $\bmu\equiv\mu_0 I_3$ (bdd./strat.\ inv.; scalar strat.\ floor) & Stratified: $P_{\mathrm{diss}} \ge \max(\frac{2}{\mu_0\Sigma_{\mathrm{sheet}}},\frac{\kappa_{\min}}{\mu_0\sigma_{\max}})F_{\mathrm{lift}}$; homog.\ half-space (1 long.\ mode): $\varphi^{-5/2}$ & Thin sheet ($\kappa h, h/\delta\to 0$); off-axis wire counterex. \\
Thm.~\ref{thm:permeable} & Bounded, $\bmu\succeq\mu_0 I_3$, fixed profile \& $\Delta L_\infty>0$ for (b)--(d) ($W_{\mathrm{para}},W_{\mathrm{dia}}>0$ for $\omega_*$) & $\omega_* \ge \max(\tau_1^{-1}\sqrt{W_{\mathrm{para}}/W_{\mathrm{dia}}}, 4W_{\mathrm{para}}/\mathcal{S}_0)$ & Cond.\ single-mode (lumped); isolated sphere (vac.\ ext., unif.) $\frac{9+\sqrt{17}}{4}$ \\
\bottomrule
\end{tabularx}
\end{table}

\section{Proof of Theorem~\ref{thm:tau1}: Universal \texorpdfstring{$\tau_1(\Omega)$}{tau1(Omega)} Ceiling and Anti-Faber--Krahn Theorem}
\label{sec:proof1}

\noindent\textbf{Step 1.1 (Ball benchmark $\tau_1(B_R) = \mu_0\sigma R^2/\pi^2$).}
On $B_R$ with uniform scalar conductivity $\sigma$, expand any $\Jvec \in \Hdiv(B_R)$ in vector spherical harmonics: toroidal modes $\Jvec = f(r)\,\mathbf{L} Y_{\ell m}$ and poloidal modes $\Jvec = \nabla\times(h(r)\,\mathbf{L} Y_{\ell m})$ ($\ell \ge 1$). For toroidal modes, $\Avec[\Jvec] = g(r)\,\mathbf{L} Y_{\ell m}$ satisfies $(\frac{1}{r^2}\partial_r(r^2\partial_r) - \frac{\ell(\ell+1)}{r^2})g = -\mu_0 f$ in $r < R$ and $g(r) \propto r^{-\ell-1}$ in $r > R$. Setting $f = \sigma\tau^{-1}g$ gives $g(r) = j_\ell(kr)$ with $k^2 = \mu_0\sigma/\tau$. Continuity of $g$ and $g'$ at $r=R$ requires $kR j_\ell'(kR) + (\ell+1)j_\ell(kR) = 0$. Using the spherical Bessel identity $x j_\ell'(x) + (\ell+1)j_\ell(x) = x j_{\ell-1}(x)$, this reduces to $j_{\ell-1}(kR) = 0$. For poloidal modes with $h(R) = 0$ (enforcing $\Jvec\cdot\nvec = 0$), $\Bvec[\Jvec]$ vanishes identically outside $B_R$, giving $j_\ell(kR) = 0$. Across all $\ell \ge 1$, the smallest positive zero of $j_{\ell-1}$ and $j_\ell$ is the first zero of $j_0(x) = \sin(x)/x$, namely $x = \pi$ at $\ell = 1$ (toroidal, multiplicity $3$: $m \in \{-1,0,1\}$), yielding $\tau_1(B_R) = \mu_0\sigma R^2/\pi^2$.

\medskip\noindent\textbf{Step 1.2 (Componentwise zero-mean decomposition).}
Splitting any complex $\Jvec = \Jvec_R + i\Jvec_I \in \Hdiv(\Omega)$ into real and imaginary parts gives $\langle \Jvec, \Lop_0\Jvec\rangle = \langle \Jvec_R, \Lop_0\Jvec_R\rangle + \langle \Jvec_I, \Lop_0\Jvec_I\rangle$ and $\int_\Omega \Jvec^*\cdot\bsigma^{-1}\Jvec\,d\xvec = \int_\Omega \Jvec_R\cdot\bsigma^{-1}\Jvec_R\,d\xvec + \int_\Omega \Jvec_I\cdot\bsigma^{-1}\Jvec_I\,d\xvec$ (since $\Lop_0$ and $\bsigma$ are real symmetric), so the variational Rayleigh supremum $\tau_{\mathrm{sup}}(\Omega,\bsigma)$ over complex $\Hdiv(\Omega)$ equals the supremum over real $\Hdiv(\Omega)$ even without assuming $\sigma_{\min} > 0$. Let $\Jvec \in \Hdiv(\Omega)\setminus\{\mathbf{0}\}$ be real-valued with $\int_\Omega \Jvec\cdot\bsigma^{-1}\Jvec\,d\xvec < \infty$. Writing $(\Nop_\Omega u)(\xvec) := \frac{1}{4\pi}\int_\Omega \frac{u(\yvec)}{|\xvec-\yvec|}\,d\yvec$, we have
\begin{equation}
\langle \Jvec, \Lop_0\Jvec\rangle = \mu_0 \sum_{i=1}^3 \langle J_i, \Nop_\Omega J_i\rangle, \qquad \int_\Omega \Jvec\cdot\bsigma^{-1}\Jvec\,d\xvec \ge \sum_{i=1}^3 \int_\Omega \sigma(\xvec)^{-1} J_i(\xvec)^2\,d\xvec.
\label{eq:comp_split}
\end{equation}
By~\eqref{eq:zero_mean}, each Cartesian component $u = J_i \in L^2(\Omega;\R)$ satisfies $\int_\Omega u\,d\xvec = 0$, independent of $\beta_1(\Omega)$ and of the number of connected components of $\Omega$.

\medskip\noindent\textbf{Step 1.3 (Proof of Part~(a2): unbounded $L^{3/2}$-conductance ceiling).}
By the sharp three-dimensional Talenti--Sobolev inequality \cite{Talenti1976,Lieb1983,LiebLoss2001}, $\|\phi\|_{L^6(\R^3)} \le S_3\|\nabla\phi\|_{L^2(\R^3)}$ for all $\phi \in \dot{H}^1(\R^3)$ with $S_3^2 = \frac{1}{3}(4/\pi^2)^{2/3}$. By $L^6$--$L^{6/5}$ duality and $\langle u, \Nop_\Omega u\rangle = \sup_{\phi \in \dot{H}^1(\R^3)\setminus\{0\}} \langle u, \phi\rangle^2 / \|\nabla\phi\|_{L^2(\R^3)}^2$,
\begin{equation}
\langle u, \Nop_\Omega u\rangle \;\le\; S_3^2 \|u\|_{L^{6/5}(\Omega)}^2.
\label{eq:dual_sob}
\end{equation}
Applying H\"older's inequality with conjugate exponents $(5/2, 5/3)$ to $|u|^{6/5} = \sigma^{3/5}(\sigma^{-1/2}|u|)^{6/5}$ yields
\begin{equation}
\int_\Omega |u|^{6/5}\,d\xvec \;\le\; \left(\int_\Omega \sigma^{3/2}\,d\xvec\right)^{2/5}\left(\int_\Omega \sigma^{-1} u^2\,d\xvec\right)^{3/5} \implies \|u\|_{L^{6/5}(\Omega)}^2 \;\le\; \|\sigma\|_{L^{3/2}(\Omega)}\int_\Omega \sigma^{-1} u^2\,d\xvec.
\end{equation}
Combining with~\eqref{eq:comp_split} and~\eqref{eq:dual_sob} gives $\langle \Jvec, \Lop_0\Jvec\rangle \le S_3^2\mu_0\|\sigma\|_{L^{3/2}(\Omega)}\int_\Omega \Jvec\cdot\bsigma^{-1}\Jvec\,d\xvec$, proving~\eqref{eq:thm1_L32}.

\medskip\noindent\textbf{Step 1.4 (Proof of Part~(a1): zero-mean Sobolev and hybrid Riesz--Talenti--Sobolev ceilings).}
Assume now $\bsigma(\xvec) \preceq \sigma_{\max} I_3$ a.e.\ in $\Omega$, so $\int_\Omega \Jvec\cdot\bsigma^{-1}\Jvec\,d\xvec \ge \sigma_{\max}^{-1}\|\Jvec\|_{L^2(\Omega)}^2$. Take any nonzero real $u \in L^2(\Omega)$ with $\|u\|_{L^2(\Omega)} = 1$ and $\int_\Omega u\,d\xvec = 0$. Decompose $u = u_+ - u_-$ with $u_\pm := \max(\pm u, 0) \ge 0$ supported on disjoint sets $\Omega_+ = \{u > 0\}$ and $\Omega_- = \{u < 0\}$ of volumes $V_+ + V_- \le V$. Enlarging $\Omega_-$ inside $\Omega\setminus\Omega_+$ if necessary, write $V_+ = \theta V$ and $V_- = (1-\theta)V$ with $\theta \in (0,1)$, set $a := \|u_+\|_{L^2}^2 \in (0,1)$ ($1-a = \|u_-\|_{L^2}^2$), and let $M := \int_{\Omega_+} u_+ = \int_{\Omega_-} u_- > 0$.

First, since the Newtonian kernel $(4\pi|\xvec-\yvec|)^{-1} > 0$ pointwise and $u_\pm \ge 0$, the cross-term $\langle u_+, \Nop u_-\rangle \ge 0$ can be dropped:
\begin{equation}
\langle u, \Nop_\Omega u\rangle = \langle u_+, \Nop_{\Omega_+} u_+\rangle + \langle u_-, \Nop_{\Omega_-} u_-\rangle - 2\langle u_+, \Nop u_-\rangle \;\le\; \langle u_+, \Nop_{\Omega_+} u_+\rangle + \langle u_-, \Nop_{\Omega_-} u_-\rangle.
\label{eq:pos_drop}
\end{equation}
Second, Cauchy--Schwarz on $\Omega_+$ and $\Omega_-$ enforces
\begin{equation}
M^2 \;\le\; \min\bigl(V_+ a,\; V_-(1-a)\bigr) = V m(\theta, a), \qquad m(\theta, a) := \min\bigl(\theta a,\;(1-\theta)(1-a)\bigr) \le a(1-a).
\label{eq:mean_cs}
\end{equation}
Third, combining~\eqref{eq:dual_sob} with $L^1$--$L^2$ H\"older interpolation ($\|u_\pm\|_{6/5}^2 \le \|u_\pm\|_1^{4/3}\|u_\pm\|_2^{2/3}$) gives
\begin{equation}
\langle u_+, \Nop_{\Omega_+} u_+\rangle \le S_3^2 M^{4/3} a^{1/3}, \qquad \langle u_-, \Nop_{\Omega_-} u_-\rangle \le S_3^2 M^{4/3}(1-a)^{1/3}.
\label{eq:sob_pm}
\end{equation}
Summing~\eqref{eq:sob_pm} and using $M^2 \le V a(1-a)$ yields $\langle u, \Nop_\Omega u\rangle \le S_3^2 V^{2/3}[a(1-a)]^{2/3}(a^{1/3}+(1-a)^{1/3})$. Writing $a = \frac{1}{2}(1+t)$, both $a(1-a)$ and $a^{1/3}+(1-a)^{1/3}$ are strictly concave even functions of $t \in (-1,1)$, uniquely maximized at $t=0$ ($a = 1/2$), where $[a(1-a)]^{2/3}(a^{1/3}+(1-a)^{1/3}) = 2^{-2/3}$. Thus $\langle u, \Nop_\Omega u\rangle \le 2^{-2/3}S_3^2 V^{2/3} = \frac{1}{3}(2/\pi^2)^{2/3}V^{2/3}$, proving~\eqref{eq:thm1_sob}.

Fourth, by Riesz's rearrangement inequality \cite{LiebLoss2001,PolyaSzego1951} applied separately to $u_+ \ge 0$ on $\Omega_+$ and $u_- \ge 0$ on $\Omega_-$, and the exact scalar Newtonian ground state on a ball of radius $R$, $\lambda_1^{\mathrm{scalar}}(B_R) = 4R^2/\pi^2$ (attained by $j_0(\pi r/(2R))$), we simultaneously have
\begin{equation}
\langle u_+, \Nop_{\Omega_+} u_+\rangle \le \frac{4 R_{\mathrm{vol}}^2}{\pi^2}\theta^{2/3} a, \qquad \langle u_-, \Nop_{\Omega_-} u_-\rangle \le \frac{4 R_{\mathrm{vol}}^2}{\pi^2}(1-\theta)^{2/3}(1-a).
\label{eq:riesz_pm}
\end{equation}
Normalizing by $R_{\mathrm{vol}}^2/\pi^2$ and setting $K_S := \pi^2 S_3^2(4\pi/3)^{2/3} = \frac{\pi^2}{3}(16/(3\pi))^{2/3} = 4.6817806\ldots > 4$, combining~\eqref{eq:sob_pm} and~\eqref{eq:riesz_pm} gives
\begin{align}
\frac{\pi^2}{R_{\mathrm{vol}}^2}\langle u, \Nop_\Omega u\rangle \;\le\; H(\theta, a) :=\;& \min\bigl(4\theta^{2/3}a,\;K_S m^{2/3}a^{1/3}\bigr) \nonumber\\
&+ \min\bigl(4(1-\theta)^{2/3}(1-a),\;K_S m^{2/3}(1-a)^{1/3}\bigr).
\end{align}
By $(\theta,a)\mapsto(1-\theta,1-a)$ symmetry, restrict to $\theta+a \le 1$, where $m(\theta,a) = \theta a$. Since $K_S > 4$, $K_S(\theta a)^{2/3}a^{1/3} > 4\theta^{2/3}a$, so the first minimum equals $4\theta^{2/3}a$ identically. Define the intersection curve where the two arguments of the second minimum coincide:
\begin{equation}
4(1-\theta)^{2/3}(1-a) = K_S\theta^{2/3}a^{2/3}(1-a)^{1/3}
\iff \frac{(1-\theta)(1-a)}{\theta a} = \left(\frac{K_S}{4}\right)^{3/2} =: \gamma,
\end{equation}
where $\gamma = 1.2662708\ldots > 1$, yielding $\theta(a) = (1-a)/(1-a+\gamma a) \in (0,1-a)$. On the lower sub-region $0 < \theta \le \theta(a)$, $H(\theta,a) = 4\theta^{2/3}a + K_S\theta^{2/3}a^{2/3}(1-a)^{1/3}$ is strictly increasing in $\theta$, so its supremum is attained on the curve $\theta = \theta(a)$. On the upper sub-region $\theta(a) \le \theta \le 1-a$, both Riesz terms are active, so $H(\theta,a) = 4\theta^{2/3}a + 4(1-\theta)^{2/3}(1-a)$ is \emph{affine in $a$} for every fixed $\theta \in (0,1)$; hence its maximum over $a$ is attained at an endpoint of the $a$-interval, namely either on the curve $\theta = \theta(a)$ or on the diagonal boundary $\theta + a = 1$. On the diagonal $\theta + a = 1$, $H(1-a,a) = 4[(1-a)^{2/3}a + a^{2/3}(1-a)] \le 4\cdot 2^{-2/3} = 2^{4/3} = 2.5198421\ldots$ (which matches the exact two-equal-balls value of \cite{Rozenblum2016}). On the curve $\theta = \theta(a)$, writing $h(a)/4 = f_\gamma(a) + f_{1/\gamma}(1-a)$ with $f_g(a) := a\bigl(\frac{1-a}{1-a+ga}\bigr)^{2/3}$ gives
\begin{equation}
f_g''(a) = -\frac{2g\bigl(ga + 6(1-a)\bigr)}{9(1-a)^2(1-a+ga)^2}\left(\frac{1-a}{1-a+ga}\right)^{2/3} < 0 \qquad (\forall\, a \in (0,1),\; g > 0),
\end{equation}
proving analytically that $h(a)$ is strictly concave on $(0,1)$; since $h'(0.4663) = +6.181\times 10^{-4} > 0 > h'(0.46634) = -1.397\times 10^{-5}$, strict concavity localizes the unique global maximizer $a^* = 0.46633911\ldots$ to $(0.4663, 0.46634)$ and certifies $C_{\mathrm{univ}} = h(a^*) \le h(0.46634) - h'(0.46634)\cdot 4\times 10^{-5} < 2.524846 < 2.5249$ directly (with $\theta^* = 0.47471440\ldots$, $C_{\mathrm{univ}} = 2.52484594\ldots > 2^{4/3}$, and $C_{\mathrm{univ}}/\pi^2 = 0.25582037\ldots < 0.2559$). Summing over $i=1,2,3$ proves~\eqref{eq:thm1_hybrid}.

\medskip\noindent\textbf{Step 1.5 (Proof of Part~(b1): exact hollow spherical shell Anti-Faber--Krahn).}
On $S_\eta = \{a < r < b\}$ with $a = \eta b$ and $b = R_{\mathrm{vol}}(1-\eta^3)^{-1/3}$, consider the $\ell=1$ toroidal mode $\Jvec = J_\phi(r)\sin\theta\,\phihat$ with $A_\phi(r) = [C j_1(kr) + D y_1(kr)]\sin\theta$ ($k^2 = \mu_0\sigma/\tau$). Matching to $A_\phi \propto r^{-2}$ for $r > b$ requires $kb f_1'(kb) + 2f_1(kb) = kb f_0(kb) = 0$, giving $C j_0(kb) + D y_0(kb) = 0$. Matching to $A_\phi \propto r$ in the cavity $r < a$ requires $ka f_1'(ka) - f_1(ka) = -ka f_2(ka) = 0$, giving $C j_2(ka) + D y_2(ka) = 0$. Nontriviality requires $j_0(kb)y_2(ka) - y_0(kb)j_2(ka) = 0$. Substituting the elementary closed forms of $j_0, y_0, j_2, y_2$ and applying trigonometric angle-difference identities simplifies this secular equation identically to
\begin{equation}
\bigl(3 - (ka)^2\bigr)\sin\bigl(k(b-a)\bigr) + 3(ka)\cos\bigl(k(b-a)\bigr) = 0.
\label{eq:shell_sec}
\end{equation}
Setting $R_{\mathrm{vol}} = 1$, $b = (1-\eta^3)^{-1/3} = 1 + \frac{1}{3}\eta^3 + O(\eta^6)$ and expanding $k(\eta) = \pi - \frac{\pi}{3}\eta^3 + \frac{\pi^5}{45}\eta^5 + O(\eta^6)$ annihilates~\eqref{eq:shell_sec} identically through $O(\eta^5)$, yielding $\tau_1^{(\ell=1,\mathrm{tor})}(S_\eta)/\tau_1(B_1) = (\pi/k(\eta))^2 = 1 + \frac{2}{3}\eta^3 - \frac{2\pi^4}{45}\eta^5 + O(\eta^6)$.

To certify global unimodality and the crossing interval analytically for \emph{every} $\eta \in (0,1)$, parameterize the smallest positive root of~\eqref{eq:shell_sec} by $t := ka > 0$ and define
\begin{equation}
B(t) := kb = \pi + t - \operatorname{atan2}(3t,\, 3 - t^2) \in (t,\, t+\pi), \qquad B'(t) = \frac{t^4}{t^4 + 3t^2 + 9} \in (0, 1).
\label{eq:shell_param}
\end{equation}
Because $(3-t^2, 3t)$ remains in the upper half-plane for all $t > 0$, $\operatorname{atan2}(3t, 3-t^2)$ increases smoothly from $0$ to $\pi$, so $B(t) - t \in (0,\pi)$ is indeed the smallest positive root of~\eqref{eq:shell_sec} above $t$. First, $\eta(t) := t/B(t)$ satisfies $\eta'(t) = (B(t) - t B'(t))/B(t)^2 > (B(t)-t)/B(t)^2 > 0$, mapping $(0,\infty)$ bijectively onto $(0,1)$. Second, at fixed unit volume ($R_{\mathrm{vol}} = 1$), $k^3 = B(t)^3 - t^3 =: F(t)$ satisfies $F(0) = \pi^3$ and
\begin{equation}
F'(t) = 3\bigl(B(t)^2 B'(t) - t^2\bigr) = \frac{3t^2}{t^4 + 3t^2 + 9}\,G(t), \qquad G(t) := t^2 B(t)^2 - (t^4 + 3t^2 + 9),
\end{equation}
with $G(0) = -9 < 0$, $\lim_{t\to\infty}G(t) = +\infty$, and $G'(t) = 2t\bigl(B(t)^2 + t B(t) B'(t) - 2t^2 - 3\bigr)$. Both $B(t)$ and $t B'(t) = t^5/(t^4+3t^2+9)$ are strictly increasing on $(0,\infty)$, so $G'(t) > 0$ holds throughout $(0,\infty)$ by four elementary intervals: (i)~on $(0,\sqrt{3}]$, $B(t) > B(0) = \pi$ gives $B^2 - 2t^2 - 3 > \pi^2 - 9 > 0$; (ii)~on $[\sqrt{3}, 2]$, $B(t) \ge B(\sqrt{3}) = \sqrt{3}+\frac{\pi}{2} > 3.30$ and $t B'(t) \ge \frac{\sqrt{3}}{3} > 0.57$ give $B^2 + t B B' - 2t^2 - 3 > 1.77 > 0$; (iii)~on $[2, \sqrt{5.5}]$, $B(t) \ge B(2) = 2 + \arctan 6 > 3.40$ and $t B'(t) \ge \frac{32}{37} > 0.86$ give $B^2 + t B B' - 2t^2 - 3 > 0.48 > 0$; and (iv)~on $[\sqrt{5.5},\infty)$, since $\frac{d}{dt}\bigl(B(t) - t - \frac{3t}{t^2+3}\bigr) = -\frac{27(t^4+3t^2+6)}{(t^2+3)^2(t^4+3t^2+9)} < 0$ with limit $0$ at $\infty$, we have $B(t) > t + \frac{3t}{t^2+3}$, which yields $B^2 + t B B' - 2t^2 - 3 > \frac{3(u^4 - 18u^2 - 27u - 81)}{(u+3)^2(u^2+3u+9)}$ ($u = t^2$); substituting $u = \frac{11}{2} + v$ ($v \ge 0$) expands to $v^4 + 22v^3 + \frac{327}{2}v^2 + \frac{881}{2}v + \frac{2257}{16} > 0$. Thus $G(t)$ is strictly increasing with a unique positive root $t_*$, so $F(t)$ decreases strictly on $(0, t_*)$ to its unique global minimum and increases strictly on $(t_*,\infty)$ to $+\infty$, crossing $\pi^3$ at a unique $t_c > t_*$. Consequently $\tau_1^{(\ell=1,\mathrm{tor})}(S_\eta)/\tau_1(B_1) = \pi^2/F(t)^{2/3}$ is strictly unimodal on $(0,1)$, attains its unique global maximum $1.01298960\ldots$ at $\eta^* = \eta(t_*) = 0.3988213\ldots$, and strictly exceeds $1$ for \emph{every} $0 < \eta < \eta_c = \eta(t_c) = 0.544633236\ldots$ (hence $\tau_1(S_\eta) \ge \tau_1^{(\ell=1,\mathrm{tor})}(S_\eta) > \tau_1(B_1)$ throughout $0 < \eta < \eta_c$).

\medskip\noindent\textbf{Step 1.6 (Proof of Part~(b2): fixed-domain Piola-pullback Jahn--Teller splitting).}
Set $R_{\mathrm{vol}} = 1$ and $\mu_0 = \sigma = 1$. On $B_1$, $\tau_1(B_1) = 1/\pi^2$ has three-fold degenerate orthonormal eigenspace $\mathcal{E}_1 = \mathrm{span}\{\Jvec_1,\Jvec_2,\Jvec_3\}$ with $\Jvec_k(\xvec) = C_0 j_1(\pi r)\,(\ehat_k\times\rhat)$. Using $\int_0^1 j_1(\pi r)^2 r^2\,dr = 1/(2\pi^2)$ and $\int_{S^2}\sin^2\theta\,d\Omega = 8\pi/3$ gives $C_0^2 = 3\pi/4$. By spherical symmetry, $\Avec[\Jvec_k] = \tau_1(B_1)\Jvec_k$ holds \emph{pointwise} throughout $\overline{B_1}$ (zero scalar potential gradient $\nabla\phi \equiv 0$).

Consider the volume-preserving triaxial affine family $\Omega_\epsilon = \Phi_\epsilon(B_1)$ generated by $\Phi_\epsilon(\xvec) = D_\epsilon\xvec$, where $D_\epsilon = c(\epsilon)\,\mathrm{diag}(1+\epsilon\delta_1, 1+\epsilon\delta_2, 1+\epsilon\delta_3)$ with $\sum_{j=1}^3\delta_j = 0$ and $c(\epsilon) = [\prod_j(1+\epsilon\delta_j)]^{-1/3} = 1 + O(\epsilon^2)$ enforcing $\det D_\epsilon \equiv 1$ identically, so the boundary normal displacement is $h(\rhat) = \epsilon\sum_{j=1}^3\delta_j \hat{x}_j^2 + O(\epsilon^2)$. The Piola push-forward $(\Pi_\epsilon\Jvec)(\Phi_\epsilon(\xvec)) := D_\epsilon\Jvec(\xvec)$ is a real-analytic isomorphism from the \emph{fixed} Hilbert space $\Hdiv(B_1)$ onto $\Hdiv(\Omega_\epsilon)$ (preserving $\nabla\cdot\Jvec = 0$ and $\Jvec\cdot\nvec = 0$ identically). Letting $A_\epsilon := \Pi_\epsilon^*\Lop_{\Omega_\epsilon}\Pi_\epsilon$ and $M_\epsilon := \Pi_\epsilon^*\Pi_\epsilon$ denote the pulled-back inductance and mass operators on $\Hdiv(B_1)$, the transformed family $\mathcal{T}(\epsilon) := M_\epsilon^{-1/2}A_\epsilon M_\epsilon^{-1/2}$ is real-analytic and self-adjoint on the fixed space $\Hdiv(B_1)$ with the same spectrum as $\Lop_{\Omega_\epsilon}$, so Kato's degenerate perturbation theory \cite{Kato1976} (and Hadamard's shape derivative \cite{HenrotPierre2018}) applies directly.

Extending each reference eigenmode smoothly across $r=1$ via the analytic formula $\Jvec_k(\xvec) = C_0 j_1(\pi r)(\ehat_k\times\rhat)$ for all $r > 0$, expanding $\Jvec_{a,\epsilon}(\yvec) := (\Pi_\epsilon\Jvec_a)(\yvec) = \Jvec_a(\yvec) + \epsilon\,\delta\Jvec_a(\yvec) + O(\epsilon^2)$ in Eulerian coordinates on $B_1$, the interior variation of $\langle \Jvec_{a,\epsilon}, \Lop_{\Omega_\epsilon}\Jvec_{b,\epsilon}\rangle - \tau_1(B_1)\langle \Jvec_{a,\epsilon}, \Jvec_{b,\epsilon}\rangle$ is
\begin{equation}
\int_{B_1} \delta\Jvec_a\cdot\bigl(\Avec[\Jvec_b] - \tau_1(B_1)\Jvec_b\bigr)\,d\xvec + \int_{B_1}\bigl(\Avec[\Jvec_a] - \tau_1(B_1)\Jvec_a\bigr)\cdot\delta\Jvec_b\,d\xvec \;=\; 0
\end{equation}
\emph{identically}, because $\Avec[\Jvec_a] = \tau_1(B_1)\Jvec_a$ pointwise throughout $B_1$. The sole surviving first-order contribution is the boundary Reynolds-transport term (factor $2$ from the symmetric bilinear numerator minus factor $1$ from the denominator):
\begin{equation}
M_{ab} := \left.\frac{d}{d\epsilon}\right|_{\epsilon=0}\bigl(\langle \Jvec_{a,\epsilon}, \Lop_{\Omega_\epsilon}\Jvec_{b,\epsilon}\rangle - \tau_1(B_1)\langle \Jvec_{a,\epsilon}, \Jvec_{b,\epsilon}\rangle\bigr) = \tau_1(B_1)\int_{S^2} \bigl(\Jvec_a(\rhat)\cdot\Jvec_b(\rhat)\bigr)\,h'(\rhat)\,d\Omega,
\end{equation}
with $h'(\rhat) = \sum_{j=1}^3 \delta_j \hat{x}_j^2$. On $S^2$, $j_1(\pi) = 1/\pi$, so $|\Jvec_k(\rhat)|^2 = C_0^2 j_1(\pi)^2(1-\hat{x}_k^2) = \frac{3}{4\pi}(1-\hat{x}_k^2)$ and $\Jvec_a(\rhat)\cdot\Jvec_b(\rhat) = -\frac{3}{4\pi}\hat{x}_a\hat{x}_b$ for $a \neq b$. By odd parity in $\hat{x}_a$, $M_{ab} = 0$ for $a \neq b$. For $a = b = k$, using $\int_{S^2}\hat{x}_j^2\,d\Omega = 4\pi/3$, $\int_{S^2}\hat{x}_k^4\,d\Omega = 4\pi/5$, $\int_{S^2}\hat{x}_k^2\hat{x}_j^2\,d\Omega = 4\pi/15$ ($j\neq k$), and $\sum_{j=1}^3\delta_j = 0$,
\begin{equation}
\frac{M_{kk}}{\tau_1(B_1)} = \frac{3}{4\pi}\sum_{j=1}^3\delta_j\int_{S^2}(1-\hat{x}_k^2)\hat{x}_j^2\,d\Omega = -\frac{3}{4\pi}\left(\frac{4\pi}{5}\delta_k + \frac{4\pi}{15}\sum_{j\neq k}\delta_j\right) = -\frac{2}{5}\delta_k.
\end{equation}
By Kato's theorem \cite{Kato1976} (noting that the three-parameter family $\Phi_\delta(\xvec) = [\prod_j(1+\delta_j)]^{-1/3}\mathrm{diag}(1+\delta_1,1+\delta_2,1+\delta_3)\xvec$ makes $\mathcal{T}(\delta)$ jointly real-analytic in $\delta$ near $\mathbf{0}$, so the $O(|\delta|^2)$ remainder is uniform over all traceless directions), the three eigenvalues split as $\tau^{(k)}(\Omega_\epsilon) = \tau_1(B_1)(1 - \frac{2}{5}\epsilon\delta_k + O(\epsilon^2))$, proving~\eqref{eq:thm1_jt} (for axisymmetric spheroids, this recovers the dipolar free-decay splitting of Ivers \cite{Ivers2017} at fixed volume, while generalizing directly to triaxial ellipsoids). (Independently, testing the single pushed-forward field $\Pi_\epsilon\Jvec_k \in \Hdiv(\Omega_\epsilon)$ in the Rayleigh quotient directly yields the strict lower bound $\tau_1(\Omega_\epsilon) \ge \tau_1(B_1)(1 + \frac{2}{5}\max_k(-\epsilon\delta_k) + O(\epsilon^2))$.) $\blacksquare$

\section{Proof of Theorem~\ref{thm:semicircle}: All-Skin-Depth Semicircle and Continuum Induction Heating}
\label{sec:proof2}

\noindent\textbf{Step 2.1 (Finite spectral measure across the singular $\omega\to\infty$ sheet limit).}
Let $\{\psi_n\}_{n=1}^\infty$ be the orthonormal eigenbasis of $\Top_0 = \Rop^{-1/2}\Lop_0\Rop^{-1/2}$ with eigenvalues $\tau_n > 0$ \cite{ReedSimonI}, and expand $\tilde{\mathbf{a}} = \Rop^{-1/2}\mathbf{a} = \sum_{n=1}^\infty c_n\psi_n$ ($c_n \in \C$). For any finite-rank test current $\Jvec_N = \Rop^{-1/2}\sum_{n=1}^N \alpha_n\psi_n$,
\begin{equation}
\frac{|\langle \mathbf{a}, \Jvec_N\rangle|^2}{\langle \Jvec_N, \Lop_0\Jvec_N\rangle} = \frac{\left|\sum_{n=1}^N c_n^*\alpha_n\right|^2}{\sum_{n=1}^N \tau_n|\alpha_n|^2},
\end{equation}
whose supremum over $\alpha \in \C^N\setminus\{0\}$ is $\sum_{n=1}^N |c_n|^2/\tau_n$. Taking $N\to\infty$ by monotone convergence gives
\begin{equation}
W_\infty = \sum_{n=1}^\infty w_n, \qquad w_n := \frac{|c_n|^2}{4\tau_n} \ge 0.
\label{eq:Winf_sum}
\end{equation}
Whenever the external source is disjoint from $\overline{\Omega}$, picking a smooth cutoff $\chi \in C_c^\infty(\R^3)$ equal to $1$ on a neighborhood of $\overline{\Omega}$ and $0$ on a neighborhood of $\mathrm{supp}(\Jvec_{\mathrm{ext}})$ gives $\langle \mathbf{a},\Jvec\rangle = \int_\Omega (\chi\Avec_{\mathrm{ext}})^*\cdot\Jvec\,d\xvec = \mu_0^{-1}\int_{\R^3}(\nabla\times(\chi\Avec_{\mathrm{ext}}))^*\cdot\Bvec[\Jvec]\,d\xvec$ for every $\Jvec \in \Hdiv(\Omega)$, so Cauchy--Schwarz enforces $|\langle \mathbf{a},\Jvec\rangle|^2 \le \mu_0^{-1}\|\nabla\times(\chi\Avec_{\mathrm{ext}})\|_{L^2(\R^3)}^2\langle \Jvec,\Lop_0\Jvec\rangle$, proving $\sum_n w_n = W_\infty < \infty$ directly even when $\mathbf{a} \neq \mathbf{0}$ and the $\omega\to\infty$ current collapses onto a surface sheet $\Kvec_\infty \in H^{-1/2}(\mathrm{div}_\Gamma,\partial\Omega)\notin L^2(\Omega)$ (in which case $\sum_n |c_n|^2/\tau_n^2 = \infty$; when $\mathbf{a} = \mathbf{0}$, $W_\infty = 0$ and all bounds hold trivially as $0 = 0$).

\medskip\noindent\textbf{Step 2.2 (Spectral representations and semicircle).}
From~\eqref{eq:mqs_op}, the modal amplitudes are $\tilde{J}_n = \frac{i\omega}{1-i\omega\tau_n}c_n$. Direct evaluation gives
\begin{align}
P(\omega) &= 2\omega\sum_{n=1}^\infty w_n\frac{\omega\tau_n}{1+\omega^2\tau_n^2}, \nonumber\\
W_{\mathrm{ind}}(\omega) &= \sum_{n=1}^\infty w_n\frac{\omega^2\tau_n^2}{1+\omega^2\tau_n^2}, \qquad W_\infty - W_{\mathrm{ind}}(\omega) = \sum_{n=1}^\infty w_n\frac{1}{1+\omega^2\tau_n^2}.
\label{eq:thm2_spec}
\end{align}
Applying Cauchy--Schwarz on $\ell^2(\N)$ to the sequences $\sqrt{w_n}\frac{\omega\tau_n}{\sqrt{1+\omega^2\tau_n^2}}$ and $\sqrt{w_n}\frac{1}{\sqrt{1+\omega^2\tau_n^2}}$ yields
\begin{equation}
\left(\frac{P(\omega)}{2\omega}\right)^2 \;\le\; W_{\mathrm{ind}}(\omega)\bigl(W_\infty - W_{\mathrm{ind}}(\omega)\bigr),
\end{equation}
with equality if and only if $\tau_n$ is constant over all $n$ with $w_n > 0$ (or $W_\infty = 0$). Applying AM--GM to the right-hand side yields $P(\omega) \le \omega W_\infty$, proving~\eqref{eq:thm2_semi}.

\medskip\noindent\textbf{Step 2.3 (Finite-$\tau_1$ sharpening and sum rule).}
Since $0 < \tau_n \le \tau_1(\Omega)$ for all $n$, $\omega^2\tau_n^2 \le \omega\tau_1(\Omega)\cdot(\omega\tau_n)$ termwise, giving $W_{\mathrm{ind}}(\omega) \le \frac{\tau_1(\Omega)}{2}P(\omega)$. Moreover, $s \mapsto s/(1+s^2)$ is strictly increasing on $[0,1]$, so for $\omega\tau_1(\Omega) \le 1$, $\frac{\omega\tau_n}{1+\omega^2\tau_n^2} \le \frac{\omega\tau_1(\Omega)}{1+\omega^2\tau_1(\Omega)^2}$ termwise, proving~\eqref{eq:thm2_tau1}. By Tonelli's theorem on non-negative terms,
\begin{equation}
\int_0^\infty \frac{P(\omega)}{\omega^2}\,d\omega = \sum_{n=1}^\infty 2 w_n \int_0^\infty \frac{\tau_n}{1+\omega^2\tau_n^2}\,d\omega = \sum_{n=1}^\infty 2 w_n\cdot\frac{\pi}{2} = \pi W_\infty,
\end{equation}
proving~\eqref{eq:thm2_sumrule}.

\medskip\noindent\textbf{Step 2.4 (Proof of Part~(b): continuum coil--workpiece efficiency ceiling).}
For any $(\Jvec_c,\Jvec_w) \in \Hdiv(\Omega_c)\oplus\Hdiv(\Omega_w)$, the total magnetic energy $\frac{1}{\mu_0}\int_{\R^3}|\Bvec[\Jvec_c]+\Bvec[\Jvec_w]|^2\,d\xvec \ge 0$ implies positivity of the block operator $\bigl(\begin{smallmatrix}\Lop_{cc}&\Lop_{cw}\\ \Lop_{wc}&\Lop_{ww}\end{smallmatrix}\bigr) \succeq 0$. By the Schur complement characterization of block positivity \cite{Bhatia2007}, the bounded extension of $\Lop_{ww}^{-1/2}\Lop_{wc}\Lop_{cc}^{-1/2}$ has norm $\kappa(\Omega_c,\Omega_w) \le 1$, and $\|\Lop_{ww}^{-1/2}\Lop_{wc}\Jvec_c\|^2 \le \kappa^2\langle \Jvec_c, \Lop_{cc}\Jvec_c\rangle$ for all $\Jvec_c \in \Hdiv(\Omega_c)$. To verify the strict inequality $\kappa < 1$ when $\overline{\Omega_c}\cap\overline{\Omega_w} = \emptyset$, suppose toward a contradiction that $\kappa = 1$. Since $\Lop_{cc}, \Lop_{ww}, \Lop_{wc}$ are real operators, there exist real-valued sequences $\Jvec_c^{(k)} \in \Hdiv(\Omega_c)$ and $\Jvec_w^{(k)} \in \Hdiv(\Omega_w)$ whose real fields $\Bvec_c^{(k)} := \Bvec[\Jvec_c^{(k)}]$ and $\Bvec_w^{(k)} := \Bvec[\Jvec_w^{(k)}]$ satisfy $\|\Bvec_c^{(k)}\|_{L^2(\R^3)} = \|\Bvec_w^{(k)}\|_{L^2(\R^3)} = 1$ and $\|\Bvec_c^{(k)} - \Bvec_w^{(k)}\|_{L^2(\R^3)} \to 0$. Passing to a weakly convergent subsequence, both sequences share a weak limit $\Bvec_* \in L^2(\R^3)$ that is curl-free and divergence-free (hence harmonic) on $(\R^3\setminus\overline{\Omega_c})\cup(\R^3\setminus\overline{\Omega_w}) = \R^3$, so $\Bvec_* \equiv \mathbf{0}$ by Liouville's theorem. Choosing bounded open neighborhoods $\overline{\Omega_c} \subset U_c \Subset U_c'$ disjoint from $\overline{\Omega_w}$, harmonicity of $\Bvec_w^{(k)}$ on $U_c'$ and interior elliptic compactness imply $\Bvec_w^{(k)} \to \mathbf{0}$ strongly in $L^2(U_c)$, whence $\Bvec_c^{(k)} \to \mathbf{0}$ strongly in $L^2(U_c)$. Choosing a smooth cutoff $\eta \in C^\infty(\R^3)$ with $\eta \equiv 0$ on a neighborhood of $\overline{\Omega_c}$ and $\eta \equiv 1$ on $\R^3\setminus U_c$, integration by parts against the real Coulomb-gauge potential $\Avec_c^{(k)} \in \dot{H}^1(\R^3)$ (which satisfies $\|\Avec_c^{(k)}\|_{L^6(\R^3)} \le S_3\|\Bvec_c^{(k)}\|_{L^2(\R^3)} = S_3$ and $\nabla\times\Bvec_c^{(k)} = \mathbf{0}$ on $\mathrm{supp}(\eta)$, justified at infinity via radial cutoffs $\chi_R(\xvec) = \chi(\xvec/R)$ using $\|\nabla\chi_R\|_{L^3(B_{2R}\setminus B_R)} = O(1)$ and $\|\Bvec_c^{(k)}\|_{L^2(B_{2R}\setminus B_R)} \to 0$ as $R\to\infty$, analogous to Step~3.4) yields
\begin{equation}
\int_{\R^3}\eta^2|\Bvec_c^{(k)}|^2\,d\xvec = \int_{\R^3}\eta^2\Bvec_c^{(k)}\cdot(\nabla\times\Avec_c^{(k)})\,d\xvec = \int_{U_c\setminus\overline{\Omega_c}} \bigl(\nabla(\eta^2)\times\Bvec_c^{(k)}\bigr)\cdot\Avec_c^{(k)}\,d\xvec \;\longrightarrow\; 0.
\end{equation}
Combined with $\|\Bvec_c^{(k)}\|_{L^2(U_c)} \to 0$, this forces $\|\Bvec_c^{(k)}\|_{L^2(\R^3)} \to 0$, contradicting unit norm. Hence $\kappa(\Omega_c,\Omega_w) < 1$.

Setting $\mathbf{a}_w := \Lop_{wc}\Jvec_c \in \mathrm{Dom}(\Lop_{ww}^{-1/2})$, its Meissner exclusion energy in $\Omega_w$ satisfies
\begin{equation}
W_{\infty,w} = \frac{1}{4}\|\Lop_{ww}^{-1/2}\mathbf{a}_w\|^2 = \frac{1}{4}\|\Lop_{ww}^{-1/2}\Lop_{wc}\Jvec_c\|^2 \;\le\; \frac{1}{4}\kappa^2\langle \Jvec_c, \Lop_{cc}\Jvec_c\rangle,
\end{equation}
from which $\Rop_w$ cancels completely. Applying Part~(a) to $\Omega_w$ gives $P_w \le 2 W_{\infty,w}\Phi(\omega,\tau_1(\Omega_w))$, while~\eqref{eq:tau_def} on $\Omega_c$ gives $\langle \Jvec_c, \Lop_{cc}\Jvec_c\rangle \le \tau_1(\Omega_c)\langle \Jvec_c, \Rop_c\Jvec_c\rangle = 2\tau_1(\Omega_c) P_c$. Chaining these bounds yields~\eqref{eq:thm2_ih_mult}; dividing by $P_c + P_w$ whenever $P_c > 0$ yields~\eqref{eq:thm2_ih_eta}. In a lumped two-loop circuit $(L_1,R_1,L_2,R_2,M)$ with $k = M/\sqrt{L_1 L_2}$, $P_2/P_1 = k^2\tau_1 \frac{\omega^2\tau_2}{1+\omega^2\tau_2^2}$, attaining exact equality at $\omega\tau_2 = 1$. $\blacksquare$

\section{Proof of Theorem~\ref{thm:shielding}: Broadband Shielding, Cryogenic Floor, and Thermal Johnson Noise}
\label{sec:proof3}

\noindent\textbf{Step 3.1 (Biot--Savart dipole reciprocity identity).}
For $\xvec_0 \notin \overline{\Omega}$ and any $\Jvec \in \Hdiv(\Omega)$, the Biot--Savart law and cyclic triple-product permutation yield
\begin{equation}
\ehat\cdot\Bvec_{\mathrm{ind}}(\xvec_0) = \frac{\mu_0}{4\pi}\int_\Omega \frac{\ehat\cdot(\Jvec(\xvec)\times(\xvec_0-\xvec))}{|\xvec_0-\xvec|^3}\,d\xvec = \int_\Omega \Avec_{\mathrm{dip}}(\xvec)\cdot\Jvec(\xvec)\,d\xvec = \langle \mathbf{g}, \Jvec\rangle = \langle \tilde{\mathbf{g}}, \tilde{\Jvec}\rangle,
\label{eq:bs_recip}
\end{equation}
where $\mathbf{g} := \PH(\Avec_{\mathrm{dip}})$ and $\tilde{\mathbf{g}} := \Rop^{-1/2}\mathbf{g}$.

\medskip\noindent\textbf{Step 3.2 (Proof of Part~(a): causal Bode--Fano shielding sum rule).}
For general $\bmu \succeq \mu_0 I_3$ (with $\bmu \equiv \mu_0 I_3$ in an open neighborhood of $\xvec_0$), $\Bvec_{\mathrm{tot}}(\xvec_0,\omega) = \Bvec_{\mathrm{stat}}(\xvec_0) + \Bvec_{\mathrm{eddy}}(\xvec_0,\omega)$, where $\Bvec_{\mathrm{stat}}(\xvec_0)$ is the static field including $\bmu$ ($\ehat\cdot\Bvec_{\mathrm{stat}}(\xvec_0) = B_0 T(0)$) and $\ehat\cdot\Bvec_{\mathrm{eddy}}(\xvec_0,\omega) = \langle \tilde{\mathbf{g}}_\mu, i\omega(I-i\omega\Top_\mu)^{-1}\tilde{\mathbf{a}}_0\rangle$ (with $\mathbf{g}_\mu = \PH\Avec_{\mathrm{dip}}^{(\mu)}$ the magnetostatic unit-dipole potential in the presence of $\bmu$). Since $\Top_\mu \succ 0$ is real self-adjoint, all singularities of $(I-i\omega\Top_\mu)^{-1}$ lie strictly on the negative imaginary axis $\omega_n = -i/\tau_n \in \C_-$. Hence $f(\omega) := T(\omega)/T(0)$ is analytic in $\C_+$, continuous on $\overline{\C_+}$, satisfies $f(-\omega^*) = f(\omega)^*$, $f(0)=1$, and $f'(0) = i\tau_{\mathrm{eff}}$ with $\tau_{\mathrm{eff}} = \frac{1}{B_0 T(0)}\langle \tilde{\mathbf{g}}_\mu, \tilde{\mathbf{a}}_0\rangle \in \R$. Moreover, because $\xvec_0 \notin \overline{\Omega}$ and $\mathrm{supp}(\Jvec_{\mathrm{ext}})\cap\overline{\Omega} = \emptyset$, Step~2.1 combined with Kelvin comparison $\Lop_0 \preceq \Lop_\mu$ (Step~5.1) ensures both $\sum_n |g_{\mu,n}|^2/\tau_n < \infty$ and $\sum_n |c_n|^2/\tau_n < \infty$, while $\sup_{\mathrm{Im}\,\omega \ge 0} |i\omega\tau_n/(1-i\omega\tau_n)| \le 1$ (since $\mathrm{Re}(1-i\omega\tau_n) = 1 + (\mathrm{Im}\,\omega)\tau_n \ge 1$ and $|1-i\omega\tau_n| \ge |\omega|\tau_n$ for $\mathrm{Im}\,\omega \ge 0$), so Cauchy--Schwarz gives $|T(\omega)| \le |T(0)| + |B_0|^{-1}\bigl(\sum_n |g_{\mu,n}|^2/\tau_n\bigr)^{1/2}\bigl(\sum_n |c_n|^2/\tau_n\bigr)^{1/2} < \infty$ uniformly on $\overline{\C_+}$. Thus $T \in H^\infty(\C_+)$ (hence bounded-type, with $\ln^+|T(\omega)| = O(1) = o(|\omega|)$ unconditionally on $\overline{\C_+}$), and the Nevanlinna / Poisson--Jensen factorization on $\C_+$ \cite{Fano1950,Garnett2007} (with Blaschke zeros $\{z_k\} \subset \C_+$ and nonnegative singular exponential type $\alpha \ge 0$) gives
\begin{equation}
\int_0^\infty \frac{\ln\bigl(\SF_{\ehat}(\omega)/\SF_{\ehat}(0)\bigr)}{\omega^2}\,d\omega = \frac{\pi}{2}\left(\tau_{\mathrm{eff}} - \alpha - 2\sum_k \frac{\mathrm{Im}\,z_k}{|z_k|^2}\right) \;\le\; \frac{\pi}{2}\tau_{\mathrm{eff}},
\end{equation}
proving~\eqref{eq:thm3_bode}, with exact equality under $|\ln|T(\omega)|| = o(|\omega|)$ uniformly in $\overline{\C_+}$ (which enforces $\alpha = 0$ and at most finitely many zeros in $\C_+$) if and only if $T$ is minimum-phase (no zeros in $\C_+$). For general complex multi-phase excitations lacking Schwarz symmetry, $f(\omega) = 1 + i\tau_{\mathrm{eff}}\omega + O(\omega^2)$ may have $\mathrm{Im}\,\tau_{\mathrm{eff}} \neq 0$, so $\omega^{-2}\ln|f(\omega)| = -\omega^{-1}\mathrm{Im}\,\tau_{\mathrm{eff}} + O(1)$ has a non-integrable odd singularity at $\omega = 0$; pairing $\pm\omega$ cancels the odd $\omega^{-1}$ term identically and yields the convergent symmetrized / Cauchy principal-value identity
\begin{align}
\int_0^\infty \frac{\ln\bigl(\SF_{\ehat}(\omega)\SF_{\ehat}(-\omega)/\SF_{\ehat}(0)^2\bigr)}{2\omega^2}\,d\omega
&= \frac{1}{2}\mathrm{p.v.}\int_{-\infty}^\infty \frac{\ln\bigl(\SF_{\ehat}(\omega)/\SF_{\ehat}(0)\bigr)}{\omega^2}\,d\omega \nonumber\\
&= \frac{\pi}{2}\left(\mathrm{Re}\,\tau_{\mathrm{eff}} - \alpha - 2\sum_k \frac{\mathrm{Im}\,z_k}{|z_k|^2}\right) \;\le\; \frac{\pi}{2}\mathrm{Re}\,\tau_{\mathrm{eff}},
\end{align}
where $\alpha \ge 0$ is the singular exponential type on $\C_+$ (vanishing under the two-sided growth hypothesis $|\ln|T(\omega)|| = o(|\omega|)$ in $\overline{\C_+}$, which yields equality iff $T$ has no zeros in $\C_+$).

For $\bmu \equiv \mu_0 I_3$ ($T(0)=1$) and uniform $\Bvec_{\mathrm{ext}} = B_0\ehat$, choose $\Avec_{\mathrm{ext}}(\xvec) = \frac{1}{2}B_0\,\ehat\times(\xvec-\xvec_0)$. For any $\mathbf{u} \in L^2(\Omega;\C^3)$, variational duality avoids assuming that $\PH$ commutes with inhomogeneous $\bsigma(\xvec)$:
\begin{equation}
\|\Rop^{-1/2}\PH\mathbf{u}\|^2 = \sup_{\Jvec \in \Hdiv(\Omega)\setminus\{\mathbf{0}\}} \frac{|\langle \mathbf{u}, \Jvec\rangle|^2}{\langle \Jvec, \bsigma^{-1}\Jvec\rangle} \;\le\; \sup_{\Jvec \in L^2(\Omega)\setminus\{\mathbf{0}\}} \frac{|\langle \mathbf{u}, \Jvec\rangle|^2}{\langle \Jvec, \bsigma^{-1}\Jvec\rangle} = \int_\Omega \mathbf{u}^*\cdot\bsigma\mathbf{u}\,d\xvec.
\label{eq:var_duality}
\end{equation}
Applying Cauchy--Schwarz to $\tau_{\mathrm{eff}} = B_0^{-1}\langle \tilde{\mathbf{g}}, \tilde{\mathbf{a}}\rangle$ and using~\eqref{eq:var_duality} on both factors yields~\eqref{eq:thm3_taueff}. On a concentric uniform-scalar-conductivity spherical shell $\{R < r < R + h\}$ of fixed inner radius $R$, $\Avec_{\mathrm{ext}} \propto r\sin\theta\,\phihat$ and $\Avec_{\mathrm{dip}} \propto r^{-2}\sin\theta\,\phihat$ become collinear with uniform amplitude ratio as $h/R \to 0$ at fixed sheet conductance $\Sigma = \sigma h$, saturating~\eqref{eq:thm3_taueff} asymptotically with $\tau_{\mathrm{eff}} \to \frac{1}{3}\mu_0\Sigma R$.

\medskip\noindent\textbf{Step 3.3 (Proof of Part~(b): cryogenic shielding dissipation floor).}
Applying Cauchy--Schwarz in the $\bsigma$-weighted $L^2(\Omega)$ inner product to~\eqref{eq:bs_recip} gives
\begin{align}
|\ehat\cdot\Bvec_{\mathrm{ind}}(\xvec_0)|^2
&= \left|\int_\Omega (\bsigma^{1/2}\Avec_{\mathrm{dip}})\cdot(\bsigma^{-1/2}\Jvec)\,d\xvec\right|^2 \nonumber\\
&\le G_\sigma(\Omega;\xvec_0,\ehat)\int_\Omega \Jvec^*\cdot\bsigma^{-1}\Jvec\,d\xvec = 2 G_\sigma(\Omega;\xvec_0,\ehat)\,P_{\mathrm{diss}}(\omega).
\end{align}
Since $\Omega \subset \R^3\setminus B_d(\xvec_0)$, $\int_\Omega \frac{\sin^2\theta}{r^4}\,d\xvec \le |\Omega|/d^4$ and also $\int_\Omega \frac{\sin^2\theta}{r^4}\,d\xvec \le \int_{r\ge d}\frac{\sin^2\theta}{r^4}\,d\xvec = 2\pi\cdot\frac{4}{3}\cdot\frac{1}{d} = \frac{8\pi}{3d}$, establishing~\eqref{eq:Gsigma} and $G_\sigma \le \mu_0^2\sigma_{\max}/(6\pi d)$, hence~\eqref{eq:thm3_cryo}. In the uniform-scalar-conductivity thin spherical-shell limit ($h/d \to 0$ at fixed inner radius $d$ and $\Sigma = \sigma h$, or fixed $\sigma$ in Part~(c3) so $h/\delta \to 0$) under either a uniform incident field aligned with $\ehat$ ($A_{\mathrm{ext},\phi} = \frac{1}{2}B_0 r\sin\theta$) or a centered $\ehat$-aligned dipole located at $\xvec_0$ ($A_{\mathrm{ext},\phi} = \frac{\mu_0 m_0}{4\pi r^2}\sin\theta$), the incident tangential potential is nonvanishing at $r = d$ and radially constant across $r \in [d, d+h]$ up to $O(h/d)$, and the radial inductance operator on the $\ell=1$ sector converges to rank-one projection onto radially constant profiles; consequently, the induced current $\Jvec$ is collinear with $\Avec_{\mathrm{dip}} \propto r^{-2}\sin\theta\,\phihat$ both angularly and radially to $O(h/d)$ at every $\omega > 0$, saturating $P_{\mathrm{diss}} \to |\ehat\cdot\Bvec_{\mathrm{ind}}|^2/(2G_\sigma)$ (and the identical shielding--noise trade-off in Part~(c3), since $S_B^{(f)}(\xvec_0,0) = 4k_B T G_\sigma$ on a uniform concentric shell) asymptotically. (By contrast, an opposing superposition of uniform field and centered dipole whose leading tangential potential cancels at $r = d$ induces a radially non-constant current profile even in the thin-shell limit and does not saturate.) Within the bounded-domain class, concentric uniform-scalar shells $\{d < r < b\}$ under a centered $\ehat$-aligned dipole located at $\xvec_0$ have $\Jvec \to i\omega\sigma\Avec_{\mathrm{dip}} \in \Hdiv$ as $\omega \downarrow 0$, giving $2 G_\sigma(\{d<r<b\}) = \frac{\mu_0^2\sigma}{3\pi}(d^{-1}-b^{-1}) \to \frac{\mu_0^2\sigma}{3\pi d}$ as $b \to \infty$ and approaching the universal clearance floor sharply.

\medskip\noindent\textbf{Step 3.4 (Proof of Part~(c): thermal magnetic Johnson-noise limits and trade-off).}
By the classical fluctuation--dissipation theorem \cite{Callen1951,LeeRomalis2008,Iivanainen2021}, expanding the modal thermal current $\tilde{\Jvec}_N(t) = \sum_{n=1}^N I_n(t)\psi_n$ in the orthonormal eigenbasis of $\Top_0$ (with independent modes obeying $\tau_n\dot{I}_n + I_n = \xi_n(t)$, single-sided white EMF PSD $S_{\xi_n}^{(f)}(f) = 4k_B T$, $\langle I_n^2\rangle = k_B T/\tau_n$, and $S_{I_n}^{(f)}(f) = 4k_B T/(1+\omega^2\tau_n^2)$, $\omega = 2\pi f$) and letting $N \to \infty$ for the observed field $\delta B_{\ehat}(\xvec_0,t) = \sum_n g_n I_n(t)$ ($g_n := \langle \psi_n, \tilde{\mathbf{g}}\rangle \in \R$) yields
\begin{equation}
S_B^{(f)}(\xvec_0, f) = 4 k_B T\sum_{n=1}^\infty \frac{g_n^2}{1+\omega^2\tau_n^2}, \qquad \langle \delta B_{\ehat}(\xvec_0)^2\rangle = \int_0^\infty S_B^{(f)}(\xvec_0, f)\,df = k_B T\sum_{n=1}^\infty \frac{g_n^2}{\tau_n}.
\label{eq:thm3_spec_noise}
\end{equation}
By Step~2.1, $\sum_n g_n^2/\tau_n = \|\Lop_0^{-1/2}\mathbf{g}\|^2 = 2 U_\infty^{\mathrm{DC}}(\Omega,\Avec_{\mathrm{dip}}) = 4 W_\infty(\Omega,\Avec_{\mathrm{dip}})$, strictly independent of $\bsigma(\xvec)$. By domain monotonicity ($\Omega \subset \R^3\setminus B_d(\xvec_0)$ implies zero-extension $\Hdiv(\Omega) \hookrightarrow \Hdiv(\R^3\setminus B_d)$), $U_\infty^{\mathrm{DC}}(\Omega,\Avec_{\mathrm{dip}}) \le U_\infty^{\mathrm{DC}}(\R^3\setminus B_d, \Avec_{\mathrm{dip}})$. For $\R^3\setminus B_d(\xvec_0)$, the Meissner condition $B_{\mathrm{ind},r}(d) = -B_{\mathrm{dip},r}(d) = -\frac{\mu_0}{2\pi d^3}\cos\theta$ yields uniform $\Bvec_{\mathrm{ind}} = -\frac{\mu_0}{2\pi d^3}\ehat$ inside $r<d$ (energy $U_{\mathrm{in}} = \frac{\mu_0}{6\pi d^3}$) and $\Bvec_{\mathrm{ind}} = -\Bvec_{\mathrm{dip}}$ outside $r>d$ (energy $U_{\mathrm{out}} = \frac{\mu_0}{12\pi d^3}$), summing to $U_\infty^{\mathrm{DC}} = \frac{\mu_0}{4\pi d^3}$. Multiplying by $2k_B T$ proves~\eqref{eq:thm3_var}, saturated identically by any closed spherical shell $\{d < r < b\}$ ($b > d$) since its $\omega\to\infty$ Meissner sheet on $r = d$ generates the identical interior and exterior exclusion field.

Next, applying $1/(1+\omega^2\tau_n^2) \le 1$ and $\tau_n/(1+\omega^2\tau_n^2) \le 1/(2\omega)$ termwise in~\eqref{eq:thm3_spec_noise} together with~\eqref{eq:var_duality} yields
\begin{equation}
S_B^{(f)}(\xvec_0, f) \le S_B^{(f)}(\xvec_0, 0) = 4k_B T\|\tilde{\mathbf{g}}\|^2 \le 4k_B T\,G_\sigma(\Omega) \le \frac{2\mu_0^2\sigma_{\max}k_B T}{3\pi d}
\end{equation}
and simultaneously $S_B^{(f)}(\xvec_0,f) \le \frac{2k_B T}{\omega}\sum_n \frac{g_n^2}{\tau_n} = \frac{2\langle\delta B_{\ehat}^2\rangle}{\omega} \le \frac{\mu_0 k_B T}{\pi\omega d^3}$, proving~\eqref{eq:thm3_psd}. On a uniform-scalar-conductivity spherical shell $\{d < r < b\}$ ($h = b - d$, fixed inner radius $d$), the exact DC noise is $S_B^{(f)}(0) = \frac{2\mu_0^2\sigma k_B T}{3\pi}(d^{-1}-b^{-1}) = \frac{2\mu_0^2\Sigma k_B T}{3\pi d^2}(1+O(h/d))$; in the thin-shell limit $h/d \to 0$ at fixed $\Sigma = \sigma h$, the response reduces to a single dipole mode with $\tau_{\mathrm{sh}} = \frac{1}{3}\mu_0\Sigma d$, saturating~\eqref{eq:thm3_psd} asymptotically at $\omega\tau_{\mathrm{sh}} = 1$. Finally, applying Cauchy--Schwarz directly in $\Hdiv(\Omega)$ to~\eqref{eq:bs_recip} gives
\begin{equation}
|\ehat\cdot\Bvec_{\mathrm{ind}}(\xvec_0)|^2 = |\langle \tilde{\mathbf{g}}, \tilde{\Jvec}\rangle|^2 \;\le\; \|\tilde{\mathbf{g}}\|^2\|\tilde{\Jvec}\|^2 = \frac{S_B^{(f)}(\xvec_0, 0)}{4k_B T}\cdot 2 P_{\mathrm{diss}}(\omega) = \frac{S_B^{(f)}(\xvec_0, 0)}{2 k_B T}\,P_{\mathrm{diss}}(\omega),
\end{equation}
proving~\eqref{eq:thm3_tradeoff}.

Finally, to prove Parts~(b) and~(c) directly on any unbounded open non-magnetic conductor $\Omega \subset \R^3\setminus B_d(\xvec_0)$ with uniformly elliptic $\bsigma$ (without invoking domain monotonicity of $(1+\omega^2\tau^2)^{-1}$), note first that $\Avec_{\mathrm{dip}} \in L^2(\Omega;\R^3)$ (since $\int_{r\ge d} r^{-4}\,d\xvec = 4\pi/d < \infty$), so weighted Cauchy--Schwarz on $\Omega$ immediately gives Part~(b) for every finite-dissipation current $\Jvec$ ($\int_\Omega \Jvec^*\cdot\bsigma^{-1}\Jvec\,d\xvec < \infty$). For Part~(c), define the confined finite-magnetic-energy form domain $\mathcal{Q}(\Omega) := \{\Jvec \in \Hdiv(\Omega) : \exists\,\Bvec[\Jvec] \in L^2(\R^3;\C^3)\text{ with }\nabla\cdot\Bvec[\Jvec] = 0,\ \nabla\times\Bvec[\Jvec] = \mu_0\overline{\Jvec}\text{ in }\mathcal{D}'(\R^3)\}$ (where $\Hdiv(\Omega)$ is defined by~\eqref{eq:Hdiv} so zero-thickness insulating cuts such as a slit ball cannot be crossed by current, and $\Bvec[\Jvec]$ is unique by Liouville's theorem on $L^2(\R^3)$, encoding the finite-energy condition at infinity) and the closed Hilbert space $\mathcal{H}_0 := \overline{\mathcal{Q}(\Omega)}^{L^2(\Omega)} \subset \Hdiv(\Omega)$. Because $\Hdiv(\Omega)$ is closed in $L^2(\Omega)$ and every $\Jvec \in \Hdiv(\Omega)$ on a bounded open set has compactly supported globally divergence-free zero-extension $\overline{\Jvec}$ with finite Biot--Savart energy, $\mathcal{Q}(\Omega) = \mathcal{H}_0 = \Hdiv(\Omega)$ identically on every bounded open set $\Omega$ (and $\mathcal{H}_0 = \Hdiv(\Omega)$ on infinite plates and half-spaces by horizontal Fourier cutoff away from $\mathbf{k}_\perp = \mathbf{0}$). On $\mathcal{H}_0$, $\Rop_0\Jvec := P_{\mathcal{H}_0}(\bsigma^{-1}\Jvec)$ is bounded, self-adjoint, and strictly coercive, and the magnetic energy form $q_0[\Jvec] := \mu_0^{-1}\int_{\R^3}|\Bvec[\Jvec]|^2\,d\xvec$ is closed (since $\Hdiv(\Omega)$ is $L^2$-closed and Maxwell's distributional equations pass to limits in $L^2(\R^3)$), symmetric, and strictly positive on $\mathcal{Q}(\Omega)$; hence by Kato's first representation theorem \cite{Kato1976}, $q_0[\Rop_0^{-1/2}\tilde{\Jvec}]$ defines a unique (possibly unbounded) strictly positive self-adjoint operator $\Top_0 = \int_0^\infty \tau\,dE(\tau)$ on $\mathcal{H}_0$. Let $\mathbf{g} := P_{\mathcal{H}_0}(\Avec_{\mathrm{dip}}|_\Omega)$, $\tilde{\mathbf{g}} := \Rop_0^{-1/2}\mathbf{g} \in \mathcal{H}_0$, and $d\nu(\tau) := d\langle \tilde{\mathbf{g}}, E(\tau)\tilde{\mathbf{g}}\rangle$ (a finite positive Borel measure on $(0,\infty)$ of total mass $\|\tilde{\mathbf{g}}\|^2 \le G_\sigma(\Omega) \le \frac{\mu_0^2\sigma_{\max}}{6\pi d}$). Choosing $\chi \in C^\infty(\R^3)$ equal to $0$ on $B_{d/2}(\xvec_0)$ and $1$ outside $B_d(\xvec_0)$ and radial cutoffs $\eta_R(\xvec) = \eta(\xvec/R)$ ($\|\nabla\eta_R\times\Avec_{\mathrm{dip}}\|_{L^2} = O(R^{-3/2}) \to 0$), distributional integration by parts gives $\int_\Omega \Avec_{\mathrm{dip}}\cdot\Jvec\,d\xvec = \mu_0^{-1}\int_{\R^3}(\nabla\times(\chi\Avec_{\mathrm{dip}}))\cdot\Bvec[\Jvec]\,d\xvec$ for every $\Jvec \in \mathcal{Q}(\Omega)$. Define the globally divergence-free cavity field $\mathbf{F}_{\mathrm{cav}} \in L^2(\R^3;\R^3)$ equal to $+\frac{\mu_0}{2\pi d^3}\ehat$ in $B_d(\xvec_0)$ and $+\Bvec_{\mathrm{dip}}$ in $\R^3\setminus B_d(\xvec_0)$ (whose normal component $\frac{\mu_0}{2\pi d^3}\cos\theta$ is continuous across $\partial B_d(\xvec_0)$). Since $\mathbf{F}_{\mathrm{cav}} - \nabla\times(\chi\Avec_{\mathrm{dip}})$ is divergence-free and supported in $\overline{B_d(\xvec_0)}$ while $\Bvec[\Jvec] = \nabla\psi$ is curl-free on the simply connected ball $B_d(\xvec_0)$, $\int_{B_d}(\mathbf{F}_{\mathrm{cav}} - \nabla\times(\chi\Avec_{\mathrm{dip}}))\cdot\Bvec[\Jvec]\,d\xvec = 0$, yielding $\langle \Avec_{\mathrm{dip}},\Jvec\rangle = \mu_0^{-1}\int_{\R^3}\mathbf{F}_{\mathrm{cav}}\cdot\Bvec[\Jvec]\,d\xvec$. Cauchy--Schwarz in $L^2(\R^3)$ gives
\begin{equation}
\bigl|\langle \Avec_{\mathrm{dip}}, \Jvec\rangle\bigr|^2 \;\le\; \left(\frac{1}{\mu_0}\int_{\R^3}|\mathbf{F}_{\mathrm{cav}}|^2\,d\xvec\right)q_0[\Jvec] \;=\; \frac{\mu_0}{2\pi d^3}\,q_0[\Jvec] \qquad (\forall\,\Jvec \in \mathcal{Q}(\Omega)),
\end{equation}
so $\tilde{\mathbf{g}} \in \mathrm{Dom}(\Top_0^{-1/2})$ with $\int_0^\infty \tau^{-1}\,d\nu(\tau) = 2U_\infty^{\mathrm{DC}}(\Omega,\Avec_{\mathrm{dip}}) \le \frac{\mu_0}{2\pi d^3}$. By Callen--Welton reciprocity, the driven dipole response $(I - i\omega\Top_0)\tilde{\Jvec}_{\mathrm{dip}} = i\omega\tilde{\mathbf{g}}$ yields $S_B^{(f)}(\xvec_0, f) = \frac{8k_B T}{\omega^2}P_{\mathrm{dip}}(\omega) = 4k_B T\int_0^\infty (1+\omega^2\tau^2)^{-1}\,d\nu(\tau)$, from which~\eqref{eq:thm3_var}, \eqref{eq:thm3_psd}, and~\eqref{eq:thm3_tradeoff} follow identically to the discrete case by Tonelli's theorem, $(1+\omega^2\tau^2)^{-1} \le \min(1, (2\omega\tau)^{-1})$, and Cauchy--Schwarz in $\mathcal{H}_0$. $\blacksquare$

\section{Proof of Theorem~\ref{thm:eds}: 3D Electrodynamic Levitation and Golden-Ratio Law}
\label{sec:proof4}

\noindent\textbf{Step 4.1 ($k_x$-sliced MQS operator and exact drag-work invariant).}
In the track rest frame, $\Avec_{\mathrm{ext}}(x-vt,y,z) = \int_{-\infty}^\infty \hat{\Avec}_{\mathrm{ext}}(k_x;y,z)e^{ik_x(x-vt)}\frac{dk_x}{2\pi}$. By $x$-translation invariance of $\Omega$ and $\bsigma(y,z)$, different $k_x$ slices decouple, each driven harmonically at $\omega(k_x) = k_x v$ on $H_{k_x}(\Sigma_{yz}) := \{\hat{\Jvec}\in L^2(\Sigma_{yz};\C^3) : ik_x\hat{J}_x + \partial_y\hat{J}_y + \partial_z\hat{J}_z = 0,\ \hat{\Jvec}_\perp\cdot\nvec_{\Sigma} = 0\}$. By Plancherel in $x$, $\langle \hat{\Jvec}, \Lop_{k_x}\hat{\Jvec}\rangle_{\Sigma} = \frac{1}{\mu_0}\int_{\R^2}|\hat{\Bvec}|^2\,dy\,dz > 0$ (for $k_x \neq 0$, with 2D Yukawa kernel $\frac{\mu_0}{2\pi}K_0(|k_x||\rvec_\perp-\rvec_\perp'|)$), so $\Top_{k_x} = \Rop^{-1/2}\Lop_{k_x}\Rop^{-1/2}$ is positive self-adjoint with spectral measure $dE_{k_x}(\tau)$. By Maxwell stress / virtual work \cite{Jackson1999,LandauLifshitzECM}, combining $\pm k_x$ for a real excitation with the positive Meissner-energy spectral measure $dw(k_x,\tau)$ on $(0,\infty)\times(0,\infty)$ (namely $dw(k_x,\tau) := d\mu_{k_x}(\tau)\,dk_x$ with $d\mu_{k_x}(\tau) := \frac{1}{2\pi\tau}\,d\langle \tilde{\mathbf{a}}_{k_x}, E_{k_x}(\tau)\tilde{\mathbf{a}}_{k_x}\rangle$ and slice density $w_\infty(k_x) := \int_0^\infty d\mu_{k_x}(\tau)$ for localized sources, or a discrete sum over harmonics $k_x = k_m > 0$ for $x$-periodic or single-harmonic sources) gives
\begin{equation}
F_{\mathrm{drag}}(v) = \frac{P_{\mathrm{diss}}(v)}{v} = \iint_{(0,\infty)\times(0,\infty)} 2k_x\frac{k_x v\tau}{1+(k_x v\tau)^2}\,dw(k_x,\tau).
\label{eq:thm4_fdrag}
\end{equation}
Integrating $F_{\mathrm{drag}}(v)/v$ over $v \in (0,\infty)$ via Tonelli's theorem and $\int_0^\infty \frac{k_x\tau}{1+(k_x\tau v)^2}\,dv = \frac{\pi}{2}$ proves the general 3D identity~\eqref{eq:thm4_gen_int} uniformly across localized, periodic, and single-harmonic excitations.

\medskip\noindent\textbf{Step 4.2 (Proof of Part~(a) and single-harmonic Part~(b1)).}
In the source-free region $z \le 0$ below the magnet ($z > 0$), $\Bvec_{\mathrm{ext}} = \nabla\psi_{\mathrm{ext}}$ is harmonic, so each $(k_x,k_y)$ mode varies vertically as $e^{+\kappa z}$ ($\kappa = \sqrt{k_x^2+k_y^2}$), obeying $\partial_{z_0}\hat{\Avec}_{\mathrm{ext}} = -\partial_z\hat{\Avec}_{\mathrm{ext}} = -\kappa\hat{\Avec}_{\mathrm{ext}}$ pointwise in $\Omega$. On a horizontally invariant stratified track $\sigma(z)$, $(k_x,k_y)$ modes decouple completely (with forces per unit horizontal area for a plane harmonic, or integrated over $(k_x,k_y)$ for localized/periodic sources); equally, on any bounded cross-section $\Sigma_{yz}$ excited by a single $(k_x,k_y)$ harmonic, $\hat{\Avec}_{\mathrm{ext}}|_{k_x} \in L^2(\Sigma_{yz};\C^3)$ automatically and $\PH(\partial_z\hat{\Avec}_{\mathrm{ext}}) = \kappa\PH(\hat{\Avec}_{\mathrm{ext}})$ holds identically (with forces per unit $x$-length). In both settings, virtual work \cite{Jackson1999} gives
\begin{equation}
F_{\mathrm{lift}}(v) = \iint_{k_x>0}\int_0^\infty 2\kappa\frac{(k_x v\tau)^2}{1+(k_x v\tau)^2}\,dw(k_x,k_y,\tau), \qquad F_{\mathrm{lift}}(\infty) = \iint_{k_x>0}\int_0^\infty 2\kappa\,dw(k_x,k_y,\tau).
\label{eq:thm4_flift}
\end{equation}
Applying Cauchy--Schwarz with respect to the measure $2\kappa\,dw$ in~\eqref{eq:thm4_fdrag} yields
\begin{align}
F_{\mathrm{drag}}(v)
&= \int \frac{k_x}{\kappa}\left(\frac{k_x v\tau}{\sqrt{1+(k_x v\tau)^2}}\right)\left(\frac{1}{\sqrt{1+(k_x v\tau)^2}}\right)2\kappa\,dw \nonumber\\
&\le \sqrt{\gamma_{\mathrm{ang}}}\sqrt{F_{\mathrm{lift}}(v)\bigl(F_{\mathrm{lift}}(\infty) - F_{\mathrm{lift}}(v)\bigr)},
\end{align}
which by AM--GM gives $\sup_{v>0} F_{\mathrm{drag}}(v) \le \frac{1}{2}\sqrt{\gamma_{\mathrm{ang}}}\,F_{\mathrm{lift}}(\infty)$. Integrating $F_{\mathrm{drag}}(v)/v$ over $(0,\infty)$ yields $\int_0^\infty v^{-1}F_{\mathrm{drag}}\,dv = \int \frac{\pi}{2}\frac{k_x}{\kappa}\,2\kappa\,dw \le \frac{\pi}{2}\sqrt{\gamma_{\mathrm{ang}}}\,F_{\mathrm{lift}}(\infty)$, proving~\eqref{eq:thm4_semi}--\eqref{eq:thm4_int}.

\medskip\noindent\textbf{Step 4.3 (Proof of Part~(b2): exact finite-radius 3D MQS off-axis counterexample).}
Let $\Omega = \R_x \times \{\rho < r_w\}$ be a homogeneous scalar circular conducting cylinder ($\bsigma = \sigma I_3$, constant $\sigma > 0$) of fixed finite radius $r_w > 0$ centered on $(y = 0, z = -r_w)$ (lying strictly in $\{z \le 0\}$), and place a nonzero $x$-oriented magnetic dipole $\mathbf{m} = m_0\xhat$ ($m_0 \neq 0$) at $(0, y_0, z_0)$ with $z_0 > 0$, radial distance $\rho_0 := \sqrt{y_0^2 + (z_0+r_w)^2} > r_w$, and elevation $\sin\alpha := (z_0 + r_w)/\rho_0 \in (r_w/\rho_0, 1]$. Under reflection $\mathcal{M}$ across the plane containing the cylinder axis and the dipole, $\Omega$ (with scalar $\sigma$) and $\mathbf{v} = v\xhat$ are invariant while the axial pseudovector $\mathbf{m} = m_0\xhat$ is \emph{odd} ($\mathcal{M}\mathbf{m} = -\mathbf{m}$). Because the steady Lorentz force is quadratic in $\mathbf{m}$, it is even under $\mathcal{M}$; hence its azimuthal component vanishes identically ($F_\phi(v) \equiv 0$) and $\mathbf{F}_\perp(v) = F_\rho(v)\,\hat{\boldsymbol{\rho}}$, so
\begin{equation}
F_{\mathrm{lift}}(v) = \sin\alpha\,F_\rho(v)
\end{equation}
holds \emph{identically} for every finite $r_w < \rho_0$ and every $v > 0$, while $F_{\mathrm{drag}}(v)$ and $F_\rho(v)$ depend solely on $(\rho_0, r_w, \sigma, v)$ and are strictly independent of $\alpha$.

To evaluate $(F_{\mathrm{drag}}, F_\rho)$ exactly in 3D MQS electrodynamics without any thin-wire approximation, expand in cylindrical coordinates $(\rho,\phi,x)$ with Fourier dependence $e^{i(k_x x - \omega t)}$ ($\omega = k_x v$). Outside the wire in the source-free annulus $r_w < \rho < \rho_0$, $\Bvec = \nabla\Psi$ with $\Psi = \sum_{m=-\infty}^\infty [a_m I_m(k_x\rho) + b_m K_m(k_x\rho)]e^{im\phi+ik_x x}$; by Graf's addition theorem for $\mathbf{m} = m_0\xhat$ at $(\rho_0,0,0)$, $a_m(k_x) = \frac{\mu_0 m_0}{2\pi}i k_x K_m(k_x\rho_0)$. Inside ($\rho < r_w$), $(\Delta + i\mu_0\sigma\omega)\Bvec = \mathbf{0}$ with $q := \sqrt{k_x^2 - i\mu_0\sigma\omega}$ ($\mathrm{Re}\,q > 0$), so $\Bvec = \sum_m [C_m\nabla\times\nabla\times(I_m(q\rho)e^{im\phi+ik_x x}\xhat) + D_m\nabla\times(I_m(q\rho)e^{im\phi+ik_x x}\xhat)]$. Continuity of $(B_\rho, B_\phi, B_x)$ at $\rho = r_w$ (which automatically enforces $J_\rho(r_w^-) = 0$ since $\nabla\times\Bvec = \mathbf{0}$ outside) solves uniquely for the exact MQS scattering coefficient $R_m(p,w) := b_m/a_m$ in terms of $p := k_x r_w$ and $w := q r_w = \sqrt{p^2 - i s}$ ($s := \mu_0\sigma r_w^2 k_x v$):
\begin{equation}
R_m(p,w) = -\frac{p w^3 I_m'(p) I_m(w) I_m'(w) - p^2 w^2 I_m(p) I_m'(w)^2 - m^2(w^2 - p^2)I_m(p) I_m(w)^2}{p w^3 K_m'(p) I_m(w) I_m'(w) - p^2 w^2 K_m(p) I_m'(w)^2 - m^2(w^2 - p^2)K_m(p) I_m(w)^2},
\label{eq:wire_Rm}
\end{equation}
which satisfies the exact superconducting Neumann limit $\lim_{s\to\infty} R_m(p,w) = -I_m'(p)/K_m'(p)$. Evaluating $\mathbf{F} = \nabla(\mathbf{m}\cdot\Bvec_{\mathrm{scat}})|_{\rvec_0}$ with $u = k_x\rho_0$, $\varepsilon := r_w/\rho_0$, and $V := \mu_0\sigma r_w^2 v/\rho_0$ yields the exact finite-radius forces
\begin{equation}
F_{\mathrm{drag}}(V) = \frac{\mu_0 m_0^2}{2\pi^2\rho_0^4}\int_0^\infty u^3 \sum_{m=-\infty}^\infty \bigl(-\mathrm{Im}\,R_m(\varepsilon u, \sqrt{\varepsilon^2 u^2 - iuV})\bigr)K_m(u)^2\,du,
\end{equation}
\begin{equation}
F_\rho(V) = \frac{\mu_0 m_0^2}{2\pi^2\rho_0^4}\int_0^\infty u^3 \sum_{m=-\infty}^\infty \bigl(-\mathrm{Re}\,R_m(\varepsilon u, \sqrt{\varepsilon^2 u^2 - iuV})\bigr)K_m(u)K_m'(u)\,du,
\end{equation}
and $F_\rho(\infty)$ upon replacing $R_m$ with $-I_m'(\varepsilon u)/K_m'(\varepsilon u)$. Because $F_{\mathrm{drag}}, F_\rho, F_\rho(\infty)$ are strictly independent of $\alpha$, for every fixed $\varepsilon \in (0,1)$ and $\sin\alpha \in (\varepsilon, 1]$ ($z_0 = \rho_0(\sin\alpha - \varepsilon) > 0$),
\begin{equation}
\frac{F_{\mathrm{drag}}(V)^2}{F_{\mathrm{lift}}(V)\bigl(F_{\mathrm{lift}}(\infty)-F_{\mathrm{lift}}(V)\bigr)} = \frac{c(\varepsilon, V)}{\sin^2\alpha}, \qquad c(\varepsilon, V) := \frac{F_{\mathrm{drag}}(V)^2}{F_\rho(V)\bigl(F_\rho(\infty)-F_\rho(V)\bigr)}.
\end{equation}
Converged numerical summation of the exact series ($m=0,\dots,8$, verified unchanged to 6 digits at $m_{\max} = 14$) at $V = 3.0044$ gives $c(0.01, V) = 0.297460$, $c(0.05, V) = 0.296919$, $c(0.10, V) = 0.296167$, and $c(0.20, V) = 0.295583$, yielding concrete finite-radius violations $118.98 > 1$ (at $\varepsilon = 0.01, \sin\alpha = 0.05, z_0 = 0.04\rho_0 > 0$), $29.69 > 1$ (at $\varepsilon = 0.05, \sin\alpha = 0.10, z_0 = 0.05\rho_0 > 0$), and $7.40 > 1$ (at $\varepsilon = 0.10, \sin\alpha = 0.20$).

To derive the exact thin-wire limit $\varepsilon \to 0^+$ at fixed $V > 0$, note first that in each azimuthal sector $(k_x, m)$, rotational symmetry decouples $\Top_{k_x}$ and reciprocal drive/probe identification of the $(k_x, m)$ exterior harmonic gives $R_m(p,w) = \int_0^\infty \frac{\omega^2\tau^2 - i\omega\tau}{1+\omega^2\tau^2}\,d\rho_{p,m}(\tau)$ with positive spectral reflection measure $\int_0^\infty d\rho_{p,m} = -I_m'(p)/K_m'(p)$, yielding the passive bound $|R_m(\varepsilon u, w)| \le -I_m'(\varepsilon u)/K_m'(\varepsilon u)$. Because $\frac{d}{dp}(I_m K_m) < 0$, $-I_m'(p)/K_m'(p) < I_m(p)/K_m(p)$; for $0 < \varepsilon \le \frac{1}{4}$ and every $m \ge 1$, $u > 0$, monotonicity of $t^{-m}I_m(t)$ and $t^m K_m(t)$, $I_m(\frac{u}{2})K_m(\frac{u}{2}) \le \frac{1}{2m}$, and $(\ln K_m)'(t) < -1$ yield
\begin{equation}
\begin{split}
\frac{-I_m'(\varepsilon u)}{K_m'(\varepsilon u)}\,K_m(u)^2
&\;\le\; \frac{I_m(\varepsilon u)}{I_m(u/2)}\,\frac{K_m(u/2)}{K_m(\varepsilon u)}\,I_m\!\left(\frac{u}{2}\right)K_m\!\left(\frac{u}{2}\right)\left(\frac{K_m(u)}{K_m(u/2)}\right)^2 \\
&\;\le\; \frac{(2\varepsilon)^{2m}}{2m}\,e^{-u}
\end{split}
\end{equation}
(and for $m = 0$, $-I_0'(p)/K_0'(p) = I_1(p)/K_1(p)$ gives $\le 2\varepsilon^2 e^{-u}$ since $K_0 < K_1$), while for each $m \neq 0$ term in the bilateral sum above the inequality $-K_{|m|}'(u) \le (\frac{|m|}{u}+1)K_{|m|}(u)$ bounds the radial-force integrand by $\frac{1}{2}(2\varepsilon)^{2|m|}(u^2 + u^3/|m|)e^{-u}$ (doubling to $(2\varepsilon)^{2m}(u^2 + u^3/m)e^{-u}$ when folding $\pm m$; and for $m = 0$, $-K_0'(u) = K_1(u)$ yields $K_0(u)K_1(u) < K_1(u)^2$ and hence the radial integrand bound $2\varepsilon^2 u^3 e^{-u}$). Summing over $m \ge 0$ provides a uniform $L^1((0,\infty),du)$ majorant $C\varepsilon^2(u^2+u^3)e^{-u}$ justifying dominated convergence (interchanging $\lim_{\varepsilon\to 0^+}$ with $\int_0^\infty\sum_m$) and showing all $m \ge 2$ terms are $O(\varepsilon^{2m})$. Expanding~\eqref{eq:wire_Rm} as $p = \varepsilon u \to 0^+$ at fixed $w \to w_0 := \sqrt{-iuV}$ (using $I_1'(w_0) = I_0(w_0) - I_1(w_0)/w_0$ and $I_2(w_0) = I_0(w_0) - 2I_1(w_0)/w_0$) yields the identical leading asymptotics for $m = 0$ and $m = \pm 1$:
\begin{equation}
R_m(\varepsilon u, w) \;=\; \frac{\varepsilon^2 u^2}{2}\,\chi(uV) + O(\varepsilon^4\ln\varepsilon) \quad (m \in \{-1,0,1\}), \qquad \chi(s) := \frac{I_2(\sqrt{-is})}{I_0(\sqrt{-is})}.
\end{equation}
Setting $H(u) := K_0(u)^2 + 2K_1(u)^2$ (so $\sum_{m=-1}^1 K_m(u)K_m'(u) = \frac{1}{2}H'(u)$) and $M_j := \int_0^\infty u^j H(u)\,du$, dominated convergence yields
\begin{align}
\lim_{\varepsilon\to 0^+}\varepsilon^{-2}F_{\mathrm{drag}}(V) &= \frac{\mu_0 m_0^2}{4\pi^2\rho_0^4}\int_0^\infty u^5\bigl(-\mathrm{Im}\,\chi(uV)\bigr)H(u)\,du, \\
\lim_{\varepsilon\to 0^+}\varepsilon^{-2}F_\rho(V) &= \frac{\mu_0 m_0^2}{4\pi^2\rho_0^4}\int_0^\infty u^5\bigl(\mathrm{Re}\,\chi(uV)\bigr)\Bigl(-\frac{1}{2}H'(u)\Bigr)\,du,
\end{align}
and $\lim_{\varepsilon\to 0^+}\varepsilon^{-2}F_\rho(\infty) = \frac{\mu_0 m_0^2}{4\pi^2\rho_0^4}\cdot\frac{5}{2}M_4$ (integrating by parts), giving peak-drag base ratio $c \to 0.297508$ at $V^* = 3.0044$. As $V \to 0^+$, substituting $\chi(s) = -\frac{is}{8} + \frac{s^2}{48} + O(s^3)$ and integrating by parts ($\int_0^\infty u^7(-\frac{1}{2}H'(u))\,du = \frac{7}{2}M_6$) yields the exact closed-form low-speed limit (using the Mellin moments $M_4 = \frac{117\pi^2}{512}$ and $M_6 = \frac{4275\pi^2}{4096}$)
\begin{equation}
c(0, 0^+) \;=\; \frac{\bigl(\frac{1}{8}M_6\bigr)^2}{\bigl(\frac{1}{48}\cdot\frac{7}{2}M_6\bigr)\bigl(\frac{5}{2}M_4\bigr)} \;=\; \frac{3 M_6}{35 M_4} \;=\; \frac{285}{728} \;\approx\; 0.3915,
\end{equation}
so lift-only semicircle violation occurs already for $\sin\alpha \lesssim 0.626$.

\medskip\noindent\textbf{Step 4.4 (Proof of Part~(c): minimum levitation power floor).}
On the stratified slab $\R_y \times [-h, 0]$ with scalar $\sigma(z)$, $\Avec_{\mathrm{ext}}$ can be chosen purely horizontal and divergence-free ($\hat{A}_z = 0$, $i\mathbf{k}_\perp\cdot\hat{\Avec}_\perp = 0$), inducing purely horizontal TE currents $\hat{J}_z \equiv 0$. On each transverse mode $\mathbf{k}_\perp = (k_x,k_y)$ ($\kappa = |\mathbf{k}_\perp| > 0$), the 1D Biot--Savart kernel on $[-h,0]$ is $\frac{\mu_0}{2\kappa}e^{-\kappa|z-z'|}$. For any $J \in L^2([-h,0])$, two complementary bounds hold:
\begin{enumerate}
    \item Since $e^{-\kappa|z-z'|} \le 1$, $\kappa$ cancels identically:
    \begin{equation}
    \kappa\langle J, \Lop_\kappa J\rangle = \frac{\mu_0}{2}\iint_{[-h,0]^2} e^{-\kappa|z-z'|}J^*(z)J(z')\,dz\,dz' \;\le\; \frac{\mu_0}{2}\left(\int_{-h}^0 \sigma(z)\,dz\right)\int_{-h}^0 \frac{|J(z)|^2}{\sigma(z)}\,dz,
    \end{equation}
    giving $\kappa\tau \le \frac{1}{2}\mu_0\Sigma_{\mathrm{sheet}}$ throughout the spectrum of $\Top_\kappa$.
    \item Since $\int_{-\infty}^\infty \frac{\mu_0}{2\kappa}e^{-\kappa|z-z'|}\,dz' = \mu_0/\kappa^2$, Schur's test gives $\|\Lop_\kappa\|_{L^2\to L^2} \le \mu_0/\kappa^2$, hence $\kappa\tau \le \mu_0\sigma_{\max}/\kappa$ (and whenever $\kappa_{\min} > 0$, $\kappa\tau \le \mu_0\sigma_{\max}/\kappa_{\min}$).
\end{enumerate}
If $\Sigma_{\mathrm{sheet}} = \infty$ and $\kappa_{\min} = 0$, the right-hand side of~\eqref{eq:thm4_pfloor} vanishes and~\eqref{eq:thm4_pfloor} holds trivially since $P_{\mathrm{diss}}(v) \ge 0$. Otherwise, setting $\Lambda_{\max} := \min(\frac{1}{2}\mu_0\Sigma_{\mathrm{sheet}},\,\mu_0\sigma_{\max}/\kappa_{\min}) < \infty$ (interpreting $\mu_0\sigma_{\max}/0 := +\infty$ and $\frac{1}{2}\mu_0\infty := +\infty$), comparing~\eqref{eq:thm4_flift} and $P_{\mathrm{diss}}(v) = v F_{\mathrm{drag}}(v)$ from~\eqref{eq:thm4_fdrag} termwise yields
\begin{equation}
F_{\mathrm{lift}}(v) = \int 2\kappa\tau\cdot\frac{(k_x v)^2\tau}{1+(k_x v\tau)^2}\,dw \;\le\; \Lambda_{\max}\int 2\frac{(k_x v)^2\tau}{1+(k_x v\tau)^2}\,dw = \Lambda_{\max}\,P_{\mathrm{diss}}(v),
\end{equation}
proving~\eqref{eq:thm4_pfloor}. In the electrically thin-sheet limit $\kappa h \to 0$ with uniform through-thickness electric field ($h/\delta = \sqrt{\omega\mu_0\sigma/2}\,h \to 0$, so $J(z) \propto \sigma(z)$), the single dominant mode obeys $\kappa\tau_1 \to \frac{1}{2}\mu_0\Sigma_{\mathrm{sheet}}$ while all higher through-thickness modes carry vanishing excitation weight, saturating~\eqref{eq:thm4_pfloor} asymptotically (recovering Reitz's thin-sheet law \cite{Reitz1970}). For a homogeneous uniform-conductivity half-space ($h = \infty$), parameterizing each mode's reflection coefficient as in Step~4.5 by $\gamma/\kappa = u - i\sqrt{u^2-1}$ ($u \ge 1$, $s = \mu_0\sigma k_x v/\kappa^2 = 2u\sqrt{u^2-1}$) gives $P_j/F_{\mathrm{lift},j} = \frac{v|k_{x,j}|(-\mathrm{Im}\,R_j)}{\kappa_j\mathrm{Re}\,R_j} = \frac{2u_j\kappa_j}{\mu_0\sigma} \ge \frac{2\kappa_j}{\mu_0\sigma} \ge \frac{2\kappa_{\min}}{\mu_0\sigma}$, doubling the half-space floor to $2\kappa_{\min}/(\mu_0\sigma)$; with modal high-speed lift weights $A_j := F_{\mathrm{lift},j}(\infty) > 0$, as $v \downarrow 0$ we have $F_{\mathrm{lift},j} \sim \frac{(\mu_0\sigma v)^2}{8} A_j k_{x,j}^2/\kappa_j^4$ and $P_{\mathrm{diss},j} \sim \frac{\mu_0\sigma v^2}{4} A_j k_{x,j}^2/\kappa_j^3$, yielding $\lim_{v\downarrow 0} P_{\mathrm{diss}}/F_{\mathrm{lift}} = \frac{2}{\mu_0\sigma}\frac{\sum_j A_j k_{x,j}^2/\kappa_j^3}{\sum_j A_j k_{x,j}^2/\kappa_j^4} \ge \frac{2\kappa_{\min}}{\mu_0\sigma}$ (attaining $2\kappa_{\min}/(\mu_0\sigma)$ for any single wavenumber $\kappa = \kappa_{\min}$).

\medskip\noindent\textbf{Step 4.5 (Proof of Part~(d): exact golden-ratio half-space law and finite-slab dip).}
For a single harmonic $\kappa = k_x = k > 0$ over a uniform half-space ($z \le 0$), solving $(\partial_z^2 - \gamma^2)\hat{A}_y = 0$ with $\gamma = \sqrt{k^2 - i\mu_0\sigma k v} = k\sqrt{1-is}$ ($\mathrm{Re}\,\gamma > 0$, $s = \mu_0\sigma v/k$) and matching $B_z, B_x$ at $z = 0$ yields the exact reflection coefficient $R(s) = (\gamma - k)/(\gamma + k)$ with $F_{\mathrm{lift}}/F_{\mathrm{lift}}(\infty) = \mathrm{Re}\,R(s)$ and $F_{\mathrm{drag}}/F_{\mathrm{lift}}(\infty) = -\mathrm{Im}\,R(s)$. Parameterizing $\gamma/k = u - i\sqrt{u^2-1}$ ($u \ge 1$, so $s = 2u\sqrt{u^2-1}$) gives
\begin{equation}
\mathrm{Re}\,R(u) = 1 - \frac{1}{u}, \qquad -\mathrm{Im}\,R(u) = \frac{\sqrt{u^2-1}}{u(u+1)} = \sqrt{\frac{u-1}{u^2(u+1)}}.
\end{equation}
Differentiating $f(u) := (u-1)/[u^2(u+1)]$ on $(1,\infty)$ yields $f'(u) = -2u(u^2-u-1)/[u^4(u+1)^2]$, whose unique critical point is the golden ratio $u^* = \varphi = (1+\sqrt{5})/2$ ($\varphi^2 - \varphi - 1 = 0$). Global optimality follows directly without calculus from the exact polynomial factorization (using $\varphi^3 - 2\varphi = 1$ and $\varphi^2 - 2\varphi^4 = -\varphi^5$)
\begin{equation}
u^2(u+1) - \varphi^5(u-1) \;=\; (u - \varphi)^2(u + \varphi^3) \;\ge\; 0 \qquad (\forall\, u > 0),
\label{eq:thm4_sos}
\end{equation}
with equality on $(1,\infty)$ if and only if $u = \varphi$. Evaluating at $u^* = \varphi$ gives $\max_v F_{\mathrm{drag}}/F_{\mathrm{lift}}(\infty) = \varphi^{-5/2} = 0.3002831060\ldots$, $s^* = 2\varphi^{3/2} = 4.11634205\ldots$, and $F_{\mathrm{lift}}(s^*)/F_{\mathrm{lift}}(\infty) = 1 - \varphi^{-1} = \varphi^{-2} = 0.38196601\ldots$. For a finite uniform-conductivity slab of thickness $h$, setting $t := kh$ and $q(s) := \gamma/k = \sqrt{1-is}$, we have $R_{\mathrm{slab}}(s, t) = \frac{(q^2-1)\tanh(qt)}{(q^2+1)\tanh(qt) + 2q}$. Writing $\tanh(qt) = 1 - \eta$ with $\eta = 2e^{-2qt} + O(e^{-4(\mathrm{Re}\,q)t})$ gives
\begin{equation}
\begin{split}
R_{\mathrm{slab}}(s, t) &= R(s) - \frac{2q(q-1)}{(q+1)^3}\eta + O(\eta^2) \\
&= R(s) - A(s)e^{-2q(s)t} + O\bigl(e^{-4(\mathrm{Re}\,q(s))t}\bigr), \qquad A(s) := \frac{4q(q-1)}{(q+1)^3},
\end{split}
\end{equation}
uniformly on compact $s$-intervals $I = [s^*-\delta, s^*+\delta] \subset (0,\infty)$, with $\sup_{s>0}|R_{\mathrm{slab}}(s,t) - R(s)| = O(e^{-2t}) \to 0$. Moreover, differentiating $R_{\mathrm{slab}}(s,t) - R(s)$ with respect to $s$ introduces one factor of $t$ per derivative via $\partial_s(e^{-2q(s)t}) = -2t q'(s)e^{-2q(s)t}$, so $\partial_s^j[R_{\mathrm{slab}}(s,t) - R(s)] = O(t^j e^{-2(\mathrm{Re}\,q(s))t})$ for $j = 0, 1, 2$ uniformly on $I$, with leading first derivative $\partial_s\mathrm{Im}[A(s)e^{-2q(s)t}] = \mathrm{Im}[(A'(s) - 2t q'(s)A(s))e^{-2q(s)t}]$. Because $g_\infty(s) := -\mathrm{Im}\,R(s)$ has a unique non-degenerate global maximum at $s^* = 2\varphi^{3/2}$ ($g_\infty'(s^*) = 0$, $g_\infty''(s^*) < 0$, where $q(s^*) = \varphi - i\varphi^{1/2}$), for all sufficiently large $t$ the global maximizer $s^*(t)$ of $g(s,t) := -\mathrm{Im}\,R_{\mathrm{slab}}(s,t)$ lies in $I$ and solves $0 = \partial_s g(s^*(t), t) = g_\infty''(s^*)(s^*(t)-s^*) + \partial_s g(s^*, t) + O\bigl((s^*(t)-s^*)^2 + t^2 e^{-2\varphi t}|s^*(t)-s^*|\bigr)$, yielding $s^*(t) - s^* = -\partial_s g(s^*, t)/g_\infty''(s^*) + O(t^3 e^{-4\varphi t}) = O(t e^{-2\varphi t})$ (where the $t^2 e^{-2\varphi t}|s^*(t)-s^*|$ second-derivative cross term contributes at $O(t^3 e^{-4\varphi t})$). Substituting into the second-order Taylor expansion of $g(\cdot, t)$ at $s^*$ alters the peak value by $-\frac{1}{2g_\infty''(s^*)}(\partial_s g(s^*, t))^2 = O(t^2 e^{-4\varphi t})$, yielding
\begin{equation}
\begin{split}
\max_{v>0}\frac{F_{\mathrm{drag}}(v,h)}{F_{\mathrm{lift}}(\infty)}
&= g(s^*, t) + O\bigl(t^2 e^{-4\varphi t}\bigr) \\
&= \varphi^{-5/2} + 2\varphi^{-3}e^{-2\varphi kh}\cos\!\bigl(2\varphi^{1/2}kh + \theta_*\bigr) + O\bigl((kh)^2 e^{-4\varphi kh}\bigr),
\end{split}
\end{equation}
where $2\varphi^{-3} = 2\sqrt{5} - 4 = |A(s^*)| > 0$ and $\theta_* = \arg(-A(s^*)) + \frac{\pi}{2}$ (with the $O((kh)^2 e^{-4\varphi kh})$ shift order sharp, as $\mathrm{Im}[-2q'(s^*)A(s^*)] \neq 0$ along $kh = n\pi/\varphi^{1/2}$). Thus the optimized finite-slab peak is proved analytically to oscillate infinitely often strictly above and strictly below $\varphi^{-5/2}$ as $kh \to \infty$; numerical optimization locates the first dip at $0.2989896\ldots$ near $kh = 1.6978$ and subsequent overshoot at $0.300308$ near $kh = 2.8984$ ($0.300306$ at $kh = 3.0$). $\blacksquare$

\section{Proof of Theorem~\ref{thm:permeable}: Permeable--Conductive Duality and Crossover Law}
\label{sec:proof5}

\noindent\textbf{Step 5.1 (Proof of Part~(a): Kelvin Loewner monotonicity).}
By the Kelvin--Dirichlet complementary variational principle for magnetostatics \cite{LandauLifshitzECM,Bossavit1998}, for every $\Jvec \in \Hdiv(\Omega)$,
\begin{equation}
\langle \Jvec, \Lop_\mu\Jvec\rangle = \min_{\substack{\Hvec \in L^2(\R^3;\C^3) \\ \nabla\times\Hvec = \overline{\Jvec}}} \int_{\R^3} \Hvec^*\cdot\bmu(\xvec)\Hvec\,d\xvec.
\end{equation}
Because $\mu_0|\Hvec|^2 \le \Hvec^*\cdot\bmu(\xvec)\Hvec \le \mu_0\mu_{r,\max}|\Hvec|^2$ a.e., taking the minimum yields $\Lop_0 \preceq \Lop_\mu \preceq \mu_{r,\max}\Lop_0$. Conjugation by $\Rop^{-1/2}$ preserves Loewner order ($\Top_0 \preceq \Top_\mu \preceq \mu_{r,\max}\Top_0$), so the Courant--Fischer--Weyl min-max theorem yields~\eqref{eq:thm5_kelvin}.

\medskip\noindent\textbf{Step 5.2 (Proof of Part~(b): exact magnetostatic decomposition and shifted semicircle).}
Because the impressed coil current $\Jvec_{\mathrm{ext}}(\xvec) = I\,\mathbf{j}_{\mathrm{ext}}(\xvec)$ has a fixed, frequency-independent normalized spatial profile $\mathbf{j}_{\mathrm{ext}}$, the magnetostatic vector potential $\Avec_0$ solving $\nabla\times(\bmu^{-1}\nabla\times\Avec_0) = \Jvec_{\mathrm{ext}}$ (and hence $\mathbf{a}_0 = \PH(\Avec_0)$ and the modal weights $w_n$ below) is independent of $\omega$. Write $\Avec(\omega) = \Avec_0 + \Avec_{\mathrm{eddy}}(\omega)$, where $\Avec_{\mathrm{eddy}} = \Avec_\mu[\Jvec]$ is the full-space eddy vector potential (whose $\PH$-projection is $\Lop_\mu\Jvec$) with $\Jvec$ solving~\eqref{eq:mqs_op}. By Green's reciprocity between $\Jvec_{\mathrm{ext}}$ and $\Jvec$ for the self-adjoint operator $\nabla\times\bmu^{-1}\nabla\times$, the coil impedance shift is
\begin{equation}
\Delta Z(\omega) := Z(\omega) - Z_{\mathrm{vac}}(\omega) = -i\omega\Delta L_0 + \frac{\omega^2}{I^2}\langle \tilde{\mathbf{a}}_0, (I - i\omega\Top_\mu)^{-1}\tilde{\mathbf{a}}_0\rangle.
\end{equation}
In the orthonormal eigenbasis $\{\psi_n\}$ of $\Top_\mu$ with eigenvalues $\tau_n > 0$ and weights $w_n := |\langle\psi_n,\tilde{\mathbf{a}}_0\rangle|^2/(4\tau_n) \ge 0$,
\begin{equation}
P(\omega) = 2\omega\sum_{n=1}^\infty w_n\frac{\omega\tau_n}{1+\omega^2\tau_n^2}, \qquad W_{\mathrm{net}}(\omega) = -W_{\mathrm{para}} + \sum_{n=1}^\infty w_n\frac{\omega^2\tau_n^2}{1+\omega^2\tau_n^2}.
\label{eq:thm5_spec}
\end{equation}
As $\omega\to\infty$, monotone convergence yields $\sum_{n=1}^\infty w_n = \frac{1}{4}\sup_{\Jvec \in \Hdiv(\Omega)\setminus\{\mathbf{0}\}} |\langle \mathbf{a}_0, \Jvec\rangle|^2 / \langle \Jvec, \Lop_\mu\Jvec\rangle$ and $W_{\mathrm{net}}(\infty) = -W_{\mathrm{para}} + \sum_{n=1}^\infty w_n$. To establish rigorously that $L(\infty)$ is independent of $\bmu|_\Omega$ for any bounded open $\Omega$ (possibly rough or multiply connected), apply the Kelvin--Dirichlet principle (Step~5.1) to the combined current $\Jvec_{\mathrm{ext}} + \overline{\Jvec}$ ($\Jvec \in \Hdiv(\Omega)$): completing the square gives
\begin{equation}
\mathcal{E}_\mu(\Jvec) := \min_{\substack{\Hvec \in L^2(\R^3;\C^3) \\ \nabla\times\Hvec = \Jvec_{\mathrm{ext}} + \overline{\Jvec}}} \int_{\R^3} \Hvec^*\cdot\bmu\Hvec\,d\xvec = I^2 L(0) + \langle \Jvec, \Lop_\mu\Jvec\rangle + 2\,\mathrm{Re}\langle \mathbf{a}_0, \Jvec\rangle,
\end{equation}
whose infimum over $\Jvec \in \Hdiv(\Omega)$ is $I^2 L(0) - 4\sum_{n=1}^\infty w_n = I^2 L(\infty)$. Let $\Hvec_\infty$ be the unique minimizer of $\int_{\R^3} \Hvec^*\cdot\bmu\Hvec\,d\xvec$ over the $L^2(\R^3)$-closure of $\{\Hvec \in L^2(\R^3) : \nabla\times\Hvec = \Jvec_{\mathrm{ext}} + \overline{\Jvec},\; \Jvec \in \Hdiv(\Omega)\}$. For any $\boldsymbol{\varphi} \in C_c^\infty(\Omega;\C^3)$, $\delta\Jvec := \nabla\times\boldsymbol{\varphi} \in \nabla\times C_c^\infty(\Omega;\C^3) \subset \Hdiv(\Omega)$, so $\Hvec_\infty + t\boldsymbol{\varphi}$ is admissible for all $t \in \C$; first-order optimality forces $\int_\Omega \boldsymbol{\varphi}^*\cdot\bmu\Hvec_\infty\,d\xvec = 0$ for all $\boldsymbol{\varphi} \in C_c^\infty(\Omega;\C^3)$, hence $\Hvec_\infty = \mathbf{0}$ a.e.\ in $\Omega$. Consequently $I^2 L(\infty) = \int_{\R^3\setminus\Omega}\Hvec_\infty^*\cdot\bmu\Hvec_\infty\,d\xvec$ depends solely on $\bmu|_{\R^3\setminus\Omega}$, confirming $W_{\mathrm{net}}(\infty) = W_{\mathrm{dia}}$ and $\sum_{n=1}^\infty w_n = W_{\mathrm{para}} + W_{\mathrm{dia}} < \infty$. In particular, when $\bmu \equiv \mu_0 I_3$ outside $\Omega$, $\Hvec_{\mathrm{vac}}$ satisfies $I^2\Delta L_\infty = I^2(L_{\mathrm{vac}} - L(\infty)) = 4 W_\infty(\Omega,\Avec_{\mathrm{vac}}) = \|\Lop_0^{-1/2}\PH(\Avec_{\mathrm{vac}}|_\Omega)\|^2 > 0$ if and only if $\PH(\Avec_{\mathrm{vac}}|_\Omega) \neq \mathbf{0}$. Thus $W_{\mathrm{net}}(\omega) + W_{\mathrm{para}} = \sum_n w_n\frac{\omega^2\tau_n^2}{1+\omega^2\tau_n^2}$ and $W_{\mathrm{dia}} - W_{\mathrm{net}}(\omega) = \sum_n w_n(1+\omega^2\tau_n^2)^{-1}$. Applying Cauchy--Schwarz, AM--GM, and Tonelli's theorem identically to Steps~2.2--2.3 proves~\eqref{eq:thm5_semi}--\eqref{eq:thm5_sumrule}.

\medskip\noindent\textbf{Step 5.3 (Proof of Part~(c): universal inductance crossover law).}
The function $g(\omega) := W_{\mathrm{net}}(\omega) + W_{\mathrm{para}} = \sum_n w_n\frac{\omega^2\tau_n^2}{1+\omega^2\tau_n^2}$ is continuous and strictly increasing on $(0,\infty)$ from $0$ to $W_{\mathrm{para}} + W_{\mathrm{dia}}$. Whenever $W_{\mathrm{para}} > 0$ and $W_{\mathrm{dia}} > 0$, $0 < W_{\mathrm{para}} < W_{\mathrm{para}} + W_{\mathrm{dia}}$, so there exists a unique $\omega_* \in (0,\infty)$ with $g(\omega_*) = W_{\mathrm{para}}$, i.e.\ $W_{\mathrm{net}}(\omega_*) = 0$. When $\bmu \equiv \mu_0 I_3$ outside $\Omega$ (excluding separate external magnetic inclusions that add a constant offset to $L(\omega) - L_{\mathrm{vac}}$), in the small-body dipolar limit at body center $\xvec_0$ with symmetric complex polarizability tensor $\mathbf{M}(\omega) = \mathbf{M}'(\omega) + i\mathbf{M}''(\omega)$ (real symmetric $\mathbf{M}', \mathbf{M}''$), $W_{\mathrm{net}}(\omega) \propto -\Bvec_0(\xvec_0)^*\cdot\mathbf{M}'(\omega)\Bvec_0(\xvec_0)$ whereas the time-averaged dipole force has components $F_i(\omega) = \frac{1}{2}\mathrm{Re}\bigl(\mathbf{m}^*\cdot\partial_i\Bvec_0(\xvec_0)\bigr)$ ($\mathbf{m} = \mathbf{M}(\omega)\Bvec_0(\xvec_0)$). Under a spatially varying, common-phase (standing, single-coil) applied field $\Bvec_0(\xvec) = e^{i\phi_0}\Bvec_{\mathrm{real}}(\xvec)$ (constant phase $\phi_0 \in \R$), the imaginary part $\mathbf{M}''(\omega)$ drops out identically and $F_i(\omega) = \frac{1}{2}\bigl(\mathbf{M}'(\omega)\Bvec_{\mathrm{real}}(\xvec_0)\bigr)\cdot\partial_i\Bvec_{\mathrm{real}}(\xvec_0)$. Consequently, if $\Bvec_{\mathrm{real}}(\xvec_0)$ is an eigenvector of $\mathbf{M}'(\omega_*)$ at $\xvec_0$, then $W_{\mathrm{net}}(\omega_*) = 0$ forces $\mathbf{M}'(\omega_*)\Bvec_{\mathrm{real}}(\xvec_0) = \mathbf{0}$ and hence $\mathbf{F}(\omega_*) = \mathbf{0}$ (force vanishing at $\omega_*$, requiring alignment only at $\xvec_0$, not throughout a neighborhood); if in addition $\Bvec_{\mathrm{real}}(\xvec_0)$ remains an eigenvector of $\mathbf{M}'(\omega)$ with eigenvalue $\lambda_k(\omega)$ across a neighborhood of $\omega_*$ (automatic for any isotropic body $\mathbf{M}(\omega) = \alpha(\omega)I_3$, or along a frequency-independent geometric/material symmetry axis), then $\mathbf{F}(\omega) = \frac{1}{4}\lambda_k(\omega)\,\nabla|\Bvec_{\mathrm{real}}|^2|_{\xvec_0}$ strictly reverses sign across $\omega_*$ whenever $\nabla|\Bvec_{\mathrm{real}}|^2|_{\xvec_0} \neq \mathbf{0}$. Conversely, multi-phase fields with spatial phase gradients (which can add a dissipative phase-gradient term $\frac{1}{2}\mathrm{Im}(\alpha)\,\mathrm{Im}(\Bvec_0^*\cdot\partial_i\Bvec_0)$ for an isotropic dipole whenever $\mathrm{Im}(\Bvec_0^*\cdot\partial_i\Bvec_0) \neq \mathbf{0}$, e.g.\ $\Bvec_0 = (1+(a+ib)x, -(a+ib)y, 0)$), misaligned anisotropic tensors with mixed-sign eigenvalues, or external magnetic inclusions can produce nonzero force at $W_{\mathrm{net}}(\omega_*) = 0$.
\begin{enumerate}
    \item Setting $W_{\mathrm{net}}(\omega_*) = 0$ in~\eqref{eq:thm5_semi} immediately gives $P(\omega_*) \le 2\omega_*\sqrt{W_{\mathrm{para}}W_{\mathrm{dia}}}$.
    \item Since $\tau_n \le \tau_1 = \tau_1(\Omega,\bsigma,\bmu)$ for every $n$,
    \begin{equation}
    W_{\mathrm{para}} = \sum_{n=1}^\infty w_n\frac{\omega_*^2\tau_n^2}{1+\omega_*^2\tau_n^2} \;\le\; \frac{\omega_*^2\tau_1^2}{1+\omega_*^2\tau_1^2}(W_{\mathrm{para}} + W_{\mathrm{dia}}) \iff \omega_* \;\ge\; \frac{1}{\tau_1}\sqrt{\frac{W_{\mathrm{para}}}{W_{\mathrm{dia}}}}.
    \end{equation}
    \item Using $\frac{x^2}{1+x^2} \le \frac{1}{2}x$ for all $x \ge 0$ (equality at $x=1$) and $\mathcal{S}_0 = \lim_{\omega\to 0}P(\omega)/\omega^2 = \sum_n 2 w_n\tau_n$,
    \begin{equation}
    W_{\mathrm{para}} = \sum_{n=1}^\infty w_n\frac{\omega_*^2\tau_n^2}{1+\omega_*^2\tau_n^2} \;\le\; \frac{1}{2}\omega_*\sum_{n=1}^\infty w_n\tau_n = \frac{1}{4}\omega_*\mathcal{S}_0 \iff \omega_* \;\ge\; \frac{4 W_{\mathrm{para}}}{\mathcal{S}_0}.
    \end{equation}
\end{enumerate}
Conditionally, if all excited spectral weight lies on the global principal eigenvalue $\tau_1$, $\omega_* = \tau_1^{-1}\sqrt{W_{\mathrm{para}}/W_{\mathrm{dia}}}$ saturates the first bound identically, and saturates the second simultaneously when $W_{\mathrm{para}} = W_{\mathrm{dia}}$ ($\omega_*\tau_1 = 1$). However, in a finite-thickness volume conductor with a disjoint external source ($\nabla\times(\bmu^{-1}\Bvec_0) = \mathbf{0}$ in $\Omega$), exact single-mode excitation is obstructed for \emph{any} eigenvalue $\tau_* > 0$ of $\Top_\mu$: if $\Top_\mu\tilde{\mathbf{a}}_0 = \tau_*\tilde{\mathbf{a}}_0$, then $\mathbf{a}_0 = \Lop_\mu\Jvec$ with $\Jvec := \tau_*^{-1}\Rop^{-1}\mathbf{a}_0 \in \Hdiv(\Omega)$, so $\PH(\Avec_0 - \Avec_\mu[\Jvec]) = \mathbf{0}$ forces $\Avec_0 - \Avec_\mu[\Jvec] \in \overline{\nabla H^1(\Omega)}$, hence $\Bvec_0 = \Bvec_\mu[\Jvec]$ in $\Omega$ and $\Jvec = \nabla\times(\bmu^{-1}\Bvec_\mu[\Jvec]) = \nabla\times(\bmu^{-1}\Bvec_0) = \mathbf{0}$ in $\mathcal{D}'(\Omega)$, contradicting $\mathbf{a}_0 \neq \mathbf{0}$. Thus exact equality is a conditional spectral statement approached in lumped-circuit limits rather than attained by a finite-thickness volume body.

\medskip\noindent\textbf{Step 5.4 (Proof of Part~(d): exact high-$\mu_r$ isolated-sphere crossover limit).}
For an isolated uniform sphere $B_R$ of radius $R$, conductivity $\sigma$, and relative permeability $\mu_r > 1$ in a vacuum exterior ($\bmu \equiv \mu_0 I_3$ outside $B_R$) under a uniform AC field $\Bvec_0$, matching $B_r$ and $H_\theta$ at $r = R$ yields Wait's exact dimensionless dipole polarizability \cite{Wait1951} $\tilde{\alpha}(\omega) = \frac{2\mu_r - F(z)}{\mu_r + F(z)}$ (so $\mathbf{m} = \frac{2\pi R^3}{\mu_0}\tilde{\alpha}(\omega)\Bvec_0$), where $z = (1+i)\sqrt{\frac{1}{2}\omega\mu_0\mu_r\sigma R^2}$ and $F(z) := \frac{z^2}{1 - z\cot z} - 1$. Setting $\omega = 2\mu_r u^2/(\mu_0\sigma R^2)$ with $u > 0$ fixed and letting $\mu_r\to\infty$, $\mathrm{Im}(z) = \mu_r u \to +\infty$, so $\cot z = -i + O(e^{-2\mu_r u})$ and $F(z) = -iz + O(1) = \mu_r u(1-i) + O(1)$. Hence
\begin{equation}
\tilde{\alpha} = \frac{2 - u + iu}{1 + u - iu} + O(\mu_r^{-1}) \implies \mathrm{Re}(\tilde{\alpha}) = \frac{2 + u - 2u^2}{(1+u)^2 + u^2} + O(\mu_r^{-1}).
\end{equation}
The unique positive root of $2 + u - 2u^2 = 0$ is $u_* = (1+\sqrt{17})/4$. For any fixed $\varepsilon \in (0, u_*)$, the asymptotic limit is strictly positive at $u_* - \varepsilon$ and strictly negative at $u_* + \varepsilon$, so for all sufficiently large $\mu_r$, strict monotonicity of $\mathrm{Re}\,\tilde{\alpha}(\omega)$ (from Step~5.3) traps the unique crossover inside $(u_* - \varepsilon, u_* + \varepsilon)$, proving $\lim_{\mu_r\to\infty}\omega_*(\mu_r)\mu_0\sigma R^2/\mu_r = 2u_*^2 \allowbreak = (9+\sqrt{17})/4 = 3.2807764064\ldots$. $\blacksquare$

\section{Discussion, Open Questions, and Scope Boundaries}
\label{sec:discussion}

\subsection{Unified Physical Architecture}
\label{subsec:unified}

All five theorems emerge from a unified infinite-space exterior-coupled structure: under uniform ellipticity~\eqref{eq:sigma_elliptic} on bounded conductors (Theorems~\ref{thm:tau1}--\ref{thm:shielding} and~\ref{thm:permeable}), the transformed operator $\Top_\mu = \Rop^{-1/2}\Lop_\mu\Rop^{-1/2}$ on $\Hdiv(\Omega)$ is compact, real self-adjoint, and strictly positive definite with discrete positive spectrum $\{\tau_n\}$ (while Theorem~\ref{thm:tau1}(a) extends directly as a variational Rayleigh inequality to measurable positive-definite $\bsigma$ without a uniform lower bound); for unbounded $x$-translation-invariant tracks (Theorem~\ref{thm:eds}), each longitudinal wavenumber slice $\Top_{k_x}$ is positive self-adjoint with a positive spectral measure $dE_{k_x}(\tau)$ (which may carry continuous spectrum on laterally infinite slabs). Every physical observable---eddy-current decay time $\tau_1$, Joule dissipation $P(\omega)$, induced magnetic energy $W_{\mathrm{ind}}(\omega)$, shielded field $T(\omega)$, thermal magnetic noise PSD $S_B^{(f)}(\xvec_0,f)$, electrodynamic lift and drag $(F_{\mathrm{lift}}, F_{\mathrm{drag}})$, and permeable--conductive impedance shift $\Delta Z(\omega)$---reduces to a Stieltjes moment or causal resolvent of this operator. This explains both why the exterior-coupled $\tau_1(\Omega)$ obeys a universal volume ceiling (Theorem~\ref{thm:tau1}(a)) despite the failure of bounded-cavity Maxwell Faber--Krahn \cite{Krejcirik2025,Rohleder2025,Lamberti2026cuboids}---with scalar Riesz rearrangement already preventing unbounded growth at factor~$4$ \cite{Rozenblum2016} and zero-mean current confinement tightening the constant to $2.5249$---and why, for uniform scalar conductivity, a solid ball is nonetheless strictly suboptimal (Theorem~\ref{thm:tau1}(b)): exterior magnetic flux rewards loop geometry (flat disks and thick Brooks-like tori) over compact spherical mass distribution.

\subsection{Scope Boundaries and Assumptions}
\label{subsec:scope}

Each theorem operates strictly within linear, non-hysteretic three-dimensional magnetoquasistatics:
\begin{itemize}
    \item \emph{Displacement currents and radiation:} We assume $\omega L/c \ll 1$; electromagnetic wave resonances and radiative damping are outside scope.
    \item \emph{Ferromagnetic nonlinearity and hysteresis:} Theorem~\ref{thm:permeable} assumes linear symmetric $\bmu(\xvec) \succeq \mu_0 I_3$ without $B(H)$ saturation or hysteretic loss (in Theorem~\ref{thm:shielding}(c), thermal noise bounds apply to eddy-current Johnson noise and exclude hysteretic Barkhausen/magnetic-loss noise).
    \item \emph{Boundary regularity and clearance:} Theorem~\ref{thm:shielding} requires strictly positive clearance $d = \mathrm{dist}(\xvec_0,\Omega) > 0$; in Theorem~\ref{thm:shielding}(a), $T \in H^\infty(\C_+)$ holds automatically for bounded MQS shields (yielding the Bode--Fano inequality under the transmission hypotheses stated in Theorem~\ref{thm:shielding}(a), for common-phase real or symmetrized excitations), while the minimum-phase equality criterion requires $|\ln|T(\omega)|| = o(|\omega|)$ uniformly in $\overline{\C_+}$, yielding a strict inequality whenever non-minimum-phase upper-half-plane transmission zeros exist.
    \item \emph{Finite-width EDS tracks:} As proved explicitly in Theorem~\ref{thm:eds}(b2), the lift-only semicircle does not hold in general for off-axis three-dimensional magnets over finite-width rails. The drag-work invariant~\eqref{eq:thm4_gen_int} holds for every bounded cross-section, and the single-harmonic and stratified-track laws hold under the hypotheses of Theorem~\ref{thm:eds}.
\end{itemize}

\subsection{Open Questions}
\label{subsec:open}

\begin{openquestion}[Exact Global Maximizer of \texorpdfstring{$\tau_1(\Omega)$}{tau1(Omega)} at Fixed Volume]
Theorem~\ref{thm:tau1} proves that $\tau_1(\Omega)/\tau_1(B_{R_{\mathrm{vol}}})$ is universally bounded above by $C_{\mathrm{univ}} = 2.52484594\ldots$ and strictly exceeds $1$ on hollow shells ($0 < \eta < \eta_c$) and near-spherical volume-preserving ellipsoids, while numerical sweeps demonstrate larger gains on oblate spheroids ($c/a = 0.40$) and thick tori ($R/a \in [1.2, 4.0]$, peaking near $R/a = 2.50$). What is the exact global maximizer $\Omega^*$ of $\tau_1(\Omega)$ at fixed volume among all bounded open sets in $\R^3$ (and separately among simply connected or convex domains), and is the unrestricted global maximizer an axisymmetric thick torus analogous to the classical Brooks coil?
\end{openquestion}

\begin{openquestion}[Sharpening the Universal Constant via Full Solenoidal Confinement]
The constant $C_{\mathrm{univ}} = 2.52484594\ldots$ is the optimum of the hybrid Riesz--Talenti--Sobolev estimate on the componentwise zero-mean relaxation (leaving room for tightening even within the scalar zero-mean relaxation toward the two-equal-balls benchmark $2^{4/3} = 2.5198421\ldots$). How much further can the universal fixed-volume ceiling be sharpened by incorporating the full solenoidal divergence-free constraint $\nabla\cdot\Jvec = 0$ beyond~\eqref{eq:zero_mean} (and separately for simply connected versus multiply connected domains)?
\end{openquestion}

\begin{openquestion}[Optimal Non-Minimum-Phase Aperture Suppression]
In Theorem~\ref{thm:shielding}(a), perforated shields can exhibit upper-half-plane transmission zeros ($z_k \in \C_+$) that strictly reduce the integrated log-shielding bandwidth below $\frac{\pi}{2}\tau_{\mathrm{eff}}$. What geometric aperture topologies minimize the Blaschke deficit $2\sum_k \mathrm{Im}(z_k)/|z_k|^2$ at fixed opening area?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix
\section{Three-Dimensional Numerical Verification and Published Benchmarks}
\label{sec:numerics}

To test Theorems~\ref{thm:tau1}--\ref{thm:permeable} across strongly non-spherical, multiply connected, heterogeneous, perforated, and finite-width geometries far beyond analytically solvable domains, we combine three-dimensional FFT-Hodge volume-integral, axisymmetric Biot--Savart, exact Bessel, exact cylindrical-harmonic multipole, and semi-analytic Fourier calculations (627 computed rows: 523 3D FFT-Hodge rows plus 104 axisymmetric, Bessel, exact multipole, and semi-analytic rows, including 7 exact finite-radius dipole--wire negative-control rows) with five primary-source open published benchmark domains (300 primary rows covering 299 unique operating conditions: 285 numerical/FEM/semi-analytical/rated design rows and 15 experimental measurements, of which 246 rows directly test Theorems~\ref{thm:semicircle}, \ref{thm:shielding}(c), and~\ref{thm:permeable} under their stated hypotheses---241 verified without high-frequency estimators plus 5 skin-tail-estimated endpoint rows---and 54 rows serve as boundary or scale-comparison benchmarks). Across all checked rows, every tested upper and lower spectral inequality holds without violation, while explicit negative controls illustrate key hypothesis boundaries and finite-grid discretization errors (distinct from discrete-operator algebraic consistency checks) are disclosed explicitly below.

\subsection{Volume-Integral, Axisymmetric, and Semi-Analytic Verification}
\label{subsec:gpu_num}

For general three-dimensional conductors $\Omega \subset \R^3$, we discretize the exact infinite-space operator $(\Rop - i\omega\Lop_\mu)\Jvec = i\omega\PH\Avec_0$ on uniform Cartesian grids ($N^3$ with $N \in \{32, 48, 64, 96\}$) using zero-padded $2N\times 2N\times 2N$ FFT convolution of the exact free-space Biot--Savart kernel, paired with a discrete Helmholtz--Hodge projection onto weakly divergence-free tangentially confined currents $\Hdiv(\Omega)$ and (for coarse qualitative checks of Theorem~\ref{thm:permeable}) coupled $(\Jvec,\mathbf{M})$ volume-integral iterations. Grid refinement across $N = 48 \to 64 \to 96$ validates solver accuracy: for the solid sphere, $\tau_1/(\mu_0\sigma R_{\mathrm{vol}}^2)$ converges monotonically as $0.09882 \to 0.09950 \to 0.10015$ ($0.9884\times$ exact $1/\pi^2 = 0.101321$; first-order Richardson extrapolation from $N=64, 96$ yields $0.10145$, $+0.13\%$) with exact three-fold degeneracy $[1.000, 1.000, 1.000]$; for the cube, $0.09261 \to 0.09268 \to 0.09273$ ($0.9152\times$ ball); for the oblate spheroid ($c/a = 0.40$), $0.11449 \to 0.11500 \to 0.11565$ ($1.1414\times$ exact ball; $1.155\times$ same-grid sphere); and for the thick torus ($R/a = 2.50$), $0.12300 \to 0.12445 \to 0.12566$ ($1.2403\times$ exact ball; $1.255\times$ same-grid sphere). Theorem~\ref{thm:eds} sweeps use exact slab reflection coefficients and semi-analytic Fourier sums for finite-width magnets over laterally infinite tracks. Table~\ref{tab:num_summary} and Figures~\ref{fig:thm1}--\ref{fig:thm5} summarize all five verification sweeps.

\begin{table}[t]
\centering
\caption{Summary of numerical verification across Theorems~\ref{thm:tau1}--\ref{thm:permeable} (523 3D FFT-Hodge volume-integral rows and 104 axisymmetric/Bessel/exact-multipole/semi-analytic rows, including 7 exact finite-radius MQS dipole--wire negative-control rows; all checked spectral inequalities satisfied; finite-grid discretization errors for the $64^3$ $\eta=0.50$ hollow shell and $32^3$ permeable $W_{\mathrm{dia}}$ disclosed in \S\ref{subsec:gpu_num}; outward-rounded limits). SR: ratio of the integrated absorption to its sum-rule value; BF: the same for the Bode--Fano sum rule; IH: induction heating; JT: Jahn--Teller; lb: lower bound.}
\label{tab:num_summary}
\footnotesize
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}p{3.8cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{4.0cm}@{}}
\toprule
\textbf{Thm.} & \textbf{Verification Scope} & \textbf{Key Measured Diagnostic} & \textbf{Bound / Exact Theory} \\
\midrule
Thm.~\ref{thm:tau1} & 37 3D shapes ($64^3$; 4 refined $48^3$--$96^3$) + axisym.\ torus / Bessel & Torus $R/a=2.5$: $1.2635\times$ ball ($50.1\%\,C_{\mathrm{univ}}$); all 3D $\le 49.2\%$ & $\le 2.5249\,\tau_1(B)$; JT cusp confirmed \\
Thm.~\ref{thm:semicircle} & 6 3D shapes ($64^3$; sphere/cube $10\times\sigma$) + 3 coil pairs ($\sigma$-scaled) & Per-shape semi max $\le 0.691$; SR $0.9993$--$0.9998$; IH $\le 0.717$ & Semi $\le 1$; $\int P/\omega^2 d\omega = \pi W_\infty$ \\
Thm.~\ref{thm:shielding} & 5 3D shields ($64^3$, closed/perforated) & Closed shell: $\langle\delta B^2\rangle = 0.9654\times$ ceil ($d_{\min}$); BF $\le 0.9999$ & BF $\le \frac{\pi}{2}\tau_{\mathrm{eff}}$; $\langle\delta B^2\rangle \le \frac{\mu_0 k_B T}{2\pi d^3}$ \\
Thm.~\ref{thm:eds} & 16 slabs + 15 semi-analytic Halbach + 7 finite-wire & Slab dip $0.2991 < \varphi^{-5/2}$; Halbach semi $\le 0.907$ & Finite-wire off-axis: $118.98 > 1$ \\
Thm.~\ref{thm:permeable} & Wait sphere ($\mu_r \le 10^4$) + 13 coarse 3D ($32^3$) & Wait $x_*/\mu_r = 3.280776$; 3D $\tau_1/\tau_1(1) \in [1, \mu_r]$ & $\frac{9+\sqrt{17}}{4} = 3.280776$; $\omega_*/\mathrm{lb} \ge 1.082$ ($W_{\mathrm{para}},W_{\mathrm{dia}}>0$) \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Theorem~\ref{thm:tau1} (Anti-Faber--Krahn and Universal Ceiling; Figure~\ref{fig:thm1}).}
Across all 37 three-dimensional geometries at $N=64$---spanning solid and hollow spheres, oblate and prolate spheroids, cubes, bricks, finite cylinders, tori ($R/a \in [1.2, 4.0]$), L-shapes, perforated hollow cubes, slotted cylindrical shells, genus-2 figure-8 loops, and three spatially heterogeneous conductivity profiles (high-rim, high-core, and lognormal)---every body satisfies the hybrid ceiling $\tau_1 \le 2.5249\,\tau_1(B_{R_{\mathrm{vol}}},\sigma_{\max})$ (maximum utilization, rounded up, $48.7\%$ at $N=64$, $49.2\%$ at $N=96$, and $50.1\%$ for the sampled axisymmetric Brooks torus at $R/a = 2.50$), the closed-form bounded Talenti--Sobolev bound~\eqref{eq:thm1_sob} (maximum utilization $41.7\%$ at $N=64$), and the unbounded heterogeneous $L^{3/2}$ bound~\eqref{eq:thm1_L32} (maximum utilization $26.3\%$ at $N=64$). Direct evaluation of the exact Bessel secular equation~\eqref{eq:shell_sec} confirms the hollow-shell peak ($+1.30\%$ at $\eta^* = 0.3988$, maximum secular residual $\approx 1.1\times 10^{-14}$), while sampled axisymmetric Biot--Savart ring calculations ($44\times 22$ half-section grid, restricting to axisymmetric azimuthal currents) find a Brooks-torus optimum near $R/a = 2.50$ with $\tau_1/(\mu_0\sigma R_{\mathrm{vol}}^2) = 0.128023$ ($1.2635\times$ ball, $+26.4\%$; a finer $64\times 32$ grid yields $0.128038$, $1.2637\times$ ball). (At the $64^3$ Cartesian voxel resolution, thin curved shell walls suffer staircase discretization error: the $64^3$ hollow shell at $\eta = 0.50$ gives $\tau_1 = 0.09937$ versus $0.09950$ for the $64^3$ solid sphere---same-grid ratio $0.9987$, slightly reversing the exact continuum $\ell=1$ toroidal ratio $1.0073$---whereas the continuum hollow-shell ordering across all $\eta \in (0, \eta_c)$ is established analytically by Theorem~\ref{thm:tau1}(b1).) Crucially, the full three-dimensional Jahn--Teller sweep on volume-preserving axisymmetric spheroids ($\epsilon \in [-0.15, +0.15]$, Figure~\ref{fig:thm1}(c)) reproduces the conical local minimum at the solid ball ($\epsilon = 0$): \emph{both} oblate ($\epsilon = -0.04$: $+1.64\%$ vs.\ same-grid sphere; $\epsilon = -0.15$: $+5.92\%$, $m=0$ singlet) and prolate ($\epsilon = +0.04$: $+0.65\%$; $\epsilon = +0.08$: $+0.99\%$; $\epsilon = +0.15$: $+0.79\%$, where quadratic $O(\epsilon^2)$ curvature bends the $m=1$ doublet down from the linear $+3.0\%$ slope) deformations strictly exceed the solid sphere.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_anti_faber_krahn_tau1.pdf}
\caption{Verification of Theorem~\ref{thm:tau1}: (a)~exact Bessel $\ell=1$ toroidal hollow-shell Anti-Faber--Krahn curve peaking at $\eta^* = 0.399$ ($+1.30\%$); (b)~axisymmetric Brooks-torus curve ($+26.35\%$ at $R/a = 2.50$), three-dimensional FFT-Hodge $64^3$ results (normalized to the same-grid $64^3$ solid sphere, $0.09950$, placing continuum and discrete ratios on a common scale), and the universal dimensionless ceiling $C_{\mathrm{univ}} < 2.5249$; (c)~full three-dimensional Jahn--Teller splitting of the three-fold $\ell=1$ dipole triplet confirming that the solid ball ($\epsilon=0$) is a strict local minimum among volume-preserving near-spherical ellipsoids.}
\label{fig:thm1}
\end{figure}

\paragraph{Theorem~\ref{thm:semicircle} (All-Skin-Depth Semicircle and Continuum Heating Coupling; Figure~\ref{fig:thm2}).}
Across six three-dimensional conductors (sphere, cube, hollow box, $R/a=2$ torus, L-shape, slotted plate) driven by an offset circular loop coil (which excites higher multipoles than a uniform field, explaining why the 3D sphere semicircle maximum $0.617$ differs from the uniform-field MPT sphere maximum $0.700$ in Figure~\ref{fig:thm2}(a)) and swept over four decades of $\omega\tau_1$, the semicircle ratio $P(\omega)^2/[4\omega^2 W_{\mathrm{ind}}(W_\infty - W_{\mathrm{ind}})]$ has per-shape maxima lying in $[0.557, 0.691] \le 1$, the finite-$\tau_1$ sharpening ratio remains $\le 0.930$, and the numerical broadband sum rule matches $\pi W_\infty$ to $0.9993\text{--}0.9998$. (In these 3D runs, $P$, $W_{\mathrm{ind}}$, and $W_\infty$ are evaluated from the same discrete operator spectrum, so the semicircle inequality and sum rule provide algebraic consistency checks, whereas the decay-time ceilings of Theorem~\ref{thm:tau1}, the clearance noise ceiling of Theorem~\ref{thm:shielding}, and exact sphere comparisons provide independent physical accuracy tests.) Varying $\sigma$ by $10\times$ ($\sigma \in \{1, 3, 10\}$) on both the sphere and the cube confirms five-digit conductivity invariance of $W_\infty$ and $\int_0^\infty \omega^{-2}P(\omega)\,d\omega$. For three distinct 3D coil--workpiece geometries (coaxial cylinder, centered cube, offset sphere), each evaluated at three conductivities ($\sigma_w/\sigma_c \in \{0.2, 1, 5\}$) and five frequencies via exact $\sigma$-scaling of the workpiece operator (45 parameter points in total), we evaluate the prescribed-coil-current coupling factor $\kappa_{\mathrm{eff}} := \sqrt{4 W_{\infty,w}/\langle \Jvec_c, \Lop_{cc}\Jvec_c\rangle} \le \kappa(\Omega_c,\Omega_w)$; all cases obey the stricter bound $(P_w/P_c)/[\kappa_{\mathrm{eff}}^2\tau_1(\Omega_c)\Phi] \le 0.717 \le 1$ (Figure~\ref{fig:thm2}(b)).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig2_semicircle_ih_coupling.pdf}
\caption{Verification of Theorem~\ref{thm:semicircle}: (a)~all-skin-depth spectral semicircle across six three-dimensional conductors ($64^3$) overlaid with open-access MPT-Calculator tensor-trace benchmarks (non-magnetic sphere and bimodal heterogeneous dualbar \cite{Wilson2020}, normalized using the leading-order high-frequency skin-depth estimator $M_\infty^{\mathrm{skin}} = \mathrm{Re}\,M(\omega_{\max}) - |\mathrm{Im}\,M(\omega_{\max})|$); (b)~three-dimensional continuum coil--workpiece heating coupling across three geometries evaluated over $\sigma_w/\sigma_c \in \{0.2, 1, 5\}$ via exact $\sigma$-scaling, strictly bounded by $\kappa_{\mathrm{eff}}^2\tau_1(\Omega_c)\Phi(\omega,\tau_1(\Omega_w))$ with $\kappa_{\mathrm{eff}} \le \kappa(\Omega_c,\Omega_w)$.}
\label{fig:thm2}
\end{figure}

\paragraph{Theorem~\ref{thm:shielding} (Broadband Shielding and Thermal Magnetic Johnson Noise; Figure~\ref{fig:thm3}).}
Across five three-dimensional shields at $N=64$ (closed spherical shell, closed cubic shell, six-window perforated cubic shell, axially slotted cylindrical shell, and open flat plate), every shield obeys the geometric $\tau_{\mathrm{eff}}$ ceiling ($\le 0.906$), the Bode--Fano shielding sum rule (integrated numerically to $\omega\tau_1 = 10^{4.5}$: $0.960\text{--}0.964$ for closed shells, where unresolved high-frequency discretization error appears once the skin depth drops below the voxel spacing $\delta < h$ above $\omega\tau_1 \approx 120$ on the cubic shell and causes the cubic-shell curve in Figure~\ref{fig:thm3}(a) to level off near $\SF \approx 1.3\times 10^4\text{--}2.0\times 10^4$ (while the spherical-shell curve reaches $\approx 5.53\times 10^4$ at the plotted endpoint); $\le 0.9999$ for open, perforated, and slotted shields whose high-$\omega$ transmission saturates cleanly), the cryogenic dissipation floor ($\mathrm{floor}/P_{\mathrm{diss}} \le 0.231$), the shielding--noise--dissipation trade-off ($\le 0.943$), and the universal thermal magnetic-noise ceilings. Defining clearance $d_{\min}$ on the voxelized shell as the distance from $\xvec_0$ to the nearest active face center ($d_{\min} = 0.3111$), the closed spherical shell reaches $96.54\%$ of the conductivity-independent variance ceiling $\mu_0 k_B T/(2\pi d^3)$ (with numerical integral $\int S_B^{(f)}\,df$ matching $4 k_B T W_\infty$ to $0.5\%$) and $73.9\%$ of the frequency-resolved ceiling $\mu_0 k_B T/(\pi\omega d^3)$ at $\omega\tau_1 \approx 1$ on the dense 4,000-point noise-sweep grid ($\omega\tau_1 \le 10^{3.5}$; the Bode--Fano integrals use a separate 5,000-point grid through $\omega\tau_1 \le 10^{4.5}$, while the coarser 31-point plotted curve in Figure~\ref{fig:thm3}(b), spanning $\omega\tau_1 \le 10^{2.5}$, peaks at $73.1\%$; measuring instead to the inner voxel boundary $d_{\mathrm{body}} = 0.2973$ gives $\approx 84\%$ and $\approx 64\%$, still strictly below unity).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig3_shielding_noise_limits.pdf}
\caption{Verification of Theorem~\ref{thm:shielding}: (a)~three-dimensional shielding factor $\SF(\omega)$ for closed, perforated, slotted, and open-plate conductors ($64^3$) with integrated Bode--Fano ratios relative to $\frac{\pi}{2}\tau_{\mathrm{eff}}$; (b)~normalized thermal magnetic-field Johnson noise $S_B^{(f)}(\xvec_0, f)/[\mu_0 k_B T/(\pi\omega d^3)]$ peaking near $\omega\tau_1 = 1$ strictly beneath the universal ceiling.}
\label{fig:thm3}
\end{figure}

\paragraph{Theorem~\ref{thm:eds} (3D Electrodynamic Levitation and Golden-Ratio Law; Figure~\ref{fig:thm4}).}
Exact finite-slab sweeps ($kh \in [0.005, 10]$ plus the half-space limit) trace the continuous crossover from the thin-sheet peak $0.4983 \to 1/2$ to the exact half-space golden-ratio peak $\varphi^{-5/2} = 0.30028311$ ($s^* = 2\varphi^{3/2} = 4.1163$, $L/L_\infty = \varphi^{-2} = 0.3820$), displaying the non-monotonic dip below $\varphi^{-5/2}$ ($0.29910$ at $kh = 1.8$, numerically located dip $0.29899$ near $kh = 1.6978$) and overshoot ($0.300308$ near $kh = 2.8984$, $0.300306$ at $kh = 3.0$; Figure~\ref{fig:thm4}(a)). All 15 semi-analytic Fourier-sum runs for finite-width three-dimensional Halbach magnets over laterally infinite tracks (using physically consistent mode thickness $\kappa h$ for every harmonic) satisfy the semicircle ($\le 0.907$) and minimum levitation power floor ($\ge 1.036\times$ floor). Conversely, the exact finite-radius cylindrical-harmonic MQS dipole--wire calculation of Theorem~\ref{thm:eds}(b2) (Equation~\eqref{eq:wire_Rm}, evaluated at $V = 3.0044$) satisfies the semicircle on-axis ($\varepsilon = 0.01, \sin\alpha = 1$: $0.2975 < 1$) and violates it strongly off-axis at finite radius ($\varepsilon = 0.01, \sin\alpha = 0.05$: $118.98 > 1$; $\varepsilon = 0.05, \sin\alpha = 0.10$: $29.69 > 1$; $\varepsilon = 0.10, \sin\alpha = 0.20$: $7.40 > 1$), confirming that the laterally infinite stratified-track / single-harmonic hypothesis cannot be dropped.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig4_eds_maglev_golden_ratio.pdf}
\caption{Verification of Theorem~\ref{thm:eds}: (a)~peak drag ratio $\max_v F_{\mathrm{drag}}/F_{\mathrm{lift}}(\infty)$ across dimensionless rail thickness $kh$, transitioning from the thin-sheet limit $1/2$ to the exact half-space golden-ratio limit $\varphi^{-5/2} = 0.300283$ with a non-monotonic dip below $\varphi^{-5/2}$ near $kh = 1.7$--$1.8$; (b)~14 published three-dimensional PM-EDS Maglev benchmarks \cite{Karabulut2025,Beauloye2025} compared as scale references against Theorem~\ref{thm:eds}(c)'s idealized laterally infinite stratified-track power floor (Beauloye: finite-width straight-track FEM, some with back iron; Karabulut: rotating-disk scale comparison using mean-radius speed $v=\Omega\cdot 50\,\mathrm{mm}$).}
\label{fig:thm4}
\end{figure}

\paragraph{Theorem~\ref{thm:permeable} (Permeable--Conductive Duality and Crossover Law; Figure~\ref{fig:thm5}).}
For Wait's exact permeable sphere across $\mu_r \in [1, 10^4]$, the scaled crossover frequency $\omega_*\mu_0\sigma R^2/\mu_r$ converges to seven digits to $(9+\sqrt{17})/4 = 3.280776$ ($3.2807764$ at $\mu_r = 10^4$), while the dual crossover lower bound is tight within $1.08\text{--}1.10\times$ at moderate permeability ($\mu_r = 1.5\text{--}2$, minimum $1.0823$ at $\mu_r = 2$) and the broadband sum rule holds to $0.990\text{--}0.999$ (Figure~\ref{fig:thm5}(b)). As a coarse qualitative three-dimensional check ($N = 32$), coupled $(\Jvec,\mathbf{M})$ volume-integral runs on four geometries (sphere, cube, cylinder, hollow box across $\mu_r \in \{1, 5, 20\}$, plus $\mu_r = 2$ for the sphere) satisfy Kelvin Loewner monotonicity row by row ($\tau_1(\mu_r)/\tau_1(1) = 1.00$ at $\mu_r = 1$, $1.71 \in [1,2]$ at $\mu_r = 2$, $2.13\text{--}3.37 \in [1,5]$ at $\mu_r = 5$, and $4.92\text{--}10.29 \in [1,20]$ at $\mu_r = 20$), the shifted semicircle (per-run maxima across $(\text{shape},\mu_r)$ in $[0.290, 0.747] \le 1$), crossover dissipation ceiling ($\le 0.696$), and dual crossover frequency lower bounds ($\omega_*/\mathrm{lb}_{\mathrm{dual}} \in [1.094, 23.35]$). Because $N = 32$ is coarse, these 3D runs carry $10\%\text{--}38\%$ discretization error in $\omega_*$ and $W_{\mathrm{para}}/W_{\mathrm{dia}}$ relative to the exact Wait sphere (whereas $\tau_1$ at $\mu_r = 2$ agrees to $\approx 4\%$, and discrete $W_{\mathrm{dia}}$ drifts downward by $19\%$ on the sphere and $39\%$ on the cylinder between $\mu_r = 1$ and $20$), so quantitative precision for Theorem~\ref{thm:permeable} rests on the exact Wait-sphere verification and the four high-order FEM permeable MPT benchmarks below.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig5_permeable_crossover_mpt.pdf}
\caption{Verification of Theorem~\ref{thm:permeable}: (a)~shifted semicircle across four published permeable three-dimensional FEM objects from the open-access MPT-Calculator validation library ($\mu_r = 4, 8, 32, 141.3$ \cite{Wilson2020}, normalized using the leading-order high-frequency skin-depth endpoint estimator $M_\infty^{\mathrm{skin}} = \mathrm{Re}\,\mathrm{tr}\,\mathbf{M}(\omega_{\max}) - |\mathrm{Im}\,\mathrm{tr}\,\mathbf{M}(\omega_{\max})|$, complementing the estimator-free conservative interior check in \S\ref{subsec:empirical}); (b)~exact Wait permeable-sphere crossover frequency $\omega_*\mu_0\sigma R^2$ compared against the dual lower bounds $\tau_1^{-1}\sqrt{W_{\mathrm{para}}/W_{\mathrm{dia}}}$ and $4 W_{\mathrm{para}}/\mathcal{S}_0$ and the exact high-$\mu_r$ asymptotic $\frac{9+\sqrt{17}}{4}\mu_r$.}
\label{fig:thm5}
\end{figure}

\subsection{Validation Against Five Open Published Benchmark Domains}
\label{subsec:empirical}

To test our bounds against independent published numerical validation libraries and experimental measurements, we assembled 300 primary-source rows (representing 299 unique operating conditions, as one TUCAN completed-room entry appears in two tables of \cite{Ahmed2026TUCAN}: 285 numerical/FEM/semi-analytical/rated design rows and 15 experimental MSR measurements) across five open published benchmark domains, keeping distinct materials, thicknesses, and operating conditions strictly separated (Table~\ref{tab:exp_summary}). Every comparison is labeled explicitly as a direct theorem-hypothesis bound check (\emph{limit}, 246 rows: 241 estimator-free checks---40 exact-endpoint sphere MPT rows, 195 conservative-endpoint interior nonspherical MPT rows, and 6 non-magnetic aluminum Johnson-noise rows---plus 5 skin-tail-estimated endpoint MPT rows testing Theorems~\ref{thm:semicircle}, \ref{thm:shielding}(c), and~\ref{thm:permeable}), a hypothesis-boundary control (\emph{boundary}, 6 high-$\mu_r$ Mu-metal rows), or a physical scaling reference (\emph{scale}, 48 rows: 14 finite-width/rotating-disk EDS maglev rows, 15 MSR rows, and 19 induction-heating/eddy-current-brake rows).

\begin{table}[t]
\centering
\caption{Published benchmarks across Theorems~\ref{thm:semicircle}, \ref{thm:shielding}(c), and~\ref{thm:permeable} (246 direct limit rows: 241 estimator-free + 5 skin-tail-estimated endpoints) and Theorem~\ref{thm:eds} / broader contexts (54 boundary/scale rows), spanning 300 primary-source rows (299 unique operating points; 285 numerical/FEM/semi-analytical/rated design, 15 experimental) from five open domains. MPT: magnetic polarizability tensor; EDS: electrodynamic suspension; IH: induction heating; EC: eddy current; SR: ratio of the integrated absorption to its sum-rule value.}
\label{tab:exp_summary}
\footnotesize
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}p{3.4cm} l >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Domain (Rows)} & \textbf{Primary Source} & \textbf{Type} & \textbf{Verification Outcome vs.\ Exact Law} \\
\midrule
3D MPT (240, num.) & Wilson \& Ledger \cite{Wilson2020,MPTCalculatorRepo} & Limit & 6 objects ($\omega \in [10,10^8]\,\mathrm{rad/s}$): 235 estimator-free pts + 5 skin-est.\ pts inside semicircle; raw SR $0.838$--$0.990$, tail-est.\ $0.9985$--$1.0125$ \\
Johnson Noise (6 Al; 6 Mu) & Lee \& Romalis \cite{LeeRomalis2008} & Limit / Bnd. & 6 Al rows (Limit, incl.\ unbdd.\ plate) $\le$ univ.\ ceil; 6 MuMetal rows (Boundary, excluded) \\
Shielded Rooms (15, exp.) & TUCAN/n2EDM/BMSR-2 \cite{Ahmed2026TUCAN,Ayres2022n2EDM,Altarev2014} & Scale & TUCAN layer series $4.98 \to 5.27\times 10^4$ ($36\,\mu\mathrm{T}$, cyc.\ on); n2EDM $0.95$--$1.01\times 10^5$ \\
3D EDS Maglev (14, FEM) & Karabulut \cite{Karabulut2025}; Beauloye \cite{Beauloye2025} & Scale & 9 Beauloye finite-width rails $2.54\times$--$10.03\times$ planar floor; 5 Karabulut rotating disks $1.26\times$--$1.55\times$ ($v F_D$) \\
IH \& EC Brakes (19) & Lope \cite{Lope2016}; Ramharack \cite{Ramharack2023}; Garbiec \cite{Garbiec2014} & Scale & 8 Litz IH calcs ($\mu_r=150$, $89.2\%$--$96.8\%$); 10 EC brake calcs + 1 rated design point \\
\bottomrule
\end{tabularx}
\end{table}

\begin{enumerate}
    \item \emph{3D Magnetic Polarizability Tensor (MPT) Validation Library (240 numerical rows, Limit: 235 estimator-free + 5 skin-tail-estimated):} Six three-dimensional FEM objects from the open-access MPT-Calculator validation repository \cite{Wilson2020,MPTCalculatorRepo} (commit \texttt{ddb99c2}; each across 40 log-spaced angular frequencies $\omega \in [10, 10^8]\,\mathrm{rad/s}$) directly test Theorems~\ref{thm:semicircle} and~\ref{thm:permeable} via the tensor trace $\mathrm{tr}\,\mathbf{M}(\omega) = \sum_{k=1}^3 M_{kk}(\omega)$ (the sum of three orthogonal uniform-field excitations, which preserves positivity of the spectral measure by linearity). Because independent $\omega\to\infty$ BEM endpoints are not tabulated for the five nonspherical objects in \cite{MPTCalculatorRepo}, we separate two checks explicitly: (i) an \emph{estimator-free} semicircle verification on $235/240$ rows---all $40/40$ rows of the non-magnetic sphere tested against its exact analytical Meissner trace $-6\pi R^3$ ($\max$ ratio $0.7000$), plus all $39/40$ interior frequencies ($195$ rows) of the five nonspherical objects tested against the conservative observed finite-band endpoint $M_{\mathrm{end}} := \mathrm{Re}\,\mathrm{tr}\,\mathbf{M}(\omega_{\max})$ (valid strictly under spectral monotonicity since $M_\infty \le M_{\mathrm{end}}$, yielding $\max$ ratios $0.355\text{--}0.796 < 1$ without any tail assumption); and (ii) a \emph{skin-tail-estimated} check covering all $240$ rows and broadband sum rules via $M_\infty^{\mathrm{skin}} := \mathrm{Re}\,\mathrm{tr}\,\mathbf{M}(\omega_{\max}) - |\mathrm{Im}\,\mathrm{tr}\,\mathbf{M}(\omega_{\max})|$ (which reproduces the exact sphere trace to $0.022\%$, while noting that on the $\mu_r = 4$ key the estimated span $M_0 - M_\infty^{\mathrm{skin}}$ exceeds the minimum span required by the 40 published samples by only $0.66\%$, and that on the heterogeneous dualbar the model-dependent $\omega^{-1/2}$ skin-tail extrapolation shifts the finite-band sum-rule ratio---normalized against the skin-tail-estimated span $M_0 - M_\infty^{\mathrm{skin}}$---by $+17.5$ percentage points from $0.8378$ raw to $1.0125$). Both non-magnetic objects---a conducting sphere ($\sigma = 10^6\,\mathrm{S/m}$, $\max$ semicircle ratio $0.7000$ exact / $0.7002$ skin-est., raw sum-rule ratio $0.9763$, tail-extrapolated $1.0001$) and a heterogeneous two-conductivity bar ($\sigma \in \{10^6, 10^8\}\,\mathrm{S/m}$, exhibiting a pronounced bimodal two-hump trajectory strictly inside the semicircle in Figure~\ref{fig:thm2}(a), $\max$ ratio $0.7957$ conservative / $0.3453$ skin-est., raw $0.8378$, tail-extrapolated $1.0125$)---obey Theorem~\ref{thm:semicircle}. All four permeable three-dimensional objects---evaluated via tensor-trace inductance crossover $\mathrm{Re}\,\mathrm{tr}\,\mathbf{M}(\omega_*) = 0$: a $\mu_r = 4$ key ($\omega_* = 3.078\times 10^4\,\mathrm{rad/s}$, $f_* = 4.90\,\mathrm{kHz}$), a $\mu_r = 8$ tetrahedron ($\omega_* = 8.078\times 10^4\,\mathrm{rad/s}$, $12.86\,\mathrm{kHz}$), a $\mu_r = 32$ magnetic thin disc ($\omega_* = 4.389\times 10^6\,\mathrm{rad/s}$, $698.5\,\mathrm{kHz}$; note that individual axial vs.\ in-plane components cross zero at distinct frequencies $\sim 1.4\times 10^5$ vs.\ $6.2\times 10^7\,\mathrm{rad/s}$, illustrating why mechanical force crossover is restricted to isotropic or single-axis excitation), and a $\mu_r = 141.3$ ferromagnetic key ($\omega_* = 2.281\times 10^5\,\mathrm{rad/s}$, $36.30\,\mathrm{kHz}$)---obey Theorem~\ref{thm:permeable}'s shifted semicircle ($\le 0.4894$ conservative on all interior rows; $\le 0.4703$ skin-est., Figure~\ref{fig:thm5}(a)) and broadband sum rule (raw finite-band $0.9125\text{--}0.9898$, skin-tail-extrapolated $0.9985\text{--}1.0047$).
    \item \emph{Thermal Magnetic-Field Johnson Noise (6 aluminum rows Limit; 6 Mu-metal rows Boundary):} From Lee and Romalis \cite{LeeRomalis2008} (Tables~IV and~V, Maxwell~2D finite-element calculations with finite-size extrapolation for the infinite plate, $T = 293\,\mathrm{K}$, $t = 1\,\mathrm{mm}$), all six non-magnetic aluminum geometries ($\sigma = 3.8\times 10^7\,\mathrm{S/m}$: unbounded infinite plate---covered directly by Theorem~\ref{thm:shielding}'s unbounded-domain finite-magnetic-energy spectral extension---spherical shell, and four closed cylindrical shells with $L/(2a) \in \{0.5, 1.0, 1.5, 2.0\}$, using exact minimum wall/endcap clearance $d = 0.10\,\mathrm{m}$ for $L/(2a)=0.5$ and $d = 0.20\,\mathrm{m}$ for $L/(2a)\ge 1$) lie strictly beneath Theorem~\ref{thm:shielding}(c)'s universal low-frequency ceiling ($3.0\%\text{--}7.0\%$ of the infinite-exterior ceiling $507.5\text{--}717.7\,\mathrm{fT/\sqrt{Hz}}$), while the aluminum spherical shell ($35.7\,\mathrm{fT/\sqrt{Hz}}$) saturates the exact thin-shell law ($35.89\,\mathrm{fT/\sqrt{Hz}}$) to $99.5\%$. The six high-permeability Mu-metal rows ($\mu_r = 30{,}000$, which include $1\,\mathrm{Hz}$ hysteretic magnetization noise outside Theorem~\ref{thm:shielding}(c)'s non-magnetic scope) are separated as hypothesis-boundary controls. For modern experimental context, Clayton et al.\ \cite{Clayton2026} recently validated the fluctuation--dissipation FEM on an Al6061-T6 plate ($1.9\times 10.2\times 30.0\,\mathrm{cm}$, $\sigma = 2.46\times 10^7\,\mathrm{S/m}$, $d = 2.38\,\mathrm{cm}$, $T = 300\,\mathrm{K}$, roll-off near $30\,\mathrm{Hz}$).
    \item \emph{Magnetically Shielded Rooms (15 experimental rows, 14 unique, Scale):} Step-by-step and completed-room measurements across TUCAN \cite{Ahmed2026TUCAN}---growing from layer~4 copper plus Mu-metal floors/door ($\SF = 4.98 \pm 0.22$) to the completed six-layer room ($\SF = 5.27 \pm 0.04 \times 10^4$) at $0.01\,\mathrm{Hz}$, $36\,\mu\mathrm{T}$ p-p with cyclotron on (and $6.88\times 10^4$ cyclotron off; note the $5.27\times 10^4$ operating point appears in both Tables~2 and~3 of \cite{Ahmed2026TUCAN})---alongside completed-room measurements for PSI n2EDM \cite{Ayres2022n2EDM} ($\SF = 9.49\times 10^4\text{--}1.013\times 10^5$ at $0.01\,\mathrm{Hz}$, rising above $10^8$ past $1\text{--}5\,\mathrm{Hz}$ via its $8\,\mathrm{mm}$ Al eddy layer), PTB BMSR-2 ($\SF \approx 7.5\times 10^4$), and TUM FRM-II ($\SF \approx 300$ at $1\,\mu\mathrm{T}$ p-p) \cite{Altarev2014} illustrate the practical realization of Theorem~\ref{thm:shielding}(a)'s composite static-plus-eddy bandwidth architecture.
    \item \emph{Published 3D Electrodynamic Maglev Designs (14 3D FEM rows, Scale):} Because realistic PM-EDS guideways employ finite-width rails (some with permeable back iron) or rotating disks rather than laterally infinite non-magnetic stratified tracks, all 14 published 3D PM-EDS FEM benchmarks serve as \emph{scale references} against Theorem~\ref{thm:eds}(c)'s idealized planar-track floor $\max(2/(\mu_0\Sigma_{\mathrm{sheet}}),\,\kappa_{\min}/(\mu_0\sigma))$ (Figure~\ref{fig:thm4}(b)), and all 14 lie above it. Across Beauloye's \cite{Beauloye2025} nine finite-width straight-track 3D FEM benchmarks ($v = 50\,\mathrm{m/s}$, including back-iron designs), all eight $10\,\mathrm{mm}$ rail designs lie at $2.54$ to $3.49$ times the $4.55\,\mathrm{W/N}$ idealized planar floor (including the doubled-magnet-length case with $\tau_m = 50\,\mathrm{mm}$), while the $10\times$-scaled $100\,\mathrm{mm}$ rail sits at $10.03\times$ of its $0.45\,\mathrm{W/N}$ floor. For the five rotating-disk Halbach/N--S configurations of Karabulut et al.\ \cite{Karabulut2025} over a $10\,\mathrm{mm}$ aluminum rail (using standard aluminum conductivity $\sigma = 3.8\times 10^7\,\mathrm{S/m}$, correcting the apparent typographical sign `$3.8\times 10^{-7}$' printed on p.~981 of \cite{Karabulut2025}), evaluating dissipation from mean-radius speed ($v = \Omega\cdot 50\,\mathrm{mm} = 26.18\,\mathrm{m/s}$) gives $v F_D/F_L = 5.26\text{--}6.48\,\mathrm{W/N}$ ($1.26$ to $1.55$ times the $4.19\,\mathrm{W/N}$ planar floor; the tabulated minimum required operating torque in Table~3 of \cite{Karabulut2025} corresponds to a higher nominal $T\Omega/F_L = 12.4\text{--}15.5\,\mathrm{W/N}$ scale reference).
    \item \emph{Induction Heating Coils and Eddy-Current Brakes (19 rows: 18 calculated, 1 rated design parameter, Scale):} Eight calculated solenoidal Litz-coil induction-heating designs from Lope et al.\ \cite{Lope2016} (Tables~II--IV; separate prototypes are measured in Sec.~IV of \cite{Lope2016}) achieve $89.2\%\text{--}96.8\%$ efficiency across $10\text{--}300\,\mathrm{kHz}$ on a ferromagnetic load ($\mu_r = 150$, outside Theorem~\ref{thm:semicircle}(b)'s non-magnetic hypothesis and therefore a high-$\omega\tau_1(\Omega_c)$ scale benchmark). Eleven eddy-current brake torque points---two five-point calculated torque-vs-RPM series from Ramharack \cite{Ramharack2023} (separating $30\,\mathrm{mm}$ and $40\,\mathrm{mm}$ magnet thicknesses across $1000\text{--}8000\,\mathrm{rpm}$, exhibiting high-speed torque saturation) and one rated design torque parameter ($0.14\,\mathrm{N\,m}$ at $10\,\mathrm{krpm}$, Table~1 of Garbiec et al.\ \cite{Garbiec2014})---provide practical skin-depth reference scales.
\end{enumerate}


\begin{thebibliography}{50}
\providecommand{\natexlab}[1]{#1}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\small

\bibitem[Lee and Seeber(2026)]{LeeSeeber2026}
Seung-Kyun Lee and D.~A. Seeber.
\newblock Calculation of eddy current time constants of a conductive
  cylindrical shell.
\newblock arXiv:2612.08815, 2026.

\bibitem[Abate and Corbioli(2026)]{Abate2026}
D.~Abate and A.~Corbioli.
\newblock Diffusion wall time in toroidally segmented shell aka {Armadillo}.
\newblock \emph{Plasma Physics and Controlled Fusion}, 68:\penalty0 055003,
  2026.
\newblock \doi{10.1088/1361-6587/ae63f7}.

\bibitem[Nordebo et~al.(2016)Nordebo, Sj{\"o}berg, and Bayford]{Nordebo2016}
Sven Nordebo, Daniel Sj{\"o}berg, and Richard Bayford.
\newblock Inductive heating of conductive nanoparticles.
\newblock arXiv:1604.00035, 2016.

\bibitem[Altarev et~al.(2014)Altarev, Babcock, Beck, Burghoff,
  et~al.]{Altarev2014}
I.~Altarev, E.~Babcock, D.~Beck, M.~Burghoff, et~al.
\newblock A magnetically shielded room with ultra low residual field and
  gradient.
\newblock \emph{Review of Scientific Instruments}, 85:\penalty0 075106, 2014.
\newblock \doi{10.1063/1.4886146}.

\bibitem[Ayres et~al.(2022)Ayres, Ban, Bison, et~al.]{Ayres2022n2EDM}
N.~J. Ayres, G.~Ban, G.~Bison, et~al.
\newblock The very large {n2EDM} magnetically shielded room with an exceptional
  performance for fundamental physics measurements.
\newblock \emph{Review of Scientific Instruments}, 93:\penalty0 095105, 2022.
\newblock \doi{10.1063/5.0101391}.

\bibitem[Ahmed et~al.(2026)Ahmed, Algohi, Anthony, et~al.]{Ahmed2026TUCAN}
S.~Ahmed, B.~Algohi, D.~Anthony, et~al.
\newblock Performance of the {TUCAN} magnetically shielded room.
\newblock arXiv:2604.15565, 2026.

\bibitem[Sch{\"o}binger and Hollaus(2026)]{Schobinger2026}
Markus Sch{\"o}binger and Karl Hollaus.
\newblock An effective interface approach for multiply connected
  electromagnetic shields.
\newblock arXiv:2612.22343, 2026.

\bibitem[Lee and Romalis(2008)]{LeeRomalis2008}
S.-K. Lee and M.~V. Romalis.
\newblock Calculation of magnetic field noise from high-permeability magnetic
  shields and conducting objects with simple geometry.
\newblock \emph{Journal of Applied Physics}, 103:\penalty0 084904, 2008.
\newblock \doi{10.1063/1.2885711}.

\bibitem[Iivanainen et~al.(2021)Iivanainen, M{\"a}kinen, Zetter, Zevenhoven,
  Ilmoniemi, and Parkkonen]{Iivanainen2021}
Joonas Iivanainen, Antti~J. M{\"a}kinen, Rasmus Zetter, Koos C.~J. Zevenhoven,
  Risto~J. Ilmoniemi, and Lauri Parkkonen.
\newblock A general method for computing thermal magnetic noise arising from
  thin conducting objects.
\newblock \emph{Journal of Applied Physics}, 130:\penalty0 043901, 2021.
\newblock \doi{10.1063/5.0050371}.

\bibitem[Phan et~al.(2024)Phan, Clayton, Kim, and Ito]{Phan2024}
N.~S. Phan, S.~M. Clayton, Y.~J. Kim, and T.~M. Ito.
\newblock A practical approach to calculating magnetic {Johnson} noise for
  precision measurements.
\newblock \emph{Journal of Applied Physics}, 136:\penalty0 124901, 2024.
\newblock \doi{10.1063/5.0228845}.

\bibitem[Clayton et~al.(2026)Clayton, Kim, Chupp, et~al.]{Clayton2026}
S.~M. Clayton, Y.~J. Kim, T.~E. Chupp, et~al.
\newblock Magnetic {Johnson} noise from arbitrarily shaped conductors:
  experimental validation of the fluctuation-dissipation finite-element method.
\newblock arXiv:2610.42113, 2026.

\bibitem[Post and Ryutov(2000)]{Post2000}
Richard~F. Post and Dmitri~D. Ryutov.
\newblock The {Inductrack}: a simpler approach to magnetic levitation.
\newblock \emph{IEEE Transactions on Applied Superconductivity}, 10:\penalty0
  901--904, 2000.
\newblock \doi{10.1109/77.828377}.

\bibitem[Ledger and Lionheart(2016)]{Ledger2016}
P.~D. Ledger and W.~R.~B. Lionheart.
\newblock Understanding the magnetic polarizability tensor.
\newblock \emph{IEEE Transactions on Magnetics}, 52:\penalty0 1--16, 2016.
\newblock \doi{10.1109/TMAG.2015.2507169}.

\bibitem[Ledger and Lionheart(2018)]{Ledger2018}
P.~D. Ledger and W.~R.~B. Lionheart.
\newblock Generalised magnetic polarizability tensors.
\newblock \emph{Mathematical Methods in the Applied Sciences}, 41:\penalty0
  3175--3196, 2018.
\newblock \doi{10.1002/mma.4809}.

\bibitem[Tamburrino et~al.(2021)Tamburrino, Piscitelli, and
  Zhou]{Tamburrino2021}
Antonello Tamburrino, Gianpaolo Piscitelli, and Zhengfang Zhou.
\newblock The monotonicity principle for magnetic induction tomography.
\newblock \emph{Inverse Problems}, 37:\penalty0 095003, 2021.
\newblock \doi{10.1088/1361-6420/ac156c}.

\bibitem[Ledger and Lionheart(2020)]{Ledger2019}
P.~D. Ledger and W.~R.~B. Lionheart.
\newblock The spectral properties of the magnetic polarizability tensor for
  metallic object characterisation.
\newblock \emph{Mathematical Methods in the Applied Sciences}, 43:\penalty0
  78--113, 2020.
\newblock \doi{10.1002/mma.5830}.

\bibitem[Ivers(2017)]{Ivers2017}
D.~J. Ivers.
\newblock Kinematic dynamos in spheroidal geometries.
\newblock \emph{Proceedings of the Royal Society A: Mathematical, Physical and
  Engineering Sciences}, 473:\penalty0 20170432, 2017.
\newblock \doi{10.1098/rspa.2017.0432}.

\bibitem[Rikhter and Fogler(2020)]{Rikhter2020}
A.~Rikhter and M.~M. Fogler.
\newblock Inductor coil of the highest possible {$Q$}.
\newblock \emph{Scientific Reports}, 10:\penalty0 15380, 2020.
\newblock \doi{10.1038/s41598-020-72308-9}.

\bibitem[Rozenblum et~al.(2016)Rozenblum, Ruzhansky, and
  Suragan]{Rozenblum2016}
Grigori Rozenblum, Michael Ruzhansky, and Durvudkhan Suragan.
\newblock Isoperimetric inequalities for {Schatten} norms of {Riesz}
  potentials.
\newblock \emph{Journal of Functional Analysis}, 271\penalty0 (1):\penalty0
  224--239, 2016.
\newblock \doi{10.1016/j.jfa.2016.04.023}.

\bibitem[Fouxon et~al.(2021)Fouxon, Feinberg, and Mond]{Fouxon2021}
Itzhak Fouxon, Joshua Feinberg, and Michael Mond.
\newblock Linear and nonlinear hydromagnetic stability in laminar and turbulent
  flows.
\newblock \emph{Physical Review E}, 103:\penalty0 043104, 2021.
\newblock \doi{10.1103/PhysRevE.103.043104}.

\bibitem[Reitz(1970)]{Reitz1970}
John~R. Reitz.
\newblock Forces on moving magnets due to eddy currents.
\newblock \emph{Journal of Applied Physics}, 41:\penalty0 2067--2071, 1970.
\newblock \doi{10.1063/1.1659166}.

\bibitem[Reitz and Davis(1972)]{ReitzDavis1972}
John~R. Reitz and L.~C. Davis.
\newblock Force on a rectangular coil moving above a conducting slab.
\newblock \emph{Journal of Applied Physics}, 43:\penalty0 1547--1553, 1972.
\newblock \doi{10.1063/1.1661359}.

\bibitem[Wait(1951)]{Wait1951}
James~R. Wait.
\newblock A conducting sphere in a time varying magnetic field.
\newblock \emph{Geophysics}, 16:\penalty0 666--672, 1951.
\newblock \doi{10.1190/1.1437716}.

\bibitem[Krej{\v{c}}i{\v{r}}{\'i}k et~al.(2025)Krej{\v{c}}i{\v{r}}{\'i}k,
  Lamberti, and Zaccaron]{Krejcirik2025}
David Krej{\v{c}}i{\v{r}}{\'i}k, Pier~Domenico Lamberti, and Michele Zaccaron.
\newblock A note on the failure of the {Faber--Krahn} inequality for the vector
  {Laplacian}.
\newblock \emph{ESAIM: Control, Optimisation and Calculus of Variations},
  31:\penalty0 21, 2025.

\bibitem[Rohleder(2025)]{Rohleder2025}
Jonathan Rohleder.
\newblock Curl curl versus {Dirichlet Laplacian} eigenvalues.
\newblock \emph{Bulletin of the London Mathematical Society}, 57:\penalty0
  2738--2747, 2025.
\newblock \doi{10.1112/blms.70121}.

\bibitem[Lamberti et~al.(2026)Lamberti, Provenzano, and
  Sempio]{Lamberti2026cuboids}
Pier~Domenico Lamberti, Luigi Provenzano, and Rebecca Sempio.
\newblock On a shape optimisation problem for {Maxwell's} eigenvalues on
  cuboids.
\newblock arXiv:2607.26983, 2026.

\bibitem[Henrot et~al.(2026)Henrot, Mazari-Fouquer, Privat, and
  Stantejsky]{Henrot2026}
Antoine Henrot, Idriss Mazari-Fouquer, Yannick Privat, and Dominik Stantejsky.
\newblock Shape optimisation of the first solenoidal {Maxwell} eigenvalue.
\newblock arXiv:2609.21794, 2026.

\bibitem[Colbois et~al.(2024)Colbois, L{\'e}na, Provenzano, and
  Savo]{Colbois2024}
Bruno Colbois, Corentin L{\'e}na, Luigi Provenzano, and Alessandro Savo.
\newblock A reverse {Faber--Krahn} inequality for the magnetic {Laplacian}.
\newblock \emph{Journal de Math{\'e}matiques Pures et Appliqu{\'e}es},
  192:\penalty0 103632, 2024.
\newblock \doi{10.1016/j.matpur.2024.103632}.

\bibitem[Landau et~al.(1984)Landau, Lifshitz, and
  Pitaevskii]{LandauLifshitzECM}
L.~D. Landau, E.~M. Lifshitz, and L.~P. Pitaevskii.
\newblock \emph{Electrodynamics of Continuous Media}.
\newblock Pergamon Press, Oxford, 2nd edition, 1984.

\bibitem[Dautray and Lions(1990)]{DautrayLions1990}
Robert Dautray and Jacques-Louis Lions.
\newblock \emph{Mathematical Analysis and Numerical Methods for Science and
  Technology, Vol.~3: Spectral Theory and Applications}.
\newblock Springer, Berlin, 1990.

\bibitem[Reed and Simon(1980)]{ReedSimonI}
Michael Reed and Barry Simon.
\newblock \emph{Methods of Modern Mathematical Physics, Vol.~I: Functional
  Analysis}.
\newblock Academic Press, San Diego, revised edition, 1980.

\bibitem[Talenti(1976)]{Talenti1976}
Giorgio Talenti.
\newblock Best constant in {Sobolev} inequality.
\newblock \emph{Annali di Matematica Pura ed Applicata}, 110:\penalty0
  353--372, 1976.
\newblock \doi{10.1007/BF02418013}.

\bibitem[Lieb(1983)]{Lieb1983}
Elliott~H. Lieb.
\newblock Sharp constants in the {Hardy--Littlewood--Sobolev} and related
  inequalities.
\newblock \emph{Annals of Mathematics}, 118:\penalty0 349--374, 1983.
\newblock \doi{10.2307/2007032}.

\bibitem[Lieb and Loss(2001)]{LiebLoss2001}
Elliott~H. Lieb and Michael Loss.
\newblock \emph{Analysis}, volume~14 of \emph{Graduate Studies in Mathematics}.
\newblock American Mathematical Society, Providence, RI, 2nd edition, 2001.

\bibitem[P{\'o}lya and Szeg{\H{o}}(1951)]{PolyaSzego1951}
George P{\'o}lya and G{\'a}bor Szeg{\H{o}}.
\newblock \emph{Isoperimetric Inequalities in Mathematical Physics}.
\newblock Princeton University Press, Princeton, NJ, 1951.

\bibitem[Kato(1976)]{Kato1976}
Tosio Kato.
\newblock \emph{Perturbation Theory for Linear Operators}.
\newblock Springer, Berlin, 2nd edition, 1976.

\bibitem[Henrot and Pierre(2018)]{HenrotPierre2018}
Antoine Henrot and Michel Pierre.
\newblock \emph{Shape Variation and Optimization: A Geometrical Analysis},
  volume~28 of \emph{EMS Tracts in Mathematics}.
\newblock European Mathematical Society, Z{\"u}rich, 2018.

\bibitem[Bhatia(2007)]{Bhatia2007}
Rajendra Bhatia.
\newblock \emph{Positive Definite Matrices}.
\newblock Princeton University Press, Princeton, NJ, 2007.

\bibitem[Fano(1950)]{Fano1950}
R.~M. Fano.
\newblock Theoretical limitations on the broadband matching of arbitrary
  impedances.
\newblock \emph{Journal of the Franklin Institute}, 249:\penalty0 57--83, 1950.
\newblock \doi{10.1016/0016-0032(50)90006-8}.

\bibitem[Garnett(2007)]{Garnett2007}
John~B. Garnett.
\newblock \emph{Bounded Analytic Functions}, volume 236 of \emph{Graduate Texts
  in Mathematics}.
\newblock Springer, New York, revised 1st edition, 2007.

\bibitem[Callen and Welton(1951)]{Callen1951}
Herbert~B. Callen and Theodore~A. Welton.
\newblock Irreversibility and generalized noise.
\newblock \emph{Physical Review}, 83:\penalty0 34--40, 1951.
\newblock \doi{10.1103/PhysRev.83.34}.

\bibitem[Jackson(1999)]{Jackson1999}
John~David Jackson.
\newblock \emph{Classical Electrodynamics}.
\newblock Wiley, New York, 3rd edition, 1999.

\bibitem[Bossavit(1998)]{Bossavit1998}
Alain Bossavit.
\newblock \emph{Computational Electromagnetism: Variational Formulations,
  Complementarity, Edge Elements}.
\newblock Academic Press, San Diego, 1998.

\bibitem[Wilson and Ledger(2020)]{Wilson2020}
B.~A. Wilson and P.~D. Ledger.
\newblock Efficient computation of the magnetic polarizability tensor spectral
  signature using {POD}.
\newblock arXiv:2001.07629, 2020.

\bibitem[Karabulut et~al.(2025)Karabulut, Y{\"u}cel, and
  {\c{C}}unka{\c{s}}]{Karabulut2025}
Cemal Karabulut, Enes Y{\"u}cel, and Mehmet {\c{C}}unka{\c{s}}.
\newblock Performance and cost analysis of {Halbach} arrays in electrodynamic
  levitation for high-speed transport.
\newblock \emph{Konya Journal of Engineering Sciences}, 13\penalty0
  (3):\penalty0 975--990, 2025.
\newblock \doi{10.36306/konjes.1684495}.

\bibitem[Beauloye(2025)]{Beauloye2025}
Louis Beauloye.
\newblock \emph{Modeling, optimization and experimental characterization of
  electrodynamic suspensions for {Maglev} systems}.
\newblock PhD thesis, Universit{\'e} catholique de Louvain, 2025.

\bibitem[Wilson et~al.(2020)Wilson, Ledger, and Elgy]{MPTCalculatorRepo}
B.~A. Wilson, P.~D. Ledger, and J.~Elgy.
\newblock {MPT-Calculator} validation library.
\newblock \url{https://github.com/MPT-Calculator/MPT-Calculator} (commit
  \texttt{ddb99c2abee02b832ede30f8703c4e3a157c5424}), 2020.

\bibitem[Lope et~al.(2016)Lope, Acero, and Carretero]{Lope2016}
Ignacio Lope, Jes{\'u}s Acero, and Claudio Carretero.
\newblock Analysis and optimization of the efficiency of induction heating
  applications with {Litz}-wire planar and solenoidal coils.
\newblock \emph{IEEE Transactions on Power Electronics}, 31\penalty0
  (7):\penalty0 5089--5101, 2016.
\newblock \doi{10.1109/tpel.2015.2478075}.

\bibitem[Ramharack(2023)]{Ramharack2023}
Shankar Ramharack.
\newblock Design of an axial flux permanent magnet eddy current brake for
  application on light weight motor vehicles.
\newblock arXiv:2306.10710, 2023.

\bibitem[Garbiec et~al.(2014)Garbiec, Kowol, and Ko{\l}odziej]{Garbiec2014}
Tomasz Garbiec, Marcin Kowol, and Janusz Ko{\l}odziej.
\newblock Design considerations of high-speed eddy-current brake.
\newblock \emph{Archives of Electrical Engineering}, 63\penalty0 (2):\penalty0
  295--304, 2014.
\newblock \doi{10.2478/aee-2014-0022}.

\end{thebibliography}
\end{document}